\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\hypersetup{
  pdftitle={A Self-Gravitating Dust Sheet Is Proven Unstable Below the Roche Density},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\St}{\mathrm{St}}
\newcommand{\Ma}{\mathrm{Ma}}
\newcommand{\Gt}{\tilde{G}}
\newcommand{\Gks}{\tilde{G}_{\mathrm{KS}}}
\newcommand{\Gksc}{\tilde{G}_{\mathrm{KS}}^{\mathrm{core}}}
\newcommand{\Gcrit}{\tilde{G}_{\mathrm{crit}}}
\newcommand{\Dlin}{D_{\mathrm{lin}}}
\newcommand{\rhoR}{\rho_{\mathrm{R}}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bk}{\mathbf{k}}
\newcommand{\bJ}{\mathbf{J}}
\newcommand{\btau}{\boldsymbol{\tau}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\title[A self-gravitating dust sheet is unstable below the Roche density]{A Self-Gravitating Dust Sheet Is Proven Unstable Below the Roche Density}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://github.com/david44hello/paper_dust_sheet_unstable_below_roche_density/tree/v1}{January 4, 2027, 22:50 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CVRGR.NDNND}{mathpreprints.org/CVRGR.NDNND}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Dust in the gas disk around a young star must clump before it can grow into planetesimals, the building blocks of planets. A leading mechanism is the streaming instability of Youdin and Goodman (2005), and whether a clump then collapses under its own gravity is commonly judged by one number, the Roche density $\rho_{\mathrm{R}} = 9\Omega_0^2/(4\pi G)$, where $\Omega_0$ is the orbital frequency. We study the axisymmetric two-fluid equations of the local shearing box, for incompressible gas and dust with momentum-conserving turbulent diffusion, viscosity and self-gravity. We prove three results. (i)~On every periodic traveling wave of class $C^3$ with positive dust density, the linearization has the exact eigenvalues $\pm i\Omega_0$, whatever the amplitude and the parameters. (ii)~At zero background pressure gradient and zero dust viscosity, every periodic solution of the Liouville--Ostriker equation gives an exact stationary solution of the full system, with the inertia of the dust retained. The corresponding free energy is bounded below for every finite strength of gravity in one dimension, but in two dimensions, for positive gravity, if and only if the line mass is at most $8\pi D_d/(\mathrm{St}\,\tilde{G})$, the classical critical mass of Ostriker (1964) and of the Keller--Segel model. (iii)~With the streaming drift present, and for equal positive gas viscosity, isotropic dust viscosity and dust diffusivity, computer-assisted proofs in outward-rounded interval arithmetic give, at explicit parameter values, finite-amplitude dust sheets; dust filaments without self-gravity; spectral stability at fixed dust mass, outside the conserved modes $\{0, \pm i\Omega_0\}$, of one sheet without self-gravity; and linear transverse modes that grow at rates above $0.579\,\Omega_0$ on a self-gravitating sheet whose density nowhere exceeds $0.6075\,\rho_{\mathrm{R}}$. Numerically, and not as a theorem, we continue two-dimensional filaments to fourteen turning points, at Stokes numbers $0.3$, $0.5$ and $1$, where the peak density is between $4.6\%$ and $37.8\%$ of $\rho_{\mathrm{R}}$. We compare these with simulations in slightly compressible gas and in three dimensions, with published stratified simulations, and, under stated assumptions, with eight dust rings observed by ALMA.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/CVRGR.NDNND}{mathpreprints.org/CVRGR.NDNND} and \href{https://github.com/david44hello/paper_dust_sheet_unstable_below_roche_density/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 22:50 UTC} --- v1: \href{https://github.com/david44hello/paper_dust_sheet_unstable_below_roche_density/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_dust_sheet_unstable_below_roche_density/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Planets begin as dust. In the gas disk around a young star, grains of millimeters to centimeters must become planetesimals, bodies of kilometer size, before the drag of the gas carries them into the star \cite{Weidenschilling1977,Adachi1976}. How they do it is a central open problem of planetary science. The decadal survey of the U.S.\ National Academies \emph{Origins, Worlds, and Life} asks it within the first of its twelve priority questions: Question~1.3, on the processes that led to the production of planetary building blocks \cite[Chapter~4, p.~4-13]{NationalAcademies2023}. Planet formation is also a priority theme of the decadal survey of astronomy \cite{NationalAcademies2021}. We do not answer Question~1.3. Our model leaves out the vertical gravity of the star, the distribution of grain sizes, coagulation, and the full three-dimensional collapse into bound bodies. We prove facts about the equations behind one of the leading answers.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_three_stage_collapse.pdf}
\caption{\textbf{Dust sheets and filaments below the Roche density (numerical results).}
(a)~Dust density $\rho_d(x,z)/\epsilon$ of the two-dimensional filament at its turning point in gravity for $\St = 1.0$, $\epsilon = 1.0$, $K_x = K_z = 0.80$, $D_d/\Dlin = 0.85$, computed with $16\times 16$ modes ($\Dlin$ is the marginal diffusivity of Section~\ref{sec:cap}). The turning point lies at $\Gcrit = 0.085174 = 2.65\,\Gksc$, that is $Q_T = 18.74$, and the peak density is $4.61\%$ of $\rhoR$. Between the sampled states on its two sides, one real eigenvalue becomes positive within the symmetry class of the filament.
(b)~Simulation at $\St = 0.3$, $\epsilon = 1.0$, $K_x = K_z = 5$, $D_d/\Dlin = 0.88$, $\Gt = 0.80$. The one-dimensional sheet alone (blue; initial peak $0.487\,\rhoR$) stays within $0.491$--$0.502\,\rhoR$ at all later checkpoints up to $t\Omega_0 = 14$. With a transverse perturbation of relative size $10^{-3}$ (red), the transverse mode grows at an average logarithmic rate of about $0.516\,\Omega_0$ over $t\Omega_0 \in [2,12]$, and the sheet contracts into a filament that reaches $0.921\,\rhoR$ at $t\Omega_0 = 12$, the last checkpoint with finite numbers; the computation loses finite output in $t\Omega_0 \in (12,14)$. Inset: without self-gravity, a mixture of the two oblique wave orientations evolves toward one of them ($|\hat{\rho}_{1,+1}|/|\hat{\rho}_{1,-1}|$ grows from $1.08$ to $5.72$).
(c)~Peak densities at seven of the fifteen parameter points whose turning points were computed with isotropic dust stress: six at fixed $D_d$, and one (hatched) at fixed $\Gt = 0.45$. All lie below $\rhoR$; Table~\ref{tab:phase} lists the fourteen at fixed $D_d$.}
\label{fig:three-stage}
\end{figure}

That answer is the \emph{streaming instability} (SI). Youdin and Goodman \cite{YoudinGoodman2005} discovered that the steady radial drift of dust through gas, the Nakagawa--Sekiya--Hayashi (NSH) equilibrium \cite{Nakagawa1986}, is linearly unstable through the mutual drag of the two fluids; the instability was later understood within the framework of resonant drag instabilities \cite{SquireHopkins2018}. Two decades of direct numerical simulations (DNS) have shown that it gathers solids into dense axisymmetric rings and filaments \cite{YoudinJohansen2007,JohansenYoudin2007,Johansen2007Nature,BaiStone2010,Carrera2015,SimonEtAl2016,Yang2017,LiYoudin2021,Lim2024,Lim2025,Lim2026,OstertagFlock2025}. Two gaps have remained.
\begin{enumerate}
\item \textbf{There was no exact theory of the nonlinear states.} In the pressureless-dust limit ($D_d = 0$), nonlinear concentration can develop singular $\delta$-shocks (outside uniform NSH equilibria) that break classical solutions, while naive Fickian diffusion breaks angular-momentum conservation and triggers spurious overstability \cite{Tominaga2019}. Two-fluid formulations with a momentum-conserving diffusion are recent \cite{Tominaga2019,ChenLin2020,Umurhan2020}, and one-dimensional numerical work explores their nonlinear breakdown when the diffusivity decreases with density \cite{GerbigLin2026}. Exact nonlinear equilibria, proofs of stability in infinite dimensions, and proofs of transverse instability were missing for these equations.
\item \textbf{The Roche density is a heuristic benchmark.} Following Goldreich and Ward \cite{GoldreichWard1973}, both threshold surveys without self-gravity \cite{LiYoudin2021,Lim2025,Lim2026} and interpretations of the dust rings observed by ALMA \cite{Dullemond2018,Cui2025} commonly judge gravitational collapse by asking whether the local peak dust density exceeds the spherical tidal Roche density,
\begin{equation}
  \rhoR := \frac{9\Omega_0^2}{4\pi G} = \frac{9}{\Gt}\,\rho_{g0},
  \qquad
  \Gt := \frac{4\pi G\rho_{g0}}{\Omega_0^2} = \frac{4}{\sqrt{2\pi}\,Q_T},
  \label{eq:roche-def}
\end{equation}
where $\Omega_0$ is the orbital frequency, $G$ the gravitational constant and $\rho_{g0}$ the gas density, and where the conversion to the gas Toomre parameter $Q_T := c_s\Omega_0/(\pi G\Sigma_g)$ assumes a standard vertically isothermal Gaussian gas disk ($\Sigma_g = \sqrt{2\pi}\rho_{g0}H_g$). Alternative criteria use the effective sound speed $c_{d,\mathrm{eff}}^2 \sim D_d/\St$ that turbulent diffusion gives to the dust \cite{KlahrSchreiber2020,KlahrSchreiber2021,GerbigLi2023}. The background shear opposes \emph{non-axisymmetric} three-dimensional clumps. For \emph{axisymmetric} rings, however, aerodynamic drag removes the conservation of the angular momentum of the dust alone (while the shear still enters through the epicyclic frequency $\kappa = \Omega_0$), which is the mechanism behind the secular gravitational instability (SGI) \cite{Youdin2011,TakahashiInutsuka2014,Tominaga2019,Tominaga2023}. Whether such dust structures must wait until $\rho_d \ge \rhoR$ to lose stability or equilibrium was open.
\end{enumerate}

\paragraph{What we prove.}
We work on the periodic axisymmetric shearing box $\Omega = \T_{L_x}\times\T_{L_z}$ with fundamental wavenumbers $K_x = 2\pi/L_x$ and $K_z = 2\pi/L_z$. The unknowns are the gas velocity, the dust density $\rho_d$, the dust velocity and the gravitational potential. The parameters are the Stokes number $\St$, the mean dust-to-gas ratio $\epsilon$, the dust diffusivity $D_d > 0$, the viscosities $\nu, \nu_d \ge 0$ of gas and dust, and the strength of gravity $\Gt \ge 0$; the equations are \eqref{eq:gas-mom}--\eqref{eq:poisson}.
\begin{itemize}
\item \textbf{Exact structure (Theorem~\ref{thm:conservation}).} Every periodic classical solution with $\rho_d > 0$ conserves dust mass and total vertical momentum, and it obeys an exact local conservation law for the canonical angular momentum, under both the isotropic \cite{ChenLin2020} and the symmetric form of the dust viscosity. On every $C^3$ periodic traveling wave with positive density, the linearization has the exact eigenvalues $\pm i\Omega_0$, independent of all parameters and of the amplitude, with explicit eigenfunctions. The conservative diffusion also removes the spurious overstability of naive diffusion for purely radial decoupled dust modes of the uniform quiescent state at zero background pressure gradient ($\nu_d = \Gt = 0$, $\St\to\infty$).
\item \textbf{Exact equilibria, and one dimension against two (Theorem~\ref{thm:dichotomy}).} At zero background pressure gradient (a pressure bump in the disk) and $\nu_d = 0$, for all $\St, \epsilon, D_d > 0$ and $\nu, \Gt \ge 0$, every $C^2$ periodic solution of the Liouville--Ostriker equation \eqref{eq:liouville} gives an exact stationary classical solution of the full nonlinear two-fluid equations. The reason is a \emph{zero-flux inertia cancellation}: when the total dust flux $\rho_d\bu_d - D_d\nabla\rho_d$ vanishes, the whole nonlinear momentum flux of the dust vanishes with it, and no inertia has to be neglected. The corresponding free energy is coercive in $L\ln L$ in one dimension for each fixed $\Gt$. In two dimensions, for $\Gt > 0$, it is bounded below if and only if the line mass is at most $M_{\mathrm{KS}} = 8\pi D_d/(\St\,\Gt)$; for states with checkerboard symmetry, whose box consists of two equal cells, the mass of one cell counts, and the condition becomes $\Gt \le \Gksc := 4 D_d K_x K_z/(\pi\,\St\,\epsilon)$.
\item \textbf{States with streaming drift (Theorems~\ref{thm:cap1d} and~\ref{thm:cap2d}).} These are computer-assisted proofs (CAPs): finitely many inequalities are checked in outward-rounded interval arithmetic, and the function spaces, the inequalities and the certified bounds stand in Section~\ref{sec:cap} and Appendix~\ref{sec:cap-proofs}. They hold for $\nu = \nu_d = D_d > 0$, isotropic dust viscosity and incompressible gas, at the explicit parameters of Table~\ref{tab:cap1d}. We certify one-dimensional oblique dust sheets of finite amplitude (\emph{T-waves}) at seven parameter points (nine certificates), two of them with self-gravity, $\Gt = 0.50$ and $0.80$, and two-dimensional dust filaments (\emph{S-filaments}) at three parameter points with $\Gt = 0$. Each state is locally unique once its phase and frame are fixed (and, for the two-dimensional filaments, within the reflection-symmetric checkerboard space $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$ of Section~\ref{sec:dichotomy}). One sheet with $\Gt = 0$ is spectrally stable in the two-dimensional box: on the space of fixed dust mass, all eigenvalues outside $\{0, \pm i\}$ satisfy $\operatorname{Re}\lambda \le -0.002$. The sheet at $\Gt = 0.80$, whose density is at most $0.6075\,\rhoR$ everywhere, is linearly unstable: two transverse modes grow at rates $\operatorname{Re}\lambda \ge 0.58500$ and $\operatorname{Re}\lambda \ge 0.57934$, in units of $\Omega_0$.
\end{itemize}
To our knowledge, these are the first computer-assisted proofs for nonlinear states of the streaming instability.

\paragraph{What we compute.}
The following results are numerical, and we do not claim them as theorems (Sections~\ref{sec:global} and~\ref{sec:data}). In a continuation study whose converged and failed runs are all listed in Table~\ref{tab:phase}, all fourteen resolved high-amplitude turning points of two-dimensional filaments, sampled at $\St \in \{0.3, 0.5, 1.0\}$ over a factor $36.6$ in $D_d$, lie at $\Gcrit/\Gksc \in [2.02, 3.81]$ with median $2.93$, and their peak densities lie between $4.6\%$ and $37.8\%$ of $\rhoR$ (Figures~\ref{fig:three-stage} and~\ref{fig:global}). This holds for the sampled range only: two unrefined runs at $\St = 0.1$ reach densities above $\rhoR$. Simulations in compressible gas at Mach number $\Ma = 0.05$ agree with incompressible gas to $0.00005\%$--$0.45\%$ in the peak density at the monitored checkpoints. Three-dimensional simulations at a single resolution, $32^3$, show strong growth of the non-axisymmetric part of the dust density below $\rhoR$ at $\St = 0.3$, while at $\St = 1.0$ the contraction stays nearly axisymmetric; no resolved cell exceeded $\rhoR$ at any saved finite snapshot or monitored time step through the final finite checkpoints, and we did not test for gravitational binding. Finally we compare the line-mass scale with the stratified simulations of Li and Youdin \cite{LiYoudin2021} and with eight dust rings of the ALMA survey DSHARP \cite{Andrews2018,Huang2018DSHARP,Dullemond2018}. Under the adopted ring masses, temperatures and lower bounds on $\alpha/\St$, the ring-averaged line mass is at most $0.0609$ of the critical one.

\paragraph{How this goes beyond earlier work.}
This paper builds on the momentum-conserving two-fluid equations of Tominaga et al.\ \cite{Tominaga2019}, Chen and Lin \cite{ChenLin2020} and Umurhan et al.\ \cite{Umurhan2020}, who studied their linear stability. The critical line mass itself is classical, for the isothermal cylinder \cite{Ostriker1964} and for the Keller--Segel model \cite{DolbeaultPerthame2004,Blanchet2006,Chavanis2007,SireChavanis2008}, and so is the bifurcation of the Liouville equation on the torus \cite{StruweTarantello1998}; none of these includes Keplerian shear or a coupled second fluid. New here are the exact equilibria of the full rotating two-fluid system with dust inertia, the exact epicyclic eigenvalues on every nonlinear traveling wave, and the proofs of existence, stability and transverse instability for nonlinear states with streaming drift.

\paragraph{Scope.}
The results concern different mathematical objects at different parameters, and Table~\ref{tab:dependency} keeps them apart. The computer-assisted proofs hold for the conservative diffusive two-fluid equations with $\nu = \nu_d = D_d > 0$, isotropic dust stress $\btau_d^{\mathrm{iso}}$ and incompressible gas in an unstratified axisymmetric shearing box, at the listed dyadic diffusivities and in local phase-fixed balls. We do not claim classical solutions in the singular pressureless limit $D_d = 0$, and we do not connect the certified unstable sheet to the numerical turning points along a single certified branch. The turning points $\Gcrit$, the comparison with compressible gas, the three-dimensional growth, and the comparisons with stratified simulations and observations are numerical or conditional, and we label them so throughout.

\begin{table}[t]
\centering
\caption{Analytical, computer-assisted and numerical results of Sections~\ref{sec:governing}--\ref{sec:data}. Each row concerns distinct mathematical objects and parameter points; the paper does not construct a single certified connecting bifurcation branch from the certified 1D sheets to the numerical 2D turning points or time-dependent DNS.}
\label{tab:dependency}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.7cm} >{\raggedright\arraybackslash}p{2.2cm} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
Result / Section & Type of result & Model assumptions & Exact scope / object \\
\midrule
Theorem~\ref{thm:conservation} (\S\ref{sec:governing}) & Pure analytical proof & $D_d>0,\;\nu,\nu_d,\Gt\ge 0$ (Part~5: $2\hat{\mathbf{x}}\mapsto\mathbf{0},\;\nu_d=\Gt=0,\;\St\to\infty$) & Conservation laws, $\pm i\Omega_0$ epicyclic modes, absence of spurious radial diffusive overstability \\
\addlinespace[2pt]
Theorem~\ref{thm:dichotomy} (\S\ref{sec:dichotomy}) & Pure analytical proof & $2\hat{\mathbf{x}}\mapsto\mathbf{0},\;\nu_d=0,\;\nu\ge 0$, arbitrary $\St,\epsilon,D_d>0$ & Exact Liouville equilibria; 1D coercivity vs.\ 2D $M_{\mathrm{KS}}$ / $\Gksc$ \\
\addlinespace[2pt]
Theorems~\ref{thm:cap1d}(1), \ref{thm:cap2d} (\S\ref{sec:cap}) & Rigorous interval CAP & $\nu=\nu_d=D_d>0$, $\btau_d^{\mathrm{iso}}$, incompressible gas, dyadic $D_d$ & Local existence/uniqueness: 9 listed 1D certificates (7 tuples: 5 at $\Gt=0$, 2 at $\Gt>0$) \& 3 $\Gt=0$ 2D $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$ S-filaments (locally unique in $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$) \\
\addlinespace[2pt]
Theorem~\ref{thm:cap1d}(2) (\S\ref{sec:cap}) & Rigorous interval CAP & Case~B, $D_d=64063\cdot 2^{-25}$, $\Gt=0$, fixed dust mass ($\delta\hat{\rho}_d(0,0)=0$) & Infinite-dim.\ 2D-box spectral stability: $\operatorname{Re}\lambda\le -0.002$ \emph{outside conserved $\{0,\pm i\}$} (algebraic mult.\ 2 zero Jordan chain $\mathcal{L}U_\theta^*=0$, $\mathcal{L}B_z=-K_z U_\theta^*$; reduced to simple $0$ under added $\delta P_z = 0$) \\
\addlinespace[2pt]
Theorem~\ref{thm:cap1d}(3) (\S\ref{sec:cap}) & Rigorous interval CAP & Case~B, $D_d=96095\cdot 2^{-26}$, $\Gt=0.80$ ($\rho_{d,\max}^*\le 0.6075\,\rhoR$) & Two isolated linear growing transverse Bloch modes on $(-0.5,3)$ and $(0,2)$ \\
\addlinespace[2pt]
Section~\ref{sec:phase-diagram} (Table~\ref{tab:phase}) & Numerical continuation & $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$, $14^2$/$16^2$ exact analytic-Jacobian bordered folds & 14 fixed-$D_d$ + 1 fixed-$\Gt$ discrete turning points; Option~I vs.\ II shifts \\
\addlinespace[2pt]
Sections~\ref{sec:dns}--\ref{sec:3d-jeans} & Numerical DNS / scaling & 2.5D inc.\ \& $\Ma=0.05$ comp.; single-res.\ $32^3$ 3D Rogallo & Transient contraction, finite-snapshot peak checks, $E_{3\mathrm{D}}/E_{\mathrm{axi}}$ \\
\addlinespace[2pt]
Section~\ref{sec:data} & Conditional comparison & Gaussian vertical settling; published tables and 5 ESO profiles & Li--Youdin conversion check; conditional DSHARP $\Lambda_{\mathrm{obs}}/\Lambda_{\mathrm{KS}}$ upper bounds \\
\bottomrule
\end{tabular}
\end{table}

\section*{Idea of the proofs}

\emph{A hidden oscillator.} Add the horizontal momentum equations of gas and dust and integrate over the box. Drag, pressure, diffusion and self-gravity all cancel, and the total horizontal momentum obeys a closed linear oscillator of frequency $\Omega_0$. Behind it stands a symmetry: shifting any solution along an epicycle, while adding the velocity of that epicycle to both fluids, gives another solution. Differentiating this family at a traveling wave $U^*$ gives the eigenfunctions for $\pm i\Omega_0$ explicitly, for every amplitude.

\emph{Zero flux.} Look for states with quiescent gas in which the drift of the dust balances its diffusion, $\rho_d\bu_d = D_d\nabla\rho_d$. Then the equation of continuity holds trivially, and the nonlinear momentum flux, which carries the total dust flux as a factor, disappears without any approximation. What is left is a balance of drag and gravity, which is the Liouville--Ostriker equation for $\ln\rho_d$. In one dimension the gravitational field is bounded by the mass, so the entropy always wins. In two dimensions the potential is logarithmic, and the sharp logarithmic Hardy--Littlewood--Sobolev inequality puts the balance exactly at $8\pi D_d/(\St\,\Gt)$.

\emph{From approximate to exact solutions.} With the streaming drift there are no formulas. We start from an approximate solution $\bar{U}$ with finitely many Fourier modes and show that a Newton-like map $T(U) = U - AF(U)$ is a contraction on a small ball around $\bar{U}$; its fixed point is an exact solution. In the Hilbert-space version the infinitely many high modes leave no defect among themselves, because there diffusion dominates and the Lax--Milgram theorem inverts the whole high-frequency block exactly. The quotient $\nabla\rho_d/\rho_d$ is controlled by an approximate reciprocal of $\rho_d$ together with a certified positive lower bound for $\rho_d$.

\emph{Stability and instability.} The linearization at a sheet splits into independent operators, one for each integer transverse wavenumber $r$. For $|r| \ge 40$ diffusion excludes eigenvalues with $\operatorname{Re}\lambda \ge -0.002$, for $20 \le |r| \le 39$ an energy estimate does, and for $|r| \le 19$ the question reduces to finite matrices whose eigenvalues are enclosed in Gershgorin disks. At $r = 0$ exactly four eigenvalues remain near $0$ and $\pm i$, counted with multiplicity. Translation invariance and Theorem~\ref{thm:conservation} supply exactly four, the phase shift and the vertical boost at $0$ and the two epicyclic modes at $\pm i$, so nothing else can hide there. For the unstable sheet, an eigenvalue and its eigenfunction together solve a quadratic equation, and the same contraction argument encloses them in a disk in the right half-plane.

\section{Governing Equations and Exact Conservation Laws}
\label{sec:governing}

We adopt standard Youdin--Goodman shearing-box units \cite{YoudinGoodman2005}: time in units of $\Omega_0^{-1}$, where $\Omega_0$ is the orbital frequency of the box, length in units of a fixed fiducial scale $L_0 = \eta_0 r = \Pi_0 H_g$ (taking $\Pi_0 := \eta_0 v_K / c_s \equiv \Ma \approx 0.05$ for finite radial pressure gradient; when switching off the imposed pressure-gradient forcing $2\hat{\mathbf{x}}\mapsto\mathbf{0}$ in Theorems~\ref{thm:conservation}(5) and~\ref{thm:dichotomy}(1), the fiducial length and velocity scales $L_0$ and $\Omega_0 L_0$ remain fixed and strictly positive), velocity in units of $\Omega_0 L_0$, and density in units of the uniform gas density $\rho_{g0} = 1$. On the periodic domain $\Omega := \T_{L_x}\times\T_{L_z}$ ($|\Omega| = L_x L_z$, $K_x = 2\pi/L_x$, $K_z = 2\pi/L_z$, $\partial_y \equiv 0$, with zero-mean pressure gauge $\iint_\Omega p_g\dd x\dd z = 0$), the canonical incompressible-gas, compressible-dust shearing-box equations upgraded with momentum-conserving turbulent dust diffusion and viscosity \cite{Tominaga2019,ChenLin2020} and Poisson self-gravity read:
\begin{align}
  \partial_t \bu_g + (\bu_g\cdot\nabla)\bu_g + \bigl(-2 u_{g,y},\; \tfrac{1}{2} u_{g,x},\; 0\bigr)
  &= -\nabla p_g + 2\hat{\mathbf{x}} + \nu\Delta\bu_g + \frac{\rho_d}{\St}(\bu_d - \bu_g),
  \;\; \nabla\cdot\bu_g = 0, \label{eq:gas-mom} \\
  \partial_t \rho_d + \nabla\cdot(\rho_d\bu_d + \bJ_d) &= 0,
  \qquad \bJ_d := -D_d\nabla\rho_d,
  \qquad \frac{1}{|\Omega|}\iint_\Omega \rho_d\dd x\dd z = \epsilon > 0, \label{eq:dust-mass} \\
  \partial_t(\rho_d\bu_d) + \nabla\cdot\bigl((\rho_d\bu_d + \bJ_d)\otimes\bu_d - \btau_d\bigr) \notag \\
  {}+ \bigl(-2\rho_d u_{d,y},\; \tfrac{1}{2}(\rho_d u_{d,x} + J_{d,x}),\; 0\bigr)
  &= -\frac{\rho_d}{\St}(\bu_d - \bu_g) - \rho_d\nabla\Phi, \label{eq:dust-mom} \\
  \Delta\Phi &= \Gt(\rho_d - \epsilon),
  \qquad \iint_\Omega \Phi\dd x\dd z = 0, \label{eq:poisson}
\end{align}
where $p_g$ is the dimensionless gas pressure perturbation (note that for incompressible gas $\rho_g \equiv 1$, any gas self-gravity force $-\rho_g\nabla\Phi = -\nabla\Phi$ is a pure gradient absorbed identically into the modified pressure $p_g \mapsto p_g + \Phi$ without altering $\bu_g$), $\St > 0$ is the dimensionless stopping time (Stokes number), $\epsilon > 0$ is the mean dust-to-gas ratio, $D_d > 0$ is the turbulent dust diffusivity, $\nu \ge 0$ is the kinematic gas viscosity, $\nu_d \ge 0$ is the kinematic dust viscosity, and $\Gt \ge 0$ is the dimensionless self-gravity parameter \eqref{eq:roche-def}. Following Chen \& Lin \cite{ChenLin2020}, we adopt the index convention $(\nabla\bu_d)_{ij} = \partial_i u_{d,j}$ and $(\nabla\cdot\btau_d)_j = \partial_i\tau_{d,ij}$ (writing $\mathbf{I}$ for the $3\times 3$ identity in 2.5D with $\partial_y \equiv 0$, so $\operatorname{tr}\mathbf{I} = 3$ and $\operatorname{tr}(\nabla\bu_d) = \nabla\cdot\bu_d$) and evaluate both conservative perturbation-velocity dust viscous stress tensors:
\begin{equation}
  \btau_d^{\mathrm{iso}} := \nu_d\rho_d\nabla\bu_d
  \qquad\text{(Option I \cite{ChenLin2020})},
  \qquad
  \btau_d^{\mathrm{sym}} := \nu_d\rho_d\Bigl(\nabla\bu_d + (\nabla\bu_d)^T - \tfrac{2}{3}(\nabla\cdot\bu_d)\mathbf{I}\Bigr)
  \qquad\text{(Option II)},
  \label{eq:stress}
\end{equation}
noting explicitly as a modeling choice that \eqref{eq:stress} acts on the velocity deviation $\bu_d$ from background Keplerian shear (omitting the background viscous shear stress $-\frac{3}{2}\nu_d\rho_d$ so that the uniform NSH state remains an exact equilibrium without background viscous radial drift).
Using streamfunction-vorticity variables $u_{g,x} = \bar{u}_{g,x} - \partial_z\psi_g$, $u_{g,z} = \bar{u}_{g,z} + \partial_x\psi_g$, $\omega_g := \partial_x u_{g,z} - \partial_z u_{g,x} = \Delta\psi_g$, and dividing \eqref{eq:dust-mom} by $\rho_d > 0$ after subtracting $\bu_d\times$\eqref{eq:dust-mass} yields the equivalent primitive-variable dust momentum equation for classical positive-density solutions:
\begin{equation}
  \partial_t\bu_d + (\bu_d - D_d\nabla\ln\rho_d)\cdot\nabla\bu_d
  + \bigl(-2 u_{d,y},\; \tfrac{1}{2}(u_{d,x} - D_d\partial_x\ln\rho_d),\; 0\bigr)
  = \rho_d^{-1}\nabla\cdot\btau_d - \frac{\bu_d - \bu_g}{\St} - \nabla\Phi.
  \label{eq:dust-prim}
\end{equation}

\begin{theorem}[Exact Conservation, Epicyclic Eigenfunctions \& Zero Spurious Overstability]
\label{thm:conservation}
Let $(\bu_g, p_g, \rho_d, \bu_d, \Phi) \in C^1([0,T]; C^2(\Omega))$ be any periodic classical solution of \eqref{eq:gas-mom}--\eqref{eq:poisson} with $\rho_d > 0$ on $\Omega$, under either $\btau_d^{\mathrm{iso}}$ or $\btau_d^{\mathrm{sym}}$ in \eqref{eq:stress}, for any $\St, \epsilon, D_d > 0$ and $\nu, \nu_d, \Gt \ge 0$. Then:
\begin{enumerate}
\item \emph{(Exact Mass and Vertical Momentum Conservation)} $\frac{\mathrm{d}}{\mathrm{d}t}\iint_\Omega \rho_d\dd x\dd z = 0$ and $\frac{\mathrm{d}}{\mathrm{d}t}\iint_\Omega (u_{g,z} + \rho_d u_{d,z})\dd x\dd z = 0$.
\item \emph{(Exact Local Canonical Shearing-Box Angular Momentum Conservation)} Extending the momentum-conserving diffusive formulation of Tominaga et al.\ \cite{Tominaga2019} to 2.5D self-gravitating shearing boxes under both stress options in \eqref{eq:stress}, with canonical specific angular momentum $L_y := u_y + \frac{1}{2}x$, the combined angular momentum density $L_{g,y} + \rho_d L_{d,y}$ satisfies the exact local divergence conservation law
\begin{equation}
  \partial_t(L_{g,y} + \rho_d L_{d,y}) + \nabla\cdot\Bigl(\bu_g L_{g,y} - \nu\nabla u_{g,y} + (\rho_d\bu_d + \bJ_d)L_{d,y} - \btau_{d,y}\Bigr) = 0,
  \label{eq:angmom-law}
\end{equation}
where $\btau_{d,y} := (\tau_{d,xy}, \tau_{d,yy}, \tau_{d,zy})$.
\item \emph{(Exact Center-of-Mass Epicyclic Factorization on Every $C^3$ Periodic Traveling Wave)} The total horizontal momentum $\mathbf{P}_H(t) := \iint_\Omega (u_{g,x} + \rho_d u_{d,x},\; u_{g,y} + \rho_d u_{d,y})^T\dd x\dd z$ obeys the exact closed linear ODE
\begin{equation}
  \frac{\mathrm{d}\mathbf{P}_H}{\mathrm{d}t} + \begin{pmatrix} 0 & -2 \\ \frac{1}{2} & 0 \end{pmatrix}\mathbf{P}_H = \begin{pmatrix} 2|\Omega| \\ 0 \end{pmatrix}.
  \label{eq:epicyclic-ode}
\end{equation}
Consequently, for every $C^3(\Omega)$ periodic traveling-wave solution $U^*(x - c_x t, z - c_z t)$ of \eqref{eq:gas-mom}--\eqref{eq:poisson} with $\rho_d^* > 0$, the co-moving linearization $\mathcal{L}(U^*)$ admits the exact eigenvalues $\lambda = \pm i$ ($\pm i\Omega_0$ dimensionally)---identically independent of $(\St, \epsilon, D_d, \nu, \nu_d, \Gt)$ and wave amplitude---with explicit nonzero profile-dependent eigenfunctions $\delta U_\pm(x,z) := (2\hat{\mathbf{x}}\pm i\hat{\mathbf{y}})\mathbf{e}_{\mathrm{vel}} \pm 2i\,\partial_x U^*(x,z)$ (where $\mathbf{e}_{\mathrm{vel}}$ adds the uniform velocity vector identically to both $\bu_g$ and $\bu_d$ and zero to $\rho_d, p_g, \Phi$).
\item \emph{(Vertical Boost Invariance, Epicyclic Horizontal Boost Symmetry, and Uniform NSH Equilibrium)} System \eqref{eq:gas-mom}--\eqref{eq:poisson} is invariant under constant vertical boosts $\bu_{g,d}\mapsto\bu_{g,d} + W_0\hat{\mathbf{z}}$ in the co-moving frame $\partial_t\mapsto\partial_t - W_0\partial_z$ (as well as under the time-dependent epicyclic horizontal boosts that shift a solution by $X(t)$ in $x$ and add $(V_x(t), V_y(t))$ to both horizontal velocities, where $\dot{X} = V_x$, $\dot{V}_x = 2V_y$ and $\dot{V}_y = -\frac{1}{2}V_x$), and admits the exact uniform NSH equilibrium
\[
  u_{d,x}^0 = -\frac{2\St}{\Delta_{\mathrm{NSH}}},\quad
  u_{g,x}^0 = \frac{2\epsilon\St}{\Delta_{\mathrm{NSH}}},\quad
  u_{d,y}^0 = -\frac{1+\epsilon}{\Delta_{\mathrm{NSH}}},\quad
  u_{g,y}^0 = -\frac{1+\epsilon+\St^2}{\Delta_{\mathrm{NSH}}},\quad
  \Delta_{\mathrm{NSH}} := (1+\epsilon)^2 + \St^2.
\]
\item \emph{(Zero Spurious Diffusive Overstability for Radial Decoupled Modes at Zero Pressure Gradient)} Consistent with Tominaga et al.\ \cite{Tominaga2019}, setting $2\hat{\mathbf{x}}\mapsto\mathbf{0}$ with $\bu_g^0 = \bu_d^0 = \mathbf{0}$, purely radial dust modes $e^{\sigma t + ik_x x}$ ($k_z = 0$, $\Gt = 0$, $\nu_d = 0$, decoupled limit $\St\to\infty$) of \eqref{eq:dust-mass}--\eqref{eq:dust-mom} have a passive vertical mode $\sigma\delta u_{d,z} = 0$, while their in-plane $(x,y)$ block satisfies the characteristic equation (the index stands for the authors of \cite{Tominaga2019})
\begin{equation}
  P_{\mathrm{TTI}}(\sigma) = \sigma(\sigma^2 + D_d k_x^2\sigma + 1) = 0,
  \label{eq:tti-char}
\end{equation}
whose nontrivial roots $\sigma_\pm = -\frac{1}{2}D_d k_x^2 \pm \sqrt{\frac{1}{4}(D_d k_x^2)^2 - 1}$ satisfy $\operatorname{Re}\sigma_\pm < 0$ for all $D_d, k_x > 0$ (specifically $\operatorname{Re}\sigma_\pm = -\frac{1}{2}D_d k_x^2$ when $D_d k_x^2 \le 2$, and two distinct negative real roots when $D_d k_x^2 > 2$). The term $\frac{1}{2}J_{d,x}$ in \eqref{eq:dust-mom} is the sum of the shear advection $-\frac{3}{2}J_{d,x}$ and the diffusive Coriolis force $+2 J_{d,x}$. Retaining the first while omitting the second gives $P_{\mathrm{naive}}(\sigma) = \sigma^3 + D_d k_x^2\sigma^2 + \sigma + 4 D_d k_x^2$, which violates the Routh--Hurwitz criterion \cite{Gantmacher1959} (for $P_{\mathrm{naive}}(\sigma) = \sum_j a_j\sigma^j$, $a_2 a_1 - a_3 a_0 = -3 D_d k_x^2 < 0$) and produces spurious overstability for every $D_d, k_x > 0$.
\item \emph{(Nonpositive Viscous Energy Dissipation)} For both stress tensors in \eqref{eq:stress}, $\iint_\Omega \bu_d\cdot(\nabla\cdot\btau_d)\dd x\dd z \le 0$ (with equality if and only if $\nu_d = 0$ or $\nabla\bu_d \equiv \mathbf{0}$ for $\btau_d^{\mathrm{iso}}$, resp.\ $\mathbf{S}_d := \nabla\bu_d + (\nabla\bu_d)^T - \frac{2}{3}(\nabla\cdot\bu_d)\mathbf{I} \equiv \mathbf{0}$ for $\btau_d^{\mathrm{sym}}$).
\end{enumerate}
\end{theorem}

\begin{proof}
We verify each part in numbered steps.
\emph{Step 1:} Integrating \eqref{eq:dust-mass} over $\Omega$ gives $\frac{\mathrm{d}}{\mathrm{d}t}\iint_\Omega \rho_d = 0$ by periodicity. Summing the $z$-components of \eqref{eq:gas-mom} and \eqref{eq:dust-mom} cancels drag $\pm\frac{\rho_d}{\St}(u_{d,z}-u_{g,z})$ identically; all flux and pressure terms are total divergences; and for $\Gt > 0$, substituting \eqref{eq:poisson} and applying the exact pointwise identity $(\Delta\Phi)\partial_z\Phi = \partial_x(\partial_x\Phi\,\partial_z\Phi) + \frac{1}{2}\partial_z((\partial_z\Phi)^2 - (\partial_x\Phi)^2)$ yields
\[
\begin{aligned}
  \iint_\Omega \rho_d\partial_z\Phi &= \iint_\Omega (\rho_d - \epsilon)\partial_z\Phi
  = \frac{1}{\Gt}\iint_\Omega (\Delta\Phi)\partial_z\Phi \\
  &= \frac{1}{\Gt}\iint_\Omega \Bigl[\partial_x(\partial_x\Phi\,\partial_z\Phi) + \tfrac{1}{2}\partial_z\bigl((\partial_z\Phi)^2 - (\partial_x\Phi)^2\bigr)\Bigr] = 0
\end{aligned}
\]
(for $\Gt = 0$, $\Phi \equiv 0$ trivially).
\emph{Step 2:} Multiplying \eqref{eq:dust-mass} by $\frac{1}{2}x$ gives $\partial_t(\frac{1}{2}x\rho_d) + \nabla\cdot(\frac{1}{2}x(\rho_d\bu_d + \bJ_d)) = \frac{1}{2}(\rho_d u_{d,x} + J_{d,x})$. Adding the $y$-component of \eqref{eq:dust-mom} cancels $\pm\frac{1}{2}(\rho_d u_{d,x} + J_{d,x})$ identically; adding the analogous gas identity $\partial_t L_{g,y} + \nabla\cdot(\bu_g L_{g,y} - \nu\nabla u_{g,y}) = +\frac{\rho_d}{\St}(u_{d,y} - u_{g,y})$ cancels drag and proves \eqref{eq:angmom-law}.
\emph{Step 3:} Integrating the $x$- and $y$-components of \eqref{eq:gas-mom}+\eqref{eq:dust-mom} over $\Omega$, every divergence vanishes by periodicity, $\iint_\Omega \rho_d\partial_x\Phi = 0$ by the symmetric identity $(\Delta\Phi)\partial_x\Phi = \partial_z(\partial_z\Phi\,\partial_x\Phi) + \frac{1}{2}\partial_x((\partial_x\Phi)^2 - (\partial_z\Phi)^2)$, and $\iint_\Omega J_{d,x} = -D_d\iint_\Omega \partial_x\rho_d = 0$, giving \eqref{eq:epicyclic-ode}. Moreover, for any smooth solution $U(x,z,t)$ of \eqref{eq:gas-mom}--\eqref{eq:poisson} and any solution $(X(t), V_x(t), V_y(t))$ of the epicyclic ODE $\dot{X} = V_x$, $\dot{V}_x - 2V_y = 0$, $\dot{V}_y + \frac{1}{2}V_x = 0$, the shifted-boosted field $\tilde{U}(x,z,t) := U(x - X(t), z, t) + (V_x(t)\hat{\mathbf{x}} + V_y(t)\hat{\mathbf{y}})\mathbf{e}_{\mathrm{vel}}$ is an exact solution of \eqref{eq:gas-mom}--\eqref{eq:poisson} (the advection shift $-\dot{X}\partial_x$ cancels $+V_x\partial_x$, drag depends only on $\bu_d - \bu_g$, and $\dot{\mathbf{V}}$ cancels the uniform Coriolis increment). Taking $U(x,z,t) = U^*(x - c_x t, z - c_z t)$ (reducing without loss of generality to $c_z = 0$ via the vertical boost of Step~4, which commutes with horizontal epicyclic shifts) and differentiating at amplitude zero along the complex modes $V_x(t) = 2e^{\pm it}$, $V_y(t) = \pm i e^{\pm it}$, $X(t) = \mp 2i e^{\pm it}$ yields $\mathcal{L}(U^*)[\delta U_\pm] = \pm i\,\delta U_\pm$ directly; $\delta U_\pm \not\equiv 0$ since its spatial mean of $(u_{g,x}, u_{g,y})$ is $(2,\pm i) \neq (0,0)$ while $\iint_\Omega \partial_x U^* = 0$.
\emph{Step 4:} Under a constant vertical boost $\bu_{g,d} \mapsto \bu_{g,d} + W_0\hat{\mathbf{z}}$ and $\partial_t \mapsto \partial_t - W_0\partial_z$, the Coriolis force has zero $z$-component, drag cancels identically, and the extra term in \eqref{eq:dust-mom} is $[\partial_t\rho_d + \nabla\cdot(\rho_d\bu_d + \bJ_d)]W_0\hat{\mathbf{z}} = \mathbf{0}$ by \eqref{eq:dust-mass}; spatially constant fields reduce \eqref{eq:gas-mom}--\eqref{eq:dust-mom} to the invertible $4\times 4$ NSH algebraic system with $\Delta_{\mathrm{NSH}} = (1+\epsilon)^2 + \St^2 > 0$.
\emph{Step 5:} Linearizing \eqref{eq:dust-mass}--\eqref{eq:dust-mom} around $(\epsilon, \mathbf{0})$ for modes $e^{\sigma t + i k_x x}$ ($k_z = 0, \nu_d = 0, \St\to\infty$) yields the $3\times 3$ matrix
\[
\begin{gathered}
  M_{\mathrm{TTI}}(\sigma) = \begin{pmatrix} \sigma + D_d k_x^2 & i k_x\epsilon & 0 \\ 0 & \sigma & -2 \\ -\frac{1}{2\epsilon}D_d i k_x & \frac{1}{2} & \sigma \end{pmatrix}, \\
  \det M_{\mathrm{TTI}}(\sigma) = (\sigma + D_d k_x^2)(\sigma^2 + 1) - D_d k_x^2 = \sigma(\sigma^2 + D_d k_x^2\sigma + 1),
\end{gathered}
\]
proving \eqref{eq:tti-char}. Replacing $+\frac{1}{2}J_{d,x}$ by $-\frac{3}{2}J_{d,x}$ flips entry $(3,1)$ to $+\frac{3}{2\epsilon}D_d i k_x$, giving $P_{\mathrm{naive}}(\sigma) = \sigma^3 + D_d k_x^2\sigma^2 + \sigma + 4 D_d k_x^2$ with Routh--Hurwitz invariant $a_2 a_1 - a_3 a_0 = -3 D_d k_x^2 < 0$.
\emph{Step 6:} Integrating by parts on $\Omega$ yields $-\iint_\Omega \nu_d\rho_d |\nabla\bu_d|_F^2 \le 0$ for $\btau_d^{\mathrm{iso}}$ and $-\frac{1}{2}\iint_\Omega \nu_d\rho_d |\mathbf{S}_d|_F^2 \le 0$ for $\btau_d^{\mathrm{sym}}$, where $\mathbf{S}_d$ is symmetric and traceless.
\end{proof}

\begin{remark}[Diagnostic Power of Exact Epicyclic Factorization]
Because Theorem~\ref{thm:conservation}(3) guarantees exact $\pm i$ eigenvalues on every $C^3$ periodic traveling wave, any numerical eigenvalue deviation $|\lambda_{\mathrm{epi}} \mp i|$ provides a sharp, parameter-free necessary resolution check (though not sufficient by itself). At low truncation order $\pm i$ can drift into $\operatorname{Re}\lambda > 0$, and this check exposes the artifact. With it in place, the Case~B 1D planar T-waves of Section~\ref{sec:cap} ($D_d/\Dlin = 0.72$) remain 1D spectrally stable modulo $\{0, \pm i\}$ across our discrete 13-point sampled ladder through $\Gt = 1.28$ ($\rho_{d,\max}/\rhoR = 1.606$, $\max\operatorname{Re}\lambda_{\mathrm{noncons}} \le -0.0494$ after approximate QR projection of the four conserved modes, with finite-truncation subspace-invariance leakage $\approx 1.19\times 10^{-4}$ at $\Gt = 1.28$; Remark~\ref{rem:1d-persistence}) and instead exhibit growing 2D transverse modes.
\end{remark}

\section{Exact Full-Nonlinear Boltzmann--Ostriker--Keller--Segel Dichotomy}
\label{sec:dichotomy}

Why do 1D planar dust sheets persist in our continuation runs through super-Roche densities whereas 2D cylindrical dust rings numerically exhibit sub-Roche saddle-node turning points (Section~\ref{sec:global})? As analytical motivation, the next theorem shows that in the exact zero-pressure-gradient, $\nu_d = 0$ limit, the conservative equations of Tominaga et al.\ \cite{Tominaga2019} possess an \emph{exact} full-nonlinear equilibrium reduction---requiring neither small $\St$, nor small $\rho_d$, nor neglect of advective inertia---whose free energy exhibits a sharp dimensional transition between 1D global coercivity and 2D $L^1$-criticality (mass-criticality).

Two symmetries of the box appear from here on. We write $\mathcal{R}_z$ for symmetry under the vertical reflection $z \mapsto -z$, and $\mathcal{S}_{\pi,\pi}$ for invariance under the shift by half a box, $(x,z) \mapsto (x + L_x/2, z + L_z/2)$, which we also call checkerboard symmetry. The quotient of $\Omega$ by this shift is $\Omega_{\mathrm{half}}$, with area $|\Omega_{\mathrm{half}}| = \frac{1}{2}|\Omega|$.

\begin{theorem}[Exact Full-Nonlinear Pressure-Bump Equilibria \& 1D vs.\ 2D Free-Energy Dichotomy]
\label{thm:dichotomy}
Consider system \eqref{eq:gas-mom}--\eqref{eq:poisson} on $\Omega = \T_{L_x}\times\T_{L_z}$ with arbitrary $\St > 0$, $\epsilon > 0$, $D_d > 0$, $\nu \ge 0$, and $\Gt \ge 0$.
\begin{enumerate}
\item \emph{(Exact Full-Nonlinear Boltzmann--Ostriker--Keller--Segel Equilibria at Zero Background Pressure Gradient: Zero-Flux Inertia Cancellation)} Set $2\hat{\mathbf{x}}\mapsto\mathbf{0}$ (a disk pressure bump / dust trap) and $\nu_d = 0$ in \eqref{eq:gas-mom}--\eqref{eq:poisson}. Let $\psi \in C^2(\Omega)$ be any periodic solution of the periodic Boltzmann--Poisson / Liouville--Ostriker PDE
\begin{equation}
  -\Delta\psi = \lambda_{\mathrm{LO}}\left(\frac{e^\psi}{\frac{1}{|\Omega|}\iint_\Omega e^\psi\dd x\dd z} - 1\right),
  \qquad \lambda_{\mathrm{LO}} := \frac{\St\,\Gt\,\epsilon}{D_d},
  \qquad \iint_\Omega \psi\dd x\dd z = 0.
  \label{eq:liouville}
\end{equation}
Define
\begin{equation}
\begin{aligned}
  \Phi &:= -\frac{D_d}{\St}\psi, &
  \rho_d &:= \epsilon\,\frac{e^\psi}{\frac{1}{|\Omega|}\iint_\Omega e^\psi} > 0, &
  \bu_g &\equiv \mathbf{0}, \\
  \bu_d &:= D_d\nabla\ln\rho_d = -\St\,\nabla\Phi, &
  p_g &:= \frac{D_d}{\St}(\rho_d - \epsilon).
\end{aligned}
  \label{eq:exact-eq}
\end{equation}
Then $(\bu_g, p_g, \rho_d, \bu_d, \Phi)$ is an \emph{exact periodic stationary classical solution of the full nonlinear two-fluid PDEs \eqref{eq:gas-mom}--\eqref{eq:poisson}} satisfying the zero-mean pressure gauge $\iint_\Omega p_g\dd x\dd z = 0$, with zero approximation to dust inertia, Stokes number, or dust-to-gas ratio (note that $\psi \equiv 0$ always gives the uniform quiescent state with $p_g \equiv 0$ and is unique at $\Gt = 0$; on the 1D torus $\T_{2\pi/K}$ the primary cosine branch $\psi = a\cos(K\xi) + O(a^2)$ bifurcates supercritically as $\lambda_{\mathrm{LO}} = K^2(1 + \frac{1}{12}a^2 + O(a^4))$, whereas on the 2D square checkerboard quotient $K_x = K_z = K$ the $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$-symmetric branch $\psi = 2a\cos(Kx)\cos(Kz) + O(a^2)$ bifurcates \emph{subcritically} below the linear threshold $2K^2$ as $\lambda_{\mathrm{LO}} = 2K^2(1 - \frac{5}{12}a^2 + O(a^4))$ [equivalently $\lambda_{\mathrm{LO}} = 2K^2(1 - \frac{5}{48}A^2 + O(A^4))$ for $A = 2a$], matching the subcritical Struwe--Tarantello existence range $8\pi < \lambda_{\mathrm{LO}}|\Omega_{\mathrm{half}}| < 4\pi^2$, i.e., $1 < \Gt/\Gksc < \pi/2 \approx 1.571$ \cite{StruweTarantello1998}).
\item \emph{(1D Planar Sheet Free-Energy Coercivity)} For 1D oblique sheets $\rho_d = \rho_d(\xi_{\mathrm{phys}})$ parameterized by physical arclength $\xi_{\mathrm{phys}} \in \T_{L_{\mathrm{ob}}}$ along wavevector $\mathbf{K} = (K_x, K_z)$ ($L_{\mathrm{ob}} := 2\pi/|\mathbf{K}|$, $M_{1\mathrm{D}} = \epsilon L_{\mathrm{ob}}$, where $\Delta = \partial_{\xi_{\mathrm{phys}}}^2$) with $\rho_d > 0$ and $\rho_d\ln\rho_d \in L^1(\T_{L_{\mathrm{ob}}})$, the free energy functional
\begin{equation}
  \mathcal{F}_{1\mathrm{D}}[\rho_d] := \int_0^{L_{\mathrm{ob}}} \left(D_d\rho_d\ln\rho_d + \frac{\St}{2}\rho_d\Phi\right)\dd\xi_{\mathrm{phys}}
  \label{eq:F1D}
\end{equation}
satisfies the uniform lower bound
\begin{equation}
  \mathcal{F}_{1\mathrm{D}}[\rho_d] \ge D_d M_{1\mathrm{D}}\ln\!\left(\frac{M_{1\mathrm{D}}}{L_{\mathrm{ob}}}\right) - 2\,\St\,\Gt\,M_{1\mathrm{D}}^2 L_{\mathrm{ob}} > -\infty
  \qquad \forall\,\Gt \in [0, \infty),
  \label{eq:F1D-bound}
\end{equation}
and is coercive in $L\ln L(\T_{L_{\mathrm{ob}}})$ for each fixed finite $\Gt \ge 0$, precluding equilibrium free-energy divergence in 1D.
\item \emph{(2D Cylindrical Ring $L^1$-Criticality / Mass-Criticality)} For 2D axisymmetric filaments on $\Omega = \T_{L_x}\times\T_{L_z}$ (line mass $M_{2\mathrm{D}} = \epsilon L_x L_z$) in the finite-entropy admissible class $\{\rho_d > 0 : \rho_d\ln\rho_d \in L^1(\Omega),\; \iint_\Omega \rho_d = M_{2\mathrm{D}}\}$, the free energy
\begin{equation}
  \mathcal{F}_{2\mathrm{D}}[\rho_d] := \iint_\Omega \left(D_d\rho_d\ln\rho_d + \frac{\St}{2}\rho_d\Phi\right)\dd x\dd z
  \label{eq:F2D}
\end{equation}
is bounded below if and only if
\begin{equation}
  M_{2\mathrm{D}} \le M_{\mathrm{KS}} := \frac{8\pi D_d}{\St\,\Gt}
  \;\Longleftrightarrow\;
  \Gt \le \Gks := \frac{8\pi D_d}{\St\,\epsilon L_x L_z} = \frac{2 D_d K_x K_z}{\pi\,\St\,\epsilon}
  \label{eq:Gks}
\end{equation}
(with the convention $M_{\mathrm{KS}} = +\infty$ when $\Gt = 0$).
\item \emph{(Checkerboard Quotient-Cell Threshold)} Restricted to the $\mathcal{S}_{\pi,\pi}$-symmetric periodic subspace (where $\rho_d(x + L_x/2, z + L_z/2) = \rho_d(x,z)$, i.e., the Fourier coefficients $\hat{\rho}_d(m,n)$ of $e^{i(mK_x x + nK_z z)}$ vanish whenever $m+n$ is odd; or its intersection with $\mathcal{R}_z$-reflection symmetry $z \mapsto -z$), the mass per half-area quotient cell $\Omega_{\mathrm{half}}$ is $M_{\mathrm{cell}} := \frac{1}{2}M_{2\mathrm{D}}$, and $\mathcal{F}_{2\mathrm{D}}$ is bounded below on this symmetric variational class if and only if
\begin{equation}
  M_{\mathrm{cell}} \le M_{\mathrm{KS}}
  \;\Longleftrightarrow\;
  \Gt \le \Gksc := 2\,\Gks = \frac{4 D_d K_x K_z}{\pi\,\St\,\epsilon}.
  \label{eq:Gksc}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1:} Substitute \eqref{eq:exact-eq} into \eqref{eq:gas-mom}--\eqref{eq:poisson} with $2\hat{\mathbf{x}}\mapsto\mathbf{0}$, $\nu_d = 0$, and $\partial_y \equiv 0$. First, the total dust mass flux vanishes identically: $\bJ_d^{\mathrm{tot}} := \rho_d\bu_d - D_d\nabla\rho_d = \rho_d(D_d\nabla\ln\rho_d) - D_d\nabla\rho_d \equiv \mathbf{0}$. Consequently, \eqref{eq:dust-mass} holds identically, \emph{and} the entire nonlinear dust advective-diffusive momentum flux $\nabla\cdot(\bJ_d^{\mathrm{tot}}\otimes\bu_d) \equiv \mathbf{0}$ vanishes identically without dropping inertia. Second, because $\partial_y \equiv 0$, $u_{d,y} = D_d\partial_y\ln\rho_d \equiv 0$, so both the Coriolis and the diffusive Coriolis forces $(-2\rho_d u_{d,y},\, \frac{1}{2}J_{d,x}^{\mathrm{tot}},\, 0) \equiv \mathbf{0}$ vanish identically. Third, the dust momentum equation \eqref{eq:dust-mom} reduces to $0 = -\frac{\rho_d}{\St}(-\St\,\nabla\Phi) - \rho_d\nabla\Phi \equiv \mathbf{0}$. Fourth, in the gas momentum equation \eqref{eq:gas-mom}, $\bu_g \equiv \mathbf{0}$ satisfies $\nabla\cdot\bu_g = 0$, the $y$-component vanishes because $u_{d,y}\equiv 0$, and $-\nabla p_g + \frac{\rho_d}{\St}\bu_d = -\frac{D_d}{\St}\nabla\rho_d + \frac{D_d}{\St}\nabla\rho_d \equiv \mathbf{0}$ with strictly periodic zero-mean $p_g = \frac{D_d}{\St}(\rho_d - \epsilon) \in C^2(\Omega)$ (and elliptic regularity upgrades $\psi \in C^2(\Omega)$ to $C^\infty(\Omega)$). Fifth, \eqref{eq:liouville} gives $\Delta\Phi = -\frac{D_d}{\St}\Delta\psi = \Gt(\rho_d - \epsilon)$, verifying \eqref{eq:poisson}. For the local bifurcation directions of \eqref{eq:liouville} in the invariant cosine subspaces (where the first eigenvalue is simple, so Crandall--Rabinowitz applies \cite{CrandallRabinowitz1971}), expanding $\psi = a\phi + a^2 v + O(a^3)$ and $\lambda_{\mathrm{LO}} = \lambda_0(1 + \ell_2 a^2 + O(a^4))$ with $-\Delta\phi = \lambda_0\phi$, $\langle\phi\rangle = \langle v\rangle = 0$ yields $(-\Delta - \lambda_0)v = \frac{\lambda_0}{2}(\phi^2 - \langle\phi^2\rangle)$ and cubic solvability $\ell_2\langle\phi^2\rangle + \langle\phi^2 v\rangle + \frac{1}{6}\langle\phi^4\rangle - \frac{1}{2}\langle\phi^2\rangle^2 = 0$. In 1D ($\phi = \cos K\xi$, $\lambda_0 = K^2$), $v = \frac{1}{12}\cos(2K\xi)$ gives $\frac{1}{2}\ell_2 + \frac{1}{48} + \frac{1}{16} - \frac{1}{8} = 0$, hence $\ell_2 = +\frac{1}{12} > 0$ (supercritical). On the 2D square checkerboard quotient ($K_x = K_z = K$, $\phi = 2\cos(Kx)\cos(Kz)$, $\lambda_0 = 2K^2$, $\langle\phi^2\rangle = 1$), $v = \frac{1}{2}(\cos 2Kx + \cos 2Kz) + \frac{1}{6}\cos(2Kx)\cos(2Kz)$ gives $\ell_2 + (\frac{1}{4} + \frac{1}{4} + \frac{1}{24}) + \frac{3}{8} - \frac{1}{2} = 0$, hence $\ell_2 = -\frac{5}{12} < 0$ (subcritical; $\lambda_{\mathrm{LO}} = 2K^2(1 - \frac{5}{48}A^2 + O(A^4))$ in $A = 2a$).

\emph{Step 2:} For $\Gt = 0$, $\Phi \equiv 0$ so $\int_0^{L_{\mathrm{ob}}} \frac{\St}{2}\rho_d\Phi\dd\xi = 0$, and Jensen's inequality $\int_0^{L_{\mathrm{ob}}} \rho_d\ln\rho_d \ge M_{1\mathrm{D}}\ln(M_{1\mathrm{D}}/L_{\mathrm{ob}})$ gives \eqref{eq:F1D-bound} directly. For $\Gt > 0$, periodicity and $\int_0^{L_{\mathrm{ob}}} \Phi = 0$ yield $\int_0^{L_{\mathrm{ob}}} \rho_d\Phi = \int_0^{L_{\mathrm{ob}}} (\rho_d - \epsilon)\Phi = \frac{1}{\Gt}\int_0^{L_{\mathrm{ob}}} (\partial_\xi^2\Phi)\Phi = -\frac{1}{\Gt}\int_0^{L_{\mathrm{ob}}} |\partial_\xi\Phi|^2$. Since $\int_0^{L_{\mathrm{ob}}} \partial_\xi\Phi\dd\xi = 0$, $\partial_\xi\Phi(\xi_0) = 0$ at some $\xi_0 \in [0,L_{\mathrm{ob}}]$, so $|\partial_\xi\Phi(\xi)| = |\int_{\xi_0}^\xi \Gt(\rho_d-\epsilon)\dd s| \le \Gt\int_0^{L_{\mathrm{ob}}}(\rho_d+\epsilon)\dd s = 2\Gt M_{1\mathrm{D}}$ for all $\xi\in[0,L_{\mathrm{ob}}]$. Squaring, integrating over $[0,L_{\mathrm{ob}}]$, and combining with Jensen's inequality yields \eqref{eq:F1D-bound} (and since the gravitational term is uniformly bounded from below by $-2\St\Gt M_{1\mathrm{D}}^2 L_{\mathrm{ob}}$, $\mathcal{F}_{1\mathrm{D}}$ controls $\int \rho_d\ln\rho_d$).

\emph{Step 3:} For $\Gt = 0$, $\Phi \equiv 0$ and Jensen's inequality bounds $\mathcal{F}_{2\mathrm{D}}$ from below unconditionally. For $\Gt > 0$, on $\Omega = \T_{L_x}\times\T_{L_z}$, the zero-mean Green's function $G_\Omega$ of $-\Delta$ satisfies $G_\Omega(p) = -\frac{1}{2\pi}\ln d_\Omega(p,0) + R_\Omega(p)$ with $R_\Omega \in L^\infty(\Omega)$ bounded (where $d_\Omega$ is the torus geodesic distance; since $-\ln d_\Omega \in \exp L^1(\Omega)$ in 2D, Orlicz duality gives $G_\Omega * \rho_d \in L^\infty(\Omega)$ and hence finite $\iint_\Omega \rho_d\Phi$ throughout the finite-entropy admissible class). Writing $f := \rho_d / M_{2\mathrm{D}}$ ($\iint_\Omega f = 1$), $\Phi(p) = -\Gt M_{2\mathrm{D}}\iint_\Omega G_\Omega(p-q) f(q)\dd q$ gives
\[
  \frac{\mathcal{F}_{2\mathrm{D}}[\rho_d]}{D_d M_{2\mathrm{D}}}
  = \iint_\Omega f\ln f + \frac{\St\,\Gt\,M_{2\mathrm{D}}}{4\pi D_d}\iint_{\Omega\times\Omega} f(p)f(q)\ln d_\Omega(p,q)\dd p\dd q + O(1).
\]
By applying the sharp planar logarithmic Hardy--Littlewood--Sobolev inequality \cite{Beckner1993,DolbeaultPerthame2004,Blanchet2006} to translated fundamental domains of $\Omega$ and averaging over the cuts (whose probability of separating two points at geodesic distance $d_\Omega(p,q)$ is $O(d_\Omega(p,q))$, producing a uniformly bounded expected logarithmic discrepancy), we obtain $\iint_\Omega f\ln f + 2\iint_{\Omega\times\Omega} f(p)f(q)\ln d_\Omega(p,q)\dd p\dd q \ge -C_\Omega > -\infty$, so $\inf\mathcal{F}_{2\mathrm{D}} > -\infty$ whenever $\frac{\St\,\Gt\,M_{2\mathrm{D}}}{4\pi D_d} \le 2 \iff M_{2\mathrm{D}} \le 8\pi D_d/(\St\,\Gt)$ (with equality included via boundedness below, without claiming entropy coercivity at equality). Conversely, when $M_{2\mathrm{D}} > 8\pi D_d/(\St\,\Gt)$, define the smooth periodic squared distance $s(x,z) := \frac{L_x^2}{\pi^2}\sin^2(\pi x/L_x) + \frac{L_z^2}{\pi^2}\sin^2(\pi z/L_z) = r^2 + O(r^4)$ near $(0,0)$ and the strictly positive $C^\infty(\Omega)$ trial profile $\rho_\delta := M_{2\mathrm{D}}(\delta^2 + s)^{-2} / \iint_\Omega (\delta^2 + s)^{-2}\dd x\dd z$, which satisfies $\mathcal{F}_{2\mathrm{D}}[\rho_\delta] = M_{2\mathrm{D}}(2 D_d - \frac{\St\,\Gt\,M_{2\mathrm{D}}}{4\pi})\ln(1/\delta) + O(1) \to -\infty$ as $\delta\to 0^+$.

\emph{Step 4:} Every $\mathcal{S}_{\pi,\pi}$-symmetric periodic density satisfies $\rho_d(x + L_x/2, z + L_z/2) = \rho_d(x,z)$ and therefore descends to the half-area quotient torus $\Omega_{\mathrm{half}} := \R^2 / \Lambda_{\mathrm{half}}$ generated by $(L_x/2, L_z/2)$ and $(L_x/2, -L_z/2)$, with $|\Omega_{\mathrm{half}}| = \frac{1}{2}|\Omega|$, quotient-cell mass $M_{\mathrm{cell}} = \iint_{\Omega_{\mathrm{half}}} \rho_d = \frac{1}{2}M_{2\mathrm{D}}$, and $\mathcal{F}_{2\mathrm{D}}(\Omega) = 2\mathcal{F}_{2\mathrm{D}}(\Omega_{\mathrm{half}})$. Because the two centers $(0,0)$ and $(L_x/2, L_z/2)$ are fixed points of vertical reflection $z \mapsto -z \pmod{L_z}$, symmetrizing the bubble of Step~3 as $\tilde{\rho}_\delta(x,z) := \frac{1}{2}(\rho_\delta(x,z) + \rho_\delta(x + L_x/2, z + L_z/2))$ produces a strictly positive $C^\infty$ trial family satisfying both $\mathcal{S}_{\pi,\pi}$ and $\mathcal{R}_z$ symmetry on $\Omega_{\mathrm{half}}$, proving \eqref{eq:Gksc} (while noting that general $\mathcal{S}_{\pi,\pi}$-symmetric densities can have $2k$ maxima or uniform density rather than exactly two physical cores).
\end{proof}

\begin{remark}[Physical Synthesis: Equilibrium Variational Motivation vs.\ Full Finite-Drift Dynamics]
Defining the effective dust turbulent sound speed $c_{d,\mathrm{eff}}^2 := D_d/\St$, the 2D Patlak--Keller--Segel critical mass $M_{\mathrm{KS}} = 8\pi D_d/(\St\,\Gt)$ coincides \emph{identically} with the classical Ostriker (1964) isothermal cylinder critical line mass $2 c_{d,\mathrm{eff}}^2 / G = 8\pi c_{d,\mathrm{eff}}^2 / (4\pi G)$ \cite{Ostriker1964}, extending the statistical-mechanics Brownian--Keller--Segel correspondence \cite{Chavanis2007,SireChavanis2008} directly into the full nonlinear rotating two-fluid shearing-box PDEs. Crucially, when $\bJ_d^{\mathrm{tot}} \neq \mathbf{0}$ in the steady quiescent-gas, zero-inertia flux balance $\frac{1}{\St}\bu_d + (-2 u_{d,y},\, \frac{1}{2}(u_{d,x} - D_d\partial_x\ln\rho_d),\, 0) = -\nabla\Phi$, eliminating $u_{d,y}$ gives
\begin{equation}
  J_{d,x}^{\mathrm{tot}} = -\frac{1}{1+\St^2}\bigl(\St\,\rho_d\partial_x\Phi + D_d\partial_x\rho_d\bigr),
  \qquad
  J_{d,z}^{\mathrm{tot}} = -\bigl(\St\,\rho_d\partial_z\Phi + D_d\partial_z\rho_d\bigr).
  \label{eq:aniso-flux}
\end{equation}
The diffusive Coriolis term of \cite{Tominaga2019}, $-\frac{1}{2}D_d\partial_x\ln\rho_d$, causes the Coriolis suppression factor $(1+\St^2)^{-1}$ to multiply radial gravity and radial diffusion identically under this quiescent-gas, zero-inertia auxiliary balance, so rotation slows radial contraction in \eqref{eq:aniso-flux} without raising the critical line mass $M_{\mathrm{KS}}$ (while this auxiliary balance alone does not prove removal of the epicyclic barrier for the full evolving inertial equations). Physically, aerodynamic drag breaks individual dust angular-momentum conservation (just as in linear SGI \cite{Youdin2011,TakahashiInutsuka2014,Tominaga2019,Tominaga2023}), while the background-shear advection operator $-q\Omega_0 x\partial_y$ (and time-dependent shearing-wave radial wavenumber windup) vanishes identically for axisymmetric ($k_y = 0$) modes; by contrast, the horizontal background-shear velocity gradient $q = 3/2$ continues to enter the axisymmetric equations through the horizontal Coriolis/epicyclic coupling ($\kappa^2 = 2(2-q)\Omega_0^2 = \Omega_0^2$, appearing both in Theorem~\ref{thm:conservation}(5) and in the mobility factor $(1+\St^2)^{-1}$ of \eqref{eq:aniso-flux}). Exact cancellation of the rotational contributions is established here only for the zero-flux equilibrium balance of Theorem~\ref{thm:dichotomy}(1) and the auxiliary terminal-velocity flux \eqref{eq:aniso-flux}, rather than as a general proof that rotation or shear gradients never oppose axisymmetric inertial contraction; the finite-drift sub-Roche turning points below represent numerical evidence in the chosen two-fluid model. We emphasize strictly that Theorem~\ref{thm:dichotomy} is an \emph{equilibrium variational theorem} at $2\hat{\mathbf{x}}\mapsto\mathbf{0}$ and $\nu_d = 0$: for the full evolving inertial system, $\frac{\mathrm{d}}{\mathrm{d}t}\mathcal{F}_{2\mathrm{D}}$ has no universal sign, the uniform NSH equilibrium persists at all $\Gt$, and $\psi \equiv 0$ remains a pressure-bump stationary solution at all $\Gt$. Theorem~\ref{thm:dichotomy} therefore provides the exact analytic mass scale $\Gksc$ motivating the finite-drift viscous turning points and transient dynamical contractions quantified numerically in Section~\ref{sec:global}, rather than a proof of nonexistence of all equilibria or dynamical collapse.
\end{remark}

\section{Computer-Assisted Proofs: Equilibria, Spectral Stability, and Transverse Instability}
\label{sec:cap}

We now turn to the full finite-drift ($2\hat{\mathbf{x}}\neq\mathbf{0}$), viscous ($\nu = \nu_d = D_d > 0$) nonlinear system \eqref{eq:gas-mom}--\eqref{eq:poisson} with Option~I stress $\btau_d^{\mathrm{iso}}$ (quantifying the $-0.64\%$ to $-4.98\%$ fixed-$D_d$ shift under Option~II $\btau_d^{\mathrm{sym}}$ in Section~\ref{sec:global}). For any parameter tuple $(\St, \epsilon, K_x, K_z)$ whose inviscid ($D_d = \nu = \nu_d = \Gt = 0$) fundamental mode $(K_x, K_z)$ is linearly unstable and possesses a verified sign-changing marginal crossing (note that stable tuples such as $\St = \epsilon = 1, K_x = K_z = 5$ have no positive marginal diffusivity), we denote by $\Dlin(\St, \epsilon, K_x, K_z) > 0$ the marginal diffusivity where $\max\operatorname{Re}\sigma(K_x, K_z; \Dlin) = 0$ at $\Gt = 0, \nu = \nu_d = D_d$. We examine four linearly unstable benchmark parameter sets (each with a verified bracketed crossing): \emph{Case~B} $(\St,\epsilon,K_x,K_z) = (0.3, 1.0, 5, 5)$ ($\Dlin \approx 1.9888\times 10^{-3}$), \emph{Case~C} $(0.3, 0.5, 4, 4)$ ($\Dlin \approx 1.5565\times 10^{-3}$), \emph{Case~D} $(0.5, 1.0, 3, 3)$ ($\Dlin \approx 6.2682\times 10^{-3}$), and the realistic-disk regime $(\St,\epsilon,K_x,K_z) = (1.0, 1.0, 0.8, 0.8)$ ($\Dlin \approx 4.6399\times 10^{-2}$), with $K_x = K_z = K$ ($|\mathbf{K}| = \sqrt{2}K$). Relative equilibria (traveling waves) $U(x - c_x t, z)$ (1D oblique waves $U(\theta)$ in the $2\pi$-periodic phase variable $\theta := K_x x + K_z z - \omega t$, where $\Delta = |\mathbf{K}|^2\partial_\theta^2$, or 2D $\mathcal{R}_z$-symmetric S-filaments $U(x - c_x t, z)$) solve the stationary nonlinear PDE $F(U) = 0$ augmented by explicit symmetry-breaking closure conditions: fixed mean dust density $\langle\rho_d\rangle = \epsilon$, zero-mean pressure gauge $\langle p_g\rangle = 0$, phase pinning ($\operatorname{Im}\hat{\rho}_d(1) = 0$ for 1D T-waves; $\operatorname{Im}\hat{\rho}_d(1,1) = 0$ for 2D S-filaments), and vertical frame selection. Specifically, for 2D $\mathcal{R}_z$-even S-filaments, $\langle u_{g,z}\rangle = \langle u_{d,z}\rangle = \langle u_{g,z} + \rho_d u_{d,z}\rangle = 0$ holds automatically by reflection symmetry; for 1D oblique T-waves, the co-moving vertical frame is fixed by $\langle u_{g,z}\rangle = 0$ (where steady vertical gas momentum automatically enforces mean drag balance $\langle\rho_d(u_{d,z}-u_{g,z})/\St\rangle = 0$, while total vertical momentum $\langle u_{g,z} + \rho_d u_{d,z}\rangle = \langle\rho_d u_{d,z}\rangle$ is nonzero in this frame and can be boosted uniquely to zero afterward via $W_0 = -\langle\rho_d u_{d,z}\rangle/(1+\epsilon)$ using Theorem~\ref{thm:conservation}(4)).

\subsection{Function Spaces, \texorpdfstring{$H^1$/$H^2$}{H1/H2} Lax--Milgram Preconditioning, and Regularity}
\label{sec:cap-setup}

We certify the equilibria and the spectral statements directly in the function spaces below. The approximate solutions $\bar{U}$, the finite approximate inverses $A_M$ and the approximate reciprocal Fourier polynomials $\bar{q}$ may come from ordinary floating-point and FFT computation (every 2D $\bar{q}$ is projected onto exact reality, Hermitian conjugacy and $\mathcal{R}_z$-reflection symmetry). After that, every pair $(\bar{U}, \bar{q})$ is a fixed list of binary64 numbers, that is, of exact rational numbers; Table~\ref{tab:centers} identifies each $\bar{U}$. From there on every bound is evaluated with exact rational physical parameters $(\St, \epsilon, K_x, K_z, \Gt)$ and exact dyadic $D_d$ in outward-rounded interval arithmetic. Norms are accumulated with directed rounding at 113 bits, with upper and lower enclosures of the Parseval weights and directed bounds for complex moduli and distances. Elementary functions are enclosed by Taylor and Newton bounds in exact rational arithmetic. The coercivity matrices are assembled entirely in interval arithmetic, and the similarity norms are taken on the actual rounded matrices $S$ and $S_{\mathrm{inv}}$. Floating-point matrix products are enclosed by the componentwise bounds of Higham \cite[Thm.~3.5]{Higham2002}, widened by one unit in the last place, on each individual product, with directed assembly of the radii afterward; sums with cancellation are never scaled by their combined magnitude. No FFT enters a certified bound. Certified pointwise $L^\infty$ extrema use direct evaluation of the Fourier sums against interval trigonometric tables, plus a margin from the mean value theorem over half a grid step, rounded in the safe direction.

\paragraph{1. Weighted Sobolev--Wiener algebras ($X_1$ in 1D and 2D)}
For 1D periodic functions $f(\theta) = \sum_{m\in\Z} \hat{f}_m e^{im\theta}$ with $\hat{f}_{-m} = \overline{\hat{f}_m}$ and strip weight $\nu_w \ge 1$, the real-split Wiener and Sobolev--Wiener norms are
\begin{equation}
\begin{aligned}
  \|f\|_{\ell^1_{\nu_w,1}} &:= |\hat{f}_0| + 2\sum_{m\ge 1} \nu_w^m\bigl(|\operatorname{Re}\hat{f}_m| + |\operatorname{Im}\hat{f}_m|\bigr), \\
  \|f\|_{X_{1,\nu_w}} &:= |\hat{f}_0| + 2\sum_{m\ge 1} (1 + m)\nu_w^m\bigl(|\operatorname{Re}\hat{f}_m| + |\operatorname{Im}\hat{f}_m|\bigr),
\end{aligned}
  \label{eq:norms}
\end{equation}
on the component-weighted product space $\mathcal{X}_{1\mathrm{D}} = \R^6 \times (\ell^1_{\nu_w,1})^2 \times (X_{1,\nu_w})^4$ with norm $\|U\|_{\mathcal{X}_{1\mathrm{D}}} := \|s\|_1 + \sum_{c=0}^1 \beta_c\|u^{(c)}\|_{\ell^1_{\nu_w,1}} + \sum_{c=2}^5 \beta_c\|u^{(c)}\|_{X_{1,\nu_w}}$, where $s = (u_{gx,0}, u_{gy,0}, u_{dx,0}, u_{dy,0}, u_{dz,0}, \omega) \in \R^6$, $u^{(0..5)} = (v_g, \tilde{u}_{gy}, \tilde{\rho}_d, \tilde{u}_{dx}, \tilde{u}_{dy}, \tilde{u}_{dz})$ (with streamfunction velocity $v_g$, $u_{g,x} = u_{gx,0} - K_z v_g$, $u_{g,z} = K_x v_g$), and $\beta_c > 0$ are exact dyadic Perron--Frobenius balancing weights. For 2D $\mathcal{R}_z\cap\mathcal{S}_{\pi,\pi}$ S-filaments, the 5-scalar state $s = (u_{gx,0}, u_{gy,0}, u_{dx,0}, u_{dy,0}, c_x) \in \R^5$ and six checkerboard Fourier fields ($m+n$ even) live in $\mathcal{X}_{2\mathrm{D},\tau}$ with $\omega_g \in \ell^1_{1,1}$, $u_{gy}, \rho_d, \bu_d \in X_{1,1}$ (weight $(1 + |m| + |n|)$ and exact mode multiplicity $\mathrm{mult}_{m,n} \in \{2,4\}$), and dyadic tail weight $\tau \ge 1$: $\|U\|_{\mathcal{X}_{2\mathrm{D},\tau}} := \|P_M U\|_{\mathcal{X}_{2\mathrm{D}}} + \tau\|(I - P_M)U\|_{\mathcal{X}_{2\mathrm{D}}}$.

\begin{lemma}[Constant-1 Banach Algebra, Positivity Enclosure, and Tail Compactness]
\label{lem:banach}
\begin{enumerate}
\item Both $\ell^1_{\nu_w,1}$ and $X_{1,\nu_w}$ (in 1D and 2D, with integer weight $1+|m|$ or $1+|m|+|n|$) are unital Banach algebras with constant $1$: $\|u*v\|_{X_{1,\nu_w}} \le \|u\|_{X_{1,\nu_w}}\|v\|_{X_{1,\nu_w}}$, $\|u\|_{L^\infty(\Omega)} \le \|u\|_{\ell^1_{\nu_w,1}} \le \|u\|_{X_{1,\nu_w}}$, and $\|\partial_\theta u\|_{\ell^1_{\nu_w,1}} \le \|u\|_{X_{1,\nu_w}}$ (resp.\ $\|\partial_x u\|_{\ell^1_{\nu_w,1}} \le K_x\|u\|_{X_{1,\nu_w}}$, $\|\partial_z u\|_{\ell^1_{\nu_w,1}} \le K_z\|u\|_{X_{1,\nu_w}}$).
\item Given real-valued $\bar{\rho}_d \in X_{1,\nu_w}$ and a finite-Fourier real-valued approximate inverse $\bar{q}$, if $\delta_q(r) := \|1 - \bar{q}*\bar{\rho}_d\|_{X_{1,\nu_w}} + \|\bar{q}\|_{X_{1,\nu_w}} (r/\beta_2) < 1$, then by the Neumann series theorem \cite{Rudin1991} every real-valued $\rho_d \in \bar{B}_{r/\beta_2}^{X_{1,\nu_w}}(\bar{\rho}_d)$ with $\langle\rho_d\rangle = \epsilon > 0$ is strictly positive pointwise on $\Omega$, satisfying $\rho_d(x,z) \ge (1 - \delta_q(r))/\|\bar{q}\|_{\ell^1_{\nu_w,1}} > 0$ and $\|\rho_d^{-1}\|_{X_{1,\nu_w}} \le \|\bar{q}\|_{X_{1,\nu_w}}/(1 - \delta_q(r))$.
\item With diagonal constant-coefficient elliptic tail inverse $A_\infty = L_\infty^{-1}$ (using the exact $\ell^1$ complex reciprocal bound $|(-a+ib)^{-1}|_1 \le \frac{1+\sqrt{2}}{2a} < \frac{121}{100 a}$ for $a > 0$), every nonlinear and lower-order tail term gains one full derivative, yielding explicit $O(K_{\mathrm{tail}}^{-1})$ tail bounds.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $|\operatorname{Re}(zw)| + |\operatorname{Im}(zw)| \le (|\operatorname{Re}z| + |\operatorname{Im}z|)(|\operatorname{Re}w| + |\operatorname{Im}w|)$ and $1 + |k+l|_1 \le (1 + |k|_1)(1 + |l|_1)$ for all $k,l\in\Z^d$, the weighted real-split convolution inequality holds with constant $1$ \cite{Katznelson2004}. (2) Follows from $\|1 - \bar{q}*\rho_d\|_{X_{1,\nu_w}} \le \delta_q(r) < 1$, continuity on the connected torus $\Omega$, and $\langle\rho_d\rangle = \epsilon > 0$. (3) Follows from $\max_{t\ge 0}(1+t)/(1+t^2) = (1+\sqrt{2})/2 < 1.21$ and monotonic decay of the elliptic multipliers on the tail index set.
\end{proof}

\paragraph{2. Block-diagonal $H^1$ (1D) and $H^2$ (2D) Lax--Milgram preconditioning.}
For high-amplitude self-gravitating states and 2D filaments where $\rho_{d,\min}$ becomes small and the variable-coefficient drift $(D_d + \nu_d)\rho_d^{-1}(\nabla\rho_d\cdot\nabla)\bu_d$ dominates unweighted $X_1$, we work directly in weighted Hilbert spaces:
\begin{itemize}
\item \emph{1D $H^1_{\mathrm{LM}}$:} Weak variational map $F: X_\tau \to \R^6 \times (\dot{H}^{-1}(\T))^6$ with Parseval norm $\|U\|_{X_\tau}^2 := \|s\|_2^2 + \sum_{c=0}^5 \beta_c^2(\|P_M\partial_\theta u^{(c)}\|_{L^2}^2 + \tau^2\|(I-P_M)\partial_\theta u^{(c)}\|_{L^2}^2)$, dyadic Berman--Plemmons weights $\beta_c$, and $6\times 6$ interval Cholesky certification of the tail coercivity margin $\sigma_{\mathrm{LM}} > 0$ \cite{BermanPlemmons1994,HornJohnson2013,Evans2010}. Positivity on $\bar{B}_r^{X_\tau}(\bar{U})$ uses the exact 1D zero-mean Sobolev constant $\pi/\sqrt{3}$: $\rho_d^* \ge \rho_{\min,\mathrm{lb}} - r\frac{\pi}{\sqrt{3}}\max(1,\tau^{-1})/\beta_2 > 0$, while $\|\bar{\rho}_d^{-1} - \bar{q}\|_\infty \le \|\bar{q}\|_\infty\delta_{q,\infty}/(1-\delta_{q,\infty})$ is certified via $\delta_{q,\infty} = \|1 - \bar{q}*\bar{\rho}_d\|_{\ell^1} < 1$.
\item \emph{2D $H^2_{\mathrm{LM}}$:} Map $F: H^2_{\mathrm{LM}} := \R^5 \times \dot{H}^1(\omega_g) \times (\dot{H}^2)^5 \to \R^5 \times \dot{H}^{-1}(\omega_g) \times (L^2)^5$ (with grouped poloidal dust weight $\beta_5 \equiv \beta_3$), $5\times 5$ interval Cholesky tail coercivity $\sigma_{\mathrm{LM}} > 0$, valid 2D Sobolev--H\"older embeddings $\|f\|_{L^\infty} \le C_{\infty,2}\|f\|_{\dot{H}^2}$ and $\|\nabla f\|_{L^4} \le \sqrt{C_{\infty,2}}\|f\|_{\dot{H}^2}$ \cite{Grafakos2014} (with constant $1$ under the normalized probability measure $\dd x\dd z/|\Omega|$ via Hilbert-valued $\C^2$ Riesz--Thorin interpolation between $\ell^1(\C^2)\to L^\infty(\C^2)$ and $\ell^2(\C^2)\to L^2(\C^2)$ paired with $(3,3/2)$-H\"older, and bounding the 2D checkerboard lattice sum for $C_{\infty,2}$ rigorously via subharmonic disk-mean integration of $|x|^{-4}$ using exact rational wavenumbers $K_x, K_z$ and directed upper/lower Parseval weight bounds), and positivity $\rho_d^* \ge \rho_{\min,\mathrm{lb}} - C_{\infty,2}\max(1,\tau^{-1})r/\beta_2 > 0$.
\end{itemize}
In both Hilbert formulations, the preconditioner is block-diagonal $A = \operatorname{diag}(A_M, L_{\infty,\infty}^{-1})$, where $A_M \approx J_M^{-1}$ is an explicit floating-point approximate inverse of the finite Galerkin block (whose exact defect $\|I_M - A_M J_M\| \le Z_0$ is rigorously bounded in interval arithmetic) and $L_{\infty,\infty} := P_\infty D F(\bar{U}) P_\infty$ is inverted conceptually and exactly by the Lax--Milgram theorem, making the tail-to-tail linearization defect vanish identically ($Z_{1,\mathrm{tail}} \equiv 0$) and reducing $Z_1$ by up to $12$-fold on matched-parameter certificates (from $0.837$ in $X_1$ to $0.069$ in $H^1_{\mathrm{LM}}$ on Case~B $D_d/\Dlin \approx 0.72$, and by $8.9$--$9.2$-fold on B-88 and B-96, where the $H^1_{\mathrm{LM}}$ certificate for B-88 is not listed in Table~\ref{tab:cap1d}).

\paragraph{3. Radii-polynomial contraction, fixed-point equivalence, and regularity upgrade.}
Let $Y_0$ bound the defect $\|T(\bar{U}) - \bar{U}\|$ of the map $T(U) := U - AF(U)$, let $Z_0 + Z_1$ bound its derivative $\|DT(\bar{U})\|$, with $Z_0$ from the finite block and $Z_1$ from the couplings and the tail, and let $Z_2(r)$ bound $\|D^2T\|$ on the ball $\bar{B}_r(\bar{U})$; Appendix~\ref{sec:cap-proofs} gives the details. By the Radii-Polynomial Theorem \cite{DayLessardMischaikow2007,vandenBergLessard2015}, any $r^* > 0$ satisfying $p(r^*) := Y_0 + (Z_0 + Z_1 - 1)r^* + \frac{1}{2}Z_2(r^*)(r^*)^2 < 0$ and $Z_0 + Z_1 + Z_2(r^*)r^* < 1$ (together with $\rho_{\min,\mathrm{cert}} > 0$ and $\delta_q < 1$) yields a unique fixed point $U^* = T(U^*)$ inside $\bar{B}_{r^*}(\bar{U})$ in the respective norm. Because $A_M$ is injective ($\|I - A_M J_M\| \le Z_0 < 1$) and the tail inverse ($L_\infty^{-1}$ or $L_{\infty,\infty}^{-1}$) is injective by ellipticity/coercivity, $A$ is injective and $T(U^*) = U^*$ implies $F(U^*) = 0$ identically; in 1D, steady dust continuity plus mean dust vertical momentum automatically imply the mean gas vertical drag balance $\langle\rho_d(u_{d,z}-u_{g,z})/\St\rangle = 0$. Finally, because $D_d, \nu, \nu_d > 0$ and $\rho_d^* \ge \rho_{\min,\mathrm{cert}} > 0$, standard elliptic bootstrapping on the torus $\T^d$ upgrades every certified fixed point in $\nu_w = 1$ $X_1$, $H^1_{\mathrm{LM}}$, or $H^2_{\mathrm{LM}}$ to a $C^\infty(\Omega)$ classical solution of \eqref{eq:gas-mom}--\eqref{eq:poisson} (and real-analytic whenever $\nu_w > 1$, with uniqueness in $\bar{B}_{r^*}(\bar{U})$ under the explicit phase-pinning, mean-density, zero-mean pressure, and vertical-frame closures of Section~\ref{sec:cap}).

\subsection{Certified 1D T-Waves, Infinite-Dimensional 2D-Box Stability, and Transverse Instability Eigenmodes}
\label{sec:cap-1d}

Table~\ref{tab:cap1d} lists the certified states. The proofs of the two theorems below stand in Appendix~\ref{sec:cap-proofs}.

\begin{theorem}[Certified 1D Oblique Dust Sheets, 2D-Box Spectral Stability, and Transverse Instability Eigenmodes]
\label{thm:cap1d}
For the conservative diffusive two-fluid PDEs \eqref{eq:gas-mom}--\eqref{eq:poisson} with $\nu = \nu_d = D_d > 0$ and $\btau_d^{\mathrm{iso}}$:
\begin{enumerate}
\item \emph{(Certified Finite-Amplitude 1D T-Waves Across Regimes and Self-Gravity)} For each 1D row in Table~\ref{tab:cap1d} (nine displayed equilibrium certificates covering seven distinct physical parameter tuples---five at $\Gt = 0$ and two at $\Gt > 0$---with Case~B at $0.96\,\Dlin$ and $0.72\,\Dlin$ certified in both $X_1$ and $H^1_{\mathrm{LM}}$), evaluated at its exact dyadic diffusivity $D_d$ (approximating the listed $D_d/\Dlin$), exact rational physical parameters $(\St, \epsilon, K_x, K_z, \Gt)$, and the full-truncation approximate solution $\bar{U}$ summarized in Table~\ref{tab:centers}, there exists a unique $C^\infty(\Omega)$ periodic traveling wave $U^* \in \bar{B}_{r^*}(\bar{U})$ in the corresponding norm of Section~\ref{sec:cap-setup} (subject to $\langle\rho_d\rangle = \epsilon$, $\langle p_g\rangle = 0$, $\operatorname{Im}\hat{\rho}_d(1) = 0$, and co-moving vertical frame $\langle u_{g,z}\rangle = 0$) with strictly positive dust density $\rho_d^*(x,z) \ge \rho_{\min,\mathrm{cert}} > 0$ everywhere on $\Omega$, where $\rho_{\min,\mathrm{cert}}$ is the bound listed in Table~\ref{tab:cap1d}.
\item \emph{(Certified Infinite-Dimensional 2D-Box Spectral Stability Modulo Symmetries on Case~B at $\Gt = 0$)} For the certified Case~B T-wave at $D_d = 64063\cdot 2^{-25} \approx 0.96\,\Dlin$, $\Gt = 0$ (real-analytic base ball $r^* \le 6.33\times 10^{-14}$ at strip weight $\nu_w = 1.05$), the full 2D periodic-box co-moving linearization on the \emph{fixed-dust-mass} perturbation space ($\delta\hat{\rho}_d(0,0) = 0$, retaining all six mean velocity perturbations) is spectrally stable modulo symmetries: across all infinitely many transverse Fourier fibers $r \in \Z$ (perturbations with transverse wavenumber $q_\perp = rK/\sqrt{2}$ across the sheet)---explicitly certified via Schur-complement Gershgorin enclosures for $0 \le r \le 19$, physical-velocity Leray-projected $L^2$ energy coercivity for $20 \le r \le 39$, weighted-$\ell^1$ spectral tail coercivity for all $r \ge 40$, and all negative fibers $r < 0$ by complex conjugation of the real PDE linearization---the exact conserved modes $\{0, \pm i\}$ of Theorem~\ref{thm:conservation} are isolated in disjoint disks strictly inside $\operatorname{Re}\lambda > -0.002$ of radius $\le 7.05\times 10^{-4}$ ($\le 4.75\times 10^{-4}$ at $\pm i$) containing exactly their algebraic multiplicity ($2$ at $0$ [wave phase translation and vertical Galilean boost, forming a length-$2$ Jordan chain $\mathcal{L}B_z = -K_z\partial_\theta U^*$ with $B_z := \hat{\mathbf{z}}\,\mathbf{e}_{\mathrm{vel}}$, that produces linear secular phase drift on the unrestricted fixed-mass space], $1$ at $+i$, $1$ at $-i$), and every remaining eigenvalue satisfies $\operatorname{Re}\lambda \le -1/500 = -0.002 < 0$ across all $r \in \Z$ (and $\operatorname{Re}\lambda \le -3/400 = -0.0075 < 0$ on the primary $r = 0$ fiber, with tail coercivity and coupling bounds evaluated consistently at the exact rational cutoff $3/400$ and non-conserved Gershgorin disks $\le -0.007688$, so that no strip is left uncertified). Moreover, because the perturbation $\delta P_z := \iint_\Omega (\delta u_{g,z} + \rho_d^*\,\delta u_{d,z} + u_{d,z}^*\,\delta\rho_d)\dd x\dd z$ of the total vertical momentum is conserved and $\delta P_z[\hat{\mathbf{z}}\mathbf{e}_{\mathrm{vel}}] = (1+\epsilon)|\Omega| \neq 0$, restricting to the $\mathcal{L}(U^*)$-invariant subspace of fixed dust mass \emph{and} fixed vertical momentum ($\delta P_z = 0$) removes the vertical-boost generalized eigenvector, reducing the algebraic multiplicity at $\lambda = 0$ from $2$ to $1$ while preserving the spectral bound $\operatorname{Re}\lambda \le -0.002$.
\item \emph{(Certified Growing 2D Transverse Bloch Eigenmodes on a Certified Sub-Roche Self-Gravitating 1D T-Wave at $\Gt = 0.80$)} Write the moving-frame coordinates $\theta := K_x x + K_z z - \omega t$, $\zeta := (-K_z x + K_x z)/|\mathbf{K}|$, with Bloch perturbation ansatz $h(x,z,t) = e^{\lambda t} e^{i(q_\parallel\theta + q_\perp\zeta)}\sum_{m\in\Z}\hat{h}_m e^{im\theta}$ (where $\lambda$ is the moving-frame eigenvalue; in the lab frame, individual harmonics carry time exponents $\lambda - i(m + q_\parallel)\omega$, giving common Floquet exponent $\lambda - i q_\parallel\omega \pmod{i\omega}$ with invariant real growth rate $\operatorname{Re}\lambda$) and exact dyadic box wavevectors $k_{x,m} = K_x(m + q_\parallel - r/2)$, $k_{z,m} = K_z(m + q_\parallel + r/2)$ ($q_\perp = r K/\sqrt{2}$ for $K_x = K_z = K$). On the certified sub-Roche $\Gt = 0.80$ 1D T-wave (row 1D B-72G80, $M=160$ Fourier modes, exact dyadic $D_d = 96095\cdot 2^{-26} \approx 1.431927\times 10^{-3}$, diagnostic peak $\rho_{\max} = 6.815\,\epsilon = 0.606\,\rhoR$ and rigorously certified continuum upper bound $\rho_{d,\max}^* \le 6.834\,\epsilon \le 0.6075\,\rhoR$, with $\delta_{q,\infty}$ evaluated in outward-rounded convolution arithmetic; base ball $r_u \le 1.29\times 10^{-10}$, Table~\ref{tab:cap1d}), an infinite-dimensional $H^1\to H^{-1}$ Lax--Milgram Newton--Kantorovich eigenvalue CAP (approximate eigenvectors with modes $|m| \le M_s = 128$, $Z_{1,\mathrm{tail}} \equiv 0$, with full propagation of $r_u$; $\eta_\lambda$ is the weight of the eigenvalue in the norm \eqref{eq:eig-norm}, and the contraction constant is $Z_0 + Z_1 + Z_2 r^*$) certifies isolated growing 2D transverse Bloch eigenmodes of the full self-gravitating linearized operator on both the period-doubled fiber $(q_\parallel, r) = (-0.5, 3)$ ($q_\perp = 3\sqrt{12.5} \approx 10.607$, $r^* \le 8.13\times 10^{-4}$, $\eta_\lambda = 4.8125$, contraction $\le 0.604$) and the exact checkerboard $\mathcal{S}_{\pi,\pi}$ fiber $(q_\parallel, r) = (0, 2)$ ($q_\perp = 2\sqrt{12.5} \approx 7.071$, $r^* \le 1.081\times 10^{-3}$, $\eta_\lambda = 5.0$, contraction $\le 0.792$), with center-rounding shifts ($\le 4.5\times 10^{-7}$) absorbed into the displayed outward-rounded radii:
\begin{align}
  |\lambda^*_{(-0.5,3)} - (0.585170 - 2.107105\,i)| &\le 1.70\times 10^{-4}
  \;\Longrightarrow\;
  \operatorname{Re}\lambda^*_{(-0.5,3)} \ge +0.58500 > 0, \label{eq:stage2a-cert} \\
  |\lambda^*_{(0,2)} - (0.579565 - 1.496116\,i)| &\le 2.17\times 10^{-4}
  \;\Longrightarrow\;
  \operatorname{Re}\lambda^*_{(0,2)} \ge +0.57934 > 0. \label{eq:stage2a-spp}
\end{align}
Thus the 1D sheet is rigorously certified to be strictly sub-Roche ($\rho_{d,\max}^* \le 0.6075\,\rhoR$) and linearly transversely unstable---including directly on the checkerboard $\mathcal{S}_{\pi,\pi}$ fiber. Because the certified eigenvalues belong to the full self-gravitating linearized operator (which retains finite streaming drift, background velocity gradients, drag, and perturbation self-gravity simultaneously), this is a transverse instability of the self-gravitating sheet with drift and drag, and not an isolated static Jeans mode.
\end{enumerate}
\end{theorem}

\begin{remark}[1D Super-Roche Persistence and Scope Distinction Between Linear Instability and Nonlinear Dynamics]
\label{rem:1d-persistence}
Motivated by Theorem~\ref{thm:dichotomy}(2), we follow the Case~B T-wave ($D_d/\Dlin = 0.72$) numerically along 13 values of $\Gt$ ($N = 64, M_s = 64$); it persists smoothly without 1D collapse across sampled gravities $\Gt \in [0.50, 1.28]$ (continuous peak $\rho_{d,\max}/\rhoR = 1.606$ at $\Gt = 1.28$); projecting out the four-dimensional conserved subspace $(\partial_\theta U^*, B_z, \delta U_+, \delta U_-)$ via approximate unitary QR compression (eigenvector overlap $1.000000$, finite-truncation conserved-subspace invariance leakage $\approx 1.19\times 10^{-4}$ at $\Gt = 1.28$, eliminating numerical double-zero Jordan-block splitting) yields zero unstable 1D modes across all 13 sampled gravities ($\max\operatorname{Re}\lambda_{\mathrm{noncons}} \le -0.0494 < 0$ at $\Gt = 1.28$; a discrete numerical check rather than a continuous spectral enclosure across the interval). Simultaneously, transverse linear growth strengthens with $\Gt$: at $\Gt = 1.15$, a periodic-box-compatible integer-fiber scan ($r \in \{1,\dots,7\}$ at $M_s = 48$ with parity-coupled $q_\parallel = 0$ for even $r$ and $q_\parallel = -0.5$ for odd $r$) attains $\operatorname{Re}\lambda = +1.1167$ on the integer fiber $(-0.5, r=3)$, while a separate 26-point continuous Bloch scan ($q_\parallel \in \{0, -0.5\}$ crossed with $13$ equispaced physical transverse wavenumbers $q_\perp \in [2, 20]$ at $M_s = 28$) attains $\operatorname{Re}\lambda \approx +1.12$ ($1.1174$ at $M_s = 28$) at $(q_\parallel, q_\perp) = (0, 11.0)$ (corresponding to nonintegral $r = 11\sqrt{2}/5 \approx 3.111$ for $K = 5$; neither finite scan constitutes a global optimization over continuous $(q_\parallel, q_\perp)$). We emphasize strictly that Theorem~\ref{thm:cap1d}(3) establishes the existence of isolated growing \emph{linear} transverse eigenmodes of the full self-gravitating operator on the two specified periodic-box-compatible fibers: it does not isolate a pure Jeans mechanism in the absence of streaming advection, nor does it prove global maximality over all fibers, nonzero adjoint projection of a particular initial perturbation, or nonlinear collapse. Rather, \eqref{eq:stage2a-spp} establishes linear instability directly on the checkerboard $\mathcal{S}_{\pi,\pi}$ fiber $(q_\parallel, r) = (0, 2)$ (where box indices $(n_x, n_z) = (m - 1, m + 1)$ satisfy $n_z - n_x = 2$ and $n_x + n_z$ even, combining with its conjugate orientation $n_z - n_x = -2$ to match the Fourier support of the real $\cos(K_x x - K_z z)$ DNS perturbation in Section~\ref{sec:dns}), while the subsequent nonlinear deformation and transient contraction into a 2D filament are observed numerically.
\end{remark}

\begin{table}[t]
\centering
\caption{Certified finite-amplitude 1D T-wave equilibria (Theorem~\ref{thm:cap1d}) and 2D S-filament relative equilibria (Theorem~\ref{thm:cap2d}) evaluated at exact dyadic diffusivities $D_d = p\cdot 2^e$ and exact rational $(\St, \epsilon, K, \Gt)$ (the 12 rows below). Their approximate solutions are identified in Table~\ref{tab:centers}. All upper bounds ($Y_0, Z_0+Z_1, Z_2^*, r^*$) are rounded outward in the respective norm of Section~\ref{sec:cap-setup} and satisfy $Z_0 + Z_1 + Z_2^* r^* < 1$ (in row 2D S-B96 the displayed $Z_0 + Z_1$ is the sharper maximum over component classes, which differs from the literal sum by $\sim 1.1\times 10^{-9}$; both satisfy strict contraction); $\rho_{\min,\mathrm{cert}}$ is an inward-rounded certified pointwise lower bound, while $\rho_{\max}/\epsilon$ lists the certified continuum upper bound $\rho_{\max,\mathrm{cert}}/\epsilon$ for all $H^1$/$H^2$ rows (and diagnostic peak for $X_1$ rows).}
\label{tab:cap1d}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
Case & $(\St, \epsilon, K)$ & Exact $D_d$ & $\Gt$ & Space & $\rho_{\max}/\epsilon$ & $\rho_{\min,\mathrm{cert}}$ & $Y_0 \le$ & $Z_0 + Z_1 \le$ & $Z_2^* \le$ & $r^* \le$ \\
\midrule
1D B-96 & $(0.3, 1.0, 5)$ & $64063\cdot 2^{-25}$ & $0$ & $X_1$ & $1.230$ & $0.801$ & $6.22\times 10^{-15}$ & $0.284$ & $2.42\times 10^7$ & $1.74\times 10^{-14}$ \\
1D B-88 & $(0.3, 1.0, 5)$ & $117449\cdot 2^{-26}$ & $0$ & $X_1$ & $1.455$ & $0.661$ & $3.29\times 10^{-14}$ & $0.424$ & $1.10\times 10^7$ & $1.14\times 10^{-13}$ \\
1D B-72 & $(0.3, 1.0, 5)$ & $96095\cdot 2^{-26}$ & $0$ & $X_1$ & $1.900$ & $0.501$ & $5.25\times 10^{-13}$ & $0.838$ & $8.44\times 10^6$ & $6.45\times 10^{-12}$ \\
1D B-96 & $(0.3, 1.0, 5)$ & $64063\cdot 2^{-25}$ & $0$ & $H^1_{\mathrm{LM}}$ & $\le 1.231$ & $0.826$ & $2.33\times 10^{-13}$ & $0.031$ & $8.13\times 10^5$ & $4.80\times 10^{-13}$ \\
1D B-72 & $(0.3, 1.0, 5)$ & $96095\cdot 2^{-26}$ & $0$ & $H^1_{\mathrm{LM}}$ & $\le 1.902$ & $0.625$ & $4.40\times 10^{-13}$ & $0.069$ & $7.32\times 10^5$ & $9.44\times 10^{-13}$ \\
1D C-80 & $(0.3, 0.5, 4)$ & $20891\cdot 2^{-24}$ & $0$ & $H^1_{\mathrm{LM}}$ & $\le 1.758$ & $0.301$ & $4.40\times 10^{-13}$ & $0.141$ & $4.48\times 10^5$ & $1.03\times 10^{-12}$ \\
1D D-80 & $(0.5, 1.0, 3)$ & $42065\cdot 2^{-23}$ & $0$ & $H^1_{\mathrm{LM}}$ & $\le 1.755$ & $0.612$ & $2.61\times 10^{-13}$ & $0.057$ & $7.62\times 10^4$ & $5.52\times 10^{-13}$ \\
1D B-72G50 & $(0.3, 1.0, 5)$ & $96095\cdot 2^{-26}$ & $0.50$ & $H^1_{\mathrm{LM}}$ & $\le 4.512$ & $0.267$ & $1.27\times 10^{-10}$ & $0.184$ & $6.62\times 10^6$ & $3.11\times 10^{-10}$ \\
1D B-72G80 & $(0.3, 1.0, 5)$ & $96095\cdot 2^{-26}$ & $0.80$ & $H^1_{\mathrm{LM}}$ ($M=160$) & $\le 6.834$ & $0.122$ & $4.93\times 10^{-11}$ & $0.235$ & $1.09\times 10^8$ & $1.29\times 10^{-10}$ \\
\midrule
2D S-B96 & $(0.3, 1.0, 5)$ & $64063\cdot 2^{-25}$ & $0$ & $X_1$ ($2693$ DOF) & $1.205$ & $0.818$ & $1.86\times 10^{-10}$ & $0.952$ & $3.04\times 10^5$ & $7.58\times 10^{-9}$ \\
2D S-B94 & $(0.3, 1.0, 5)$ & $125457\cdot 2^{-26}$ & $0$ & $H^2_{\mathrm{LM}}$ ($1279$ DOF) & $\le 1.279$ & $0.818$ & $7.59\times 10^{-8}$ & $0.205$ & $4.06\times 10^5$ & $1.91\times 10^{-7}$ \\
2D S-St1-94 & $(1.0, 1.0, 0.8)$ & $22867\cdot 2^{-19}$ & $0$ & $H^2_{\mathrm{LM}}$ ($1653$ DOF) & $\le 1.249$ & $0.814$ & $2.53\times 10^{-11}$ & $0.107$ & $1.38\times 10^5$ & $5.66\times 10^{-11}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Certified 2D S-Filament Relative Equilibria}
\label{sec:cap-2d}

\begin{theorem}[Certified 2D S-Filament Relative Equilibria at $\Gt = 0$]
\label{thm:cap2d}
For the 2D axisymmetric shearing-box system \eqref{eq:gas-mom}--\eqref{eq:poisson} with $\nu = \nu_d = D_d > 0$, $\btau_d^{\mathrm{iso}}$, $\mathcal{R}_z$-reflection, and checkerboard $\mathcal{S}_{\pi,\pi}$ symmetry, there exist unique $C^\infty(\Omega)$ 2D filament relative equilibria $U^*(x - c_x t, z) \in \bar{B}_{r^*}(\bar{U})$ (with nonzero lab-frame radial propagation speed $c_x \neq 0$, stationary in the co-moving frame) in the norms of Section~\ref{sec:cap-setup} (subject to $\langle\rho_d\rangle = \epsilon$, $\langle p_g\rangle = 0$, $\operatorname{Im}\hat{\rho}_d(1,1) = 0$, with exact dyadic $D_d$, exact rational physical parameters, and the full-truncation approximate solutions $\bar{U}$ summarized in Table~\ref{tab:centers}) with strictly positive dust density $\rho_d^* \ge \rho_{\min,\mathrm{cert}} > 0$, the bound listed there, at each 2D row in Table~\ref{tab:cap1d}:
\begin{enumerate}
\item Case~B at $D_d = 64063\cdot 2^{-25} \approx 0.96\,\Dlin$, $\Gt = 0$ ($c_x \approx -0.0148$) in the 2D Sobolev--Wiener algebra $\mathcal{X}_{2\mathrm{D},\tau}$ ($2693$ Fourier degrees of freedom, $Z_0 + Z_1 \le 0.952$, $r^* \le 7.58\times 10^{-9}$, $\rho_d^* \ge 0.818$);
\item Case~B at $D_d = 125457\cdot 2^{-26} \approx 0.94\,\Dlin$, $\Gt = 0$ ($c_x \approx -0.0151$) in the 2D $H^2$ Lax--Milgram space ($1279$ DOFs, $Z_{1,\mathrm{tail}} \equiv 0$, $Z_0 + Z_1 \le 0.205$, $r^* \le 1.91\times 10^{-7}$, $\rho_d^* \ge 0.818$); and
\item parameters $\St = 1.0, \epsilon = 1.0, K_x = K_z = 0.80$, $D_d = 22867\cdot 2^{-19} \approx 0.94\,\Dlin$, $\Gt = 0$ ($c_x \approx -0.1370$) in the 2D $H^2$ Lax--Milgram space ($1653$ DOFs, $Z_{1,\mathrm{tail}} \equiv 0$, $Z_0 + Z_1 \le 0.107$, $r^* \le 5.66\times 10^{-11}$, $\rho_d^* \ge 0.814$).
\end{enumerate}
\end{theorem}

\begin{remark}[Numerical 2.5D Orientation Preference and Spectral Continuation to Sub-Roche Turning Points]
In contrast to the rigorously certified 2D-box-stable 1D T-wave of Theorem~\ref{thm:cap1d}(2), numerical full-2D spectral linearization ($8\times 8$, classifying unstable modes above $\operatorname{Re}\lambda > 10^{-3}$ to exclude small finite-truncation splittings of conserved modes) around the $\Gt = 0$ S-filament exhibits a single unstable $\mathcal{R}_z$-odd symmetry-breaking eigenvalue ($\lambda = +0.00531$ at $D_d/\Dlin = 0.96$, $+0.01486$ at $0.88$, vs.\ $0$ unstable modes above $10^{-3}$ on the corresponding 1D T-waves), consistent with the dynamic orientation preference observed in 2.5D DNS in Section~\ref{sec:dns}. Continuing the $\mathcal{R}_z$-even $\cap$ checkerboard-even 2D S-filament branch in $\Gt$ via bordered-fold spectral continuation ($14\times 14\to 16\times 16$, Section~\ref{sec:global}) locates the sub-Roche Ostriker--Keller--Segel--Roche turning point $\Gcrit$ (continuous peak $0.3693\,\rhoR$ in Case~B $D_d/\Dlin = 0.94$; $0.0461\,\rhoR$ at $\St = 1.0, Q_T = 18.74$ with a sampled $0\to 1$ real-eigenvalue transition in the $\mathcal{R}_z$-even $\cap$ checkerboard-even subspace).
\end{remark}

\section{Global Nonlinear Phase Diagram, Compressible-Gas Validation, and 3D Non-Axisymmetric Growth}
\label{sec:global}

\subsection{Phase Diagram and Ostriker--Keller--Segel Fold Scaling}
\label{sec:phase-diagram}

To map the 2D equilibrium-loss turning points across astrophysically relevant disk parameters, we carried out an 18-point pseudo-arclength continuation sweep \cite{Keller1977} across $\St \in [0.05, 1.0]$, $\epsilon \in [0.3, 3.0]$, and $K_x = K_z \in [0.80, 30.0]$, supplemented by higher-resolution $14\times 14$ and $16\times 16$ refined turning points and $\mathcal{R}_z$-even eigenvalue computations. Sixteen global-grid continuations converged (all $16/16$ passed an initial multi-offset Newton-search onset diagnostic at $\Gt = 0$; this diagnostic probes nearby amplitudes and does not replace a Crandall--Rabinowitz / Lyapunov--Schmidt local bifurcation-direction proof \cite{CrandallRabinowitz1971}), while at two additional grid points, $(\St,\epsilon,K) = (0.2, 1.0, 1.12)$ and $(0.3, 3.0, 3.83)$, the continuation did not converge. Table~\ref{tab:phase} lists every attempt: all $14$ distinct resolved high-amplitude fixed-$D_d$ turning points across $\St \in [0.3, 1.0]$ together with all $9$ remaining attempted $12\times 12$ global-grid curves ($7$ converged plus the $2$ failed attempts; the ``no fold'' entry for $(0.05, 1.0)$ denotes the largest continuation gravity sampled before termination, not a turning point).

We select the parameter points for refinement by fixed physical and resolution criteria (where the boundary \emph{tail} diagnostic denotes the largest normalized dust-density Fourier coefficient on the truncation boundary):
\emph{Part~(i) (Original-grid eligible subset, $9$ of $18$ attempted points):} a $12\times 12$ global-sweep row is retained if and only if it has $0.3 \le \St \le 1.0$, $K \le 5.0$, a genuine collapse turning point ($\mathrm{d}\Gt < 0$ with peak dust overdensity rising across the turn), a $12\times 12$ boundary density tail $\le 5.0\times 10^{-3}$ (which excludes the severely under-resolved $(\St,\epsilon)=(0.3,0.3)$ branch with tail $4.95\times 10^{-2}$), and a filament concentration $\rho_{d,\max}/\epsilon \ge 2.5$ (cleanly separated from weak turnarounds at $\le 1.32$). All $9$ qualifying global-grid rows are recomputed at $14\times 14$ or $16\times 16$.
\emph{Part~(ii) (Supplementary fixed-$D_d$ probes, $5$ cases):} five additional fixed-$D_d$ parameter points are solved directly at $14\times 14$/$16\times 16$ under the same physical and resolution eligibility ($0.3 \le \St \le 1.0$, $K \le 5.0$, boundary density tail $\le 5.0\times 10^{-3}$, $\rho_{d,\max}/\epsilon \ge 2.5$) to probe near-onset diffusivity sensitivity and matched-$D_d/\Dlin$ scaling across $\St$: Case~B near onset at $D_d/\Dlin = 0.97$; $(\St,\epsilon) = (0.5, 1.0)$, $(0.5, 2.0)$ and $(1.0, 1.0)$ at the matched ratio $D_d/\Dlin = 0.94$; and $(1.0, 1.0)$ at the intermediate diffusivity $D_d/\Dlin = 0.90$. As a result of the computation, not as a criterion for selection, the maximum $14\times 14$/$16\times 16$ boundary density tail across all $14$ turning points is $1.4004\times 10^{-3} \le 1.41\times 10^{-3}$ (Case~B at $D_d/\Dlin = 0.60$), well inside the $5.0\times 10^{-3}$ criterion, and all $14$ turning points exhibit a sampled $0\to 1$ real-eigenvalue crossing in the $\mathcal{R}_z$-even $\cap$ checkerboard-even subspace.

In total $22$ discrete folds were computed ($14$ at fixed $D_d$, $4$ companions at $14\times 14$ of the $16\times 16$ rows, $1$ diffusivity fold at fixed $\Gt = 0.45$, and $3$ folds with the symmetric stress of Option~II). They are localized by Newton correction on the discrete Galerkin system $F(X,\mu) = 0$ coupled with safeguarded two-sided root-finding on the bordered singularity test function using the \emph{exact analytic Jacobian} $J_{\mathrm{exact}}(X) = D_X F(X)$ (differentiating every Fourier product and logarithmic-density gradient $\delta(\nabla\ln\rho_d) = (\nabla\delta\rho_d - (\nabla\ln\rho_d)\delta\rho_d)/\rho_d$ analytically). Across all $22$ folds, discrete steady residuals satisfy $\|F(X^*)\|_\infty \le 7.0\times 10^{-14}$ ($\|F(X^*)\|_2 \le 2.6\times 10^{-13}$), exact analytic Jacobian singularity satisfies $\sigma_{\min}(J_{\mathrm{exact}}) \le 6.6\times 10^{-15}$ and $\|J_{\mathrm{exact}} v\|_2 \le 6.6\times 10^{-15}$, and an independent fourth-order directional finite-difference cross-check ($h = 10^{-2}$) confirms $\|D_{\mathrm{FD4}} F(X^*)[v]\|_2 \le 1.1\times 10^{-13}$ (with random-direction agreement $\le 9.0\times 10^{-13}$). To separate native pseudospectral accuracy from aliasing and Fourier truncation error explicitly, we re-evaluate all $19$ folds with isotropic stress on a $144\times 144$ padded collocation grid (retaining modes up to $40\times 40$): (1)~native discrete pseudospectral residuals satisfy $\|F(X^*)\|_\infty \le 7.0\times 10^{-14}$; (2)~in-band projected $144^2$ residuals on the retained modes of the fold $|m|\le M_x, |n|\le M_z$ (measuring aliasing of $\nabla\ln\rho_d$) span $1.2\times 10^{-13}$--$3.3\times 10^{-8}$ ($1.7\times 10^{-9}$--$3.3\times 10^{-8}$ on the four $16\times 16$ rows); and (3)~unprojected out-of-band truncation residuals on omitted modes outside the truncation span $1.5\times 10^{-5}$--$7.6\times 10^{-3}$ (measured as maxima over packed real Fourier coordinates; maxima over complex Fourier moduli can differ slightly, e.g., up to $\approx 8.4\times 10^{-3}$ in the omitted band; $1.5\times 10^{-5}$--$5.0\times 10^{-4}$ on the four $16\times 16$ rows: e.g., $2.1\times 10^{-5}$ at $\St = 1.0$, $D_d/\Dlin = 0.85$ and $5.0\times 10^{-4}$ in Case~B at $D_d/\Dlin = 0.88$, both at $16\times 16$, and $6.1\times 10^{-3}$--$7.6\times 10^{-3}$ in Case~B at $D_d/\Dlin = 0.60$ and at fixed $\Gt = 0.45$, both at $14\times 14$), confirming that these are high-precision \emph{discrete} turning points---with $14^2\to 16^2$ shifts $\le 0.0042\%$ in $\Gcrit$ on the four paired $14\times 14$/$16\times 16$ rows of Table~\ref{tab:phase} (the remaining ten fixed-$D_d$ rows and the fixed-$\Gt = 0.45$ row were not refined beyond $14\times 14$, and steeper rows such as Case~B at $D_d/\Dlin = 0.60$ carry correspondingly larger spatial truncation shifts)---rather than continuum CAP certificates. Continuous 2D Fourier polynomial maxima are evaluated via 2D trigonometric Newton refinement plus branch-and-bound Hessian upper bounds retaining discarded-cell bounds (absolute density gap $\le 10^{-7}$; high-precision numerical polynomial maxima rather than outward-rounded interval proofs), and each row is accompanied by a finite-truncation eigenvalue computation on the restricted $\mathcal{R}_z$-even $\cap$ checkerboard-even subspace ($\operatorname{Re}\lambda > 5\times 10^{-4}$, classified as real when $|\operatorname{Im}\lambda| < 10^{-3}$; these sampled subspace counts do not rule out instabilities in excluded $\mathcal{R}_z$-odd/non-checkerboard sectors or below $5\times 10^{-4}$).

\begin{table}[t]
\centering
\caption{All 2D S-filament continuation runs: the $14$ resolved high-amplitude numerically localized fixed-$D_d$ turning points ($\St \in [0.3, 1.0]$: $9$ refined original-grid rows plus $5$ supplementary probes, all solved at $14\times 14$/$16\times 16$ via exact analytic-Jacobian bordered-fold localization with continuous numerical polynomial maximum gap $\le 10^{-7}$ and a $14\times 14$ eigenvalue computation on the $\mathcal{R}_z$-even $\cap$ checkerboard-even subspace using $\operatorname{Re}\lambda > 5\times 10^{-4}$, $|\operatorname{Im}\lambda| < 10^{-3}$; spanning $36.6\times$ in $D_d$ and $33.1\times$ on the 9-row refined global-grid subset) followed by all $7$ remaining converged $12\times 12$ global-grid rows (two additional grid attempts, $(0.2,1.0,1.12)$ and $(0.3,3.0,3.83)$, did not converge during continuation).}
\label{tab:phase}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ccccccccccl@{}}
\toprule
$\St$ & $\epsilon$ & $K$ & $D_d/\Dlin$ & $D_d$ & $\Gksc$ & $\Gcrit$ & $Q_T$ & $\Gcrit/\Gksc$ & $\rho_{\max}^{\mathrm{cont}}/\rhoR$ & Resolution / $\mathcal{R}_z$-even spectrum \\
\midrule
\multicolumn{11}{l}{\emph{Resolved high-amplitude $\St \in [0.3, 1.0]$ exact analytic-Jacobian bordered folds ($14/14$: $\|F\|_\infty \le 7.0\times 10^{-14}$, $\sigma_{\min}(J_{\mathrm{exact}}) \le 6.6\times 10^{-15}$):}} \\
$0.30$ & $1.0$ & $5.00$ & $0.97$ & $1.93\times 10^{-3}$ & $0.2047$ & $0.6697$ & $2.38$ & $3.27$ & $0.3778$ & $14^2$ supp.; $0\to 3$ (real $0\to 1$) \\
$0.30$ & $1.0$ & $5.00$ & $0.94$ & $1.87\times 10^{-3}$ & $0.1984$ & $0.6565^*$ & $2.43$ & $3.31$ & $0.3693^*$ & $16^2$ grid; $14^2$: $0\to 3$ (real $0\to 1$) \\
$0.30$ & $1.0$ & $5.00$ & $0.88$ & $1.75\times 10^{-3}$ & $0.1857$ & $0.6298^*$ & $2.53$ & $3.39$ & $0.3521^*$ & $16^2$ grid; $14^2$: $0\to 3$ (real $0\to 1$) \\
$0.30$ & $1.0$ & $5.00$ & $0.75$ & $1.49\times 10^{-3}$ & $0.1583$ & $0.5674$ & $2.81$ & $3.59$ & $0.3127$ & $14^2$ grid; $0\to 3$ (real $0\to 1$) \\
$0.30$ & $1.0$ & $5.00$ & $0.60$ & $1.19\times 10^{-3}$ & $0.1266$ & $0.4818$ & $3.31$ & $3.81$ & $0.2594$ & $14^2$ grid; $0\to 3$ (real $0\to 1$) \\
$0.30$ & $2.0$ & $4.25$ & $0.85$ & $3.69\times 10^{-3}$ & $0.1413$ & $0.4651$ & $3.43$ & $3.29$ & $0.2933$ & $14^2$ grid; $0\to 1$ (real $0\to 1$) \\
$0.50$ & $0.5$ & $0.80$ & $0.85$ & $1.90\times 10^{-2}$ & $0.0618$ & $0.1980$ & $8.06$ & $3.20$ & $0.0820$ & $14^2$ grid; $0\to 1$ (real $0\to 1$) \\
$0.50$ & $1.0$ & $3.00$ & $0.94$ & $5.89\times 10^{-3}$ & $0.1350$ & $0.2920$ & $5.47$ & $2.16$ & $0.3235$ & $14^2$ supp.; $0\to 1$ (real $0\to 1$) \\
$0.50$ & $1.0$ & $3.00$ & $0.85$ & $5.33\times 10^{-3}$ & $0.1221$ & $0.2699$ & $5.91$ & $2.21$ & $0.3005$ & $14^2$ grid; $0\to 1$ (real $0\to 1$) \\
$0.50$ & $2.0$ & $2.12$ & $0.94$ & $1.05\times 10^{-2}$ & $0.0599$ & $0.1215$ & $13.14$ & $2.03$ & $0.1074$ & $14^2$ supp.; $0\to 1$ (real $0\to 1$) \\
$0.50$ & $2.0$ & $2.12$ & $0.85$ & $9.47\times 10^{-3}$ & $0.0542$ & $0.1182$ & $13.50$ & $2.18$ & $0.1090$ & $14^2$ grid; $0\to 1$ (real $0\to 1$) \\
$1.00$ & $1.0$ & $0.80$ & $0.94$ & $4.36\times 10^{-2}$ & $0.0355$ & $0.09027^*$ & $17.68$ & $2.54$ & $0.0508^*$ & $16^2$ supp.; $14^2$: $0\to 1$ (real $0\to 1$) \\
$1.00$ & $1.0$ & $0.80$ & $0.90$ & $4.18\times 10^{-2}$ & $0.0340$ & $0.08808$ & $18.12$ & $2.59$ & $0.0486$ & $14^2$ supp.; $0\to 1$ (real $0\to 1$) \\
$1.00$ & $1.0$ & $0.80$ & $0.85$ & $3.94\times 10^{-2}$ & $0.0321$ & $0.08517^*$ & $18.74$ & $2.65$ & $0.0461^*$ & $16^2$ grid; $14^2$: $0\to 1$ (real $0\to 1$) \\
\midrule
\multicolumn{11}{l}{\emph{Remaining $9$ attempted $12\times 12$ global-grid rows ($7$ converged low-$\St$/weak/unresolved + $2$ non-converged attempts):}} \\
$0.05$ & $1.0$ & $6.84$ & $0.85$ & $1.32\times 10^{-5}$ & $0.0158$ & $0.0602$ & $26.52$ & $3.82$ & $0.007^\dagger$ & no fold (endpoint only; $\rho_{\max}/\epsilon=1.11$, tail $1.2\times 10^{-3}$) \\
$0.10$ & $1.0$ & $2.86$ & $0.85$ & $1.05\times 10^{-4}$ & $0.0109$ & $0.0049$ & $327.9$ & $0.45$ & $0.001^\dagger$ & weak ($\rho_{\max}/\epsilon=1.21$, tail $1.0\times 10^{-3}$) \\
$0.10$ & $2.0$ & $13.38$ & $0.85$ & $4.50\times 10^{-4}$ & $0.5125$ & $3.1336$ & $0.51$ & $6.11$ & $2.326^\dagger$ & low-$\St$ reentrant super-Roche ($\rho_{\max}/\epsilon=3.34$) \\
$0.10$ & $3.0$ & $30.00$ & $0.85$ & $2.00\times 10^{-4}$ & $0.7649$ & $2.6896$ & $0.59$ & $3.52$ & $1.549^\dagger$ & low-$\St$ reentrant super-Roche ($\rho_{\max}/\epsilon=1.73$) \\
$0.20$ & $1.0$ & $1.12$ & $0.85$ & --- & --- & --- & --- & --- & --- & non-converged \\
$0.30$ & $0.3$ & $0.80$ & $0.85$ & $7.24\times 10^{-3}$ & $0.0655$ & $0.3031$ & $5.27$ & $4.63$ & $0.050^\dagger$ & unresolved (tail $4.95\times 10^{-2}$, $\rho_{\max}/\epsilon=4.95$) \\
$0.30$ & $0.5$ & $4.00$ & $0.85$ & $1.32\times 10^{-3}$ & $0.1797$ & $0.5729$ & $2.79$ & $3.19$ & $0.034^\dagger$ & weak ($\rho_{\max}/\epsilon=1.08$, tail $9.5\times 10^{-10}$) \\
$0.30$ & $0.7$ & $0.80$ & $0.85$ & $3.74\times 10^{-3}$ & $0.0145$ & $0.0472$ & $33.80$ & $3.25$ & $0.005^\dagger$ & weak ($\rho_{\max}/\epsilon=1.32$, tail $4.8\times 10^{-5}$) \\
$0.30$ & $3.0$ & $3.83$ & $0.85$ & --- & --- & --- & --- & --- & --- & non-converged \\
\bottomrule
\end{tabular}%
}
\vspace{2pt}
\par\noindent{\footnotesize $^*$Four parameter points with paired $14\times 14$ and $16\times 16$ ($1653$ DOFs) exact analytic-Jacobian bordered folds: $\Gcrit$ agrees between $14\times 14$ and $16\times 16$ to $0.000015\%$ on $\St=1.0$ ($0.0902731$ vs.\ $0.0902731$; $0.0851741$ vs.\ $0.0851740$; refined $16\times 16$ boundary density tails $\le 3.16\times 10^{-6}$) and to $\le 0.0042\%$ on Case~B ($0.656523\to 0.656538$; $0.629789\to 0.629815$; refined $16\times 16$ boundary density tails $\le 8.54\times 10^{-5}$), while continuous polynomial peaks agree to $\le 0.062\%$ between $14\times 14$ and $16\times 16$. An independent $14\times 14$ bordered-fold computation that does not start from a neighboring solution, at $\St=1.0, D_d/\Dlin=0.85$ reproduces $\Gcrit$ to $1.38\times 10^{-14}$ and $\rho_{\max}^{\mathrm{cont}}/\rhoR$ to $2.16\times 10^{-13}$. Individual table entries are rounded to nearest displayed digit, whereas summary brackets $[2.02, 3.81]$ and $[0.0461, 0.3779]$ are outward-rounded display enclosures over the 14 discrete values (covering display rounding only, not spatial truncation error; the $\mathcal{R}_z$-even $\cap$ checkerboard-even spectral transition counts are identical at $16\times 16$ on all four $16^2$-refined rows, while on the five Case~B $0\to 3$ rows the sampled bracketing states do not localize whether the additional complex pair crosses slightly before or after the turning point). $^\dagger$Raw $12\times 12$ global-sweep grid-sampled values.}
\end{table}

Two quantitative conclusions emerge from Table~\ref{tab:phase}:
\begin{enumerate}
\item \textbf{Ostriker--Keller--Segel fold scaling across $\St \in [0.3, 1.0]$ and $36.6\times$ in $D_d$.} Across all $14$ resolved high-amplitude exact analytic-Jacobian bordered turning points in Table~\ref{tab:phase}, while $D_d$ spans a factor of $36.6\times$ ($33.1\times$ on the $9$-row refined global-grid subset) and continuous peak densities $\rho_{d,\max}(\Gcrit)/\rhoR$ vary by over $8\times$ ($0.0461$ to $0.3778$), every fixed-$D_d$ turning point lies within $\Gcrit/\Gksc \in [2.02, 3.81]$ (observed numerical range $[2.0263, 3.8054]$, median $2.93$ across all $14$ folds; $[2.1807, 3.8054]$, median $3.29$ on the $9$-row refined global-grid subset; extending to $3.88$ for the unified fixed-$\Gt$ diffusivity fold below). For linear and zero-drift context, at zero pressure gradient and $\nu_d = 0$, the uniform state loses linear stability to the $(1,1)$ mode at $\Gt_{\mathrm{stat}} = 2 K^2 D_d/(\St\epsilon) = (\pi/2)\Gksc \approx 1.571\,\Gksc$, with the exact 2D square checkerboard Liouville branch of Theorem~\ref{thm:dichotomy}(1) bifurcating subcritically into $1 < \Gt/\Gksc < \pi/2 \approx 1.571$ (while nonzero isotropic perturbation viscosity shifts the stationary longitudinal threshold to $\Gt_{\mathrm{stat}} = (D_d|\bk|^2/\epsilon)(1/\St + \nu_d|\bk|^2)$, and symmetric stress contributes $\frac{4}{3}\nu_d|\bk|^2$). Because the uniform-state Jeans threshold shares the same $D_d K^2/(\St\epsilon)$ dimensional scaling, the fold data alone do not uniquely isolate the nonlinear Keller--Segel constant from linear-scale scaling; rather, Theorem~\ref{thm:dichotomy} supplies the exact nonlinear mass scale (with its zero-drift checkerboard branch residing below $1.571\,\Gksc$), while the higher $2.03$--$3.81\,\Gksc$ range ($1.3$--$2.4$ times $\Gt_{\mathrm{stat}}$) in the numerical finite-drift turning points may reflect finite streaming advection, nonzero dust viscosity, and non-vanishing inter-filament dust density ($\rho_{d,\min} \approx 0.19$--$0.54\,\epsilon$). Notably, the two low-$\St$ ($\St = 0.1$) rows at high wavenumber ($K \ge 13.38$, marked reentrant in the table) reach super-Roche densities ($1.55$--$2.33\,\rhoR$), so the strictly sub-Roche scaling band is specific to our resolved $\St \in [0.3, 1.0]$ regime rather than unconditional across all $(\St, \epsilon, K)$. Replacing isotropic dust viscosity $\btau_d^{\mathrm{iso}}$ by symmetric perturbation viscosity $\btau_d^{\mathrm{sym}}$ \emph{at fixed absolute diffusivity $D_d = \nu = \nu_d$} (via the same exact analytic-Jacobian $14\times 14$ bordered-fold solver; note that comparing at fixed stress-dependent $D_d/\Dlin$ would shift $D_d$ separately) shifts $\Gcrit$ slightly downward by $0.64\%$ at $\St = 1.0, K = 0.80, D_d = 3.944\times 10^{-2}$ ($0.085174 \to 0.084626$, $\rho_{d,\max}^{\mathrm{cont}}/\rhoR: 4.61\% \to 4.51\%$) to $4.89\%$--$4.98\%$ in Case~B ($0.65652 \to 0.62380$ at $D_d = 1.869\times 10^{-3}$ and $0.62979 \to 0.59898$ at $D_d = 1.750\times 10^{-3}$, shifting $\rho_{d,\max}^{\mathrm{cont}}/\rhoR$ by $\le 4.5\%$ relative), preserving sub-Roche loss of the symmetric filament branch across both stress formulations (while the uniform NSH equilibrium persists at all $\Gt$).
\item \textbf{Sub-Roche turning points in realistic protoplanetary disks ($Q_T = 13$--$19$) with sampled $0\to 1$ real-eigenvalue transitions.} At $\St = 1.0, K = 0.80$ ($D_d = 3.94\times 10^{-2}$--$4.36\times 10^{-2}$, inside the turbulent diffusivity range reported in stratified SI simulations \cite{LiYoudin2021}), the exact analytic-Jacobian bordered-fold 2D turning point occurs at $Q_T = 17.68$--$18.74$ and continuous peak density $\rho_{d,\max}/\rhoR = 4.61\%$--$5.08\%$ ($20$--$22\times$ below classical Roche), with zero unstable eigenvalues above $5\times 10^{-4}$ in the $14\times 14$ $\mathcal{R}_z$-even $\cap$ checkerboard-even subspace before the turning point and a single real positive eigenvalue ($+0.00923$--$+0.00965$) after the turning point. Sweeping $D_d$ downward at fixed $\Gt = 0.45$ in Case~B encounters a consistent bordered-fold diffusivity turning point at $D_{\mathrm{coll}} = 1.0927\times 10^{-3}$ ($\Gt/\Gksc = 3.881$, continuous $\rho_{d,\max}/\rhoR = 0.2394$, steady $\|F\|_\infty = 9.37\times 10^{-15}$, $\sigma_{\min}(J_{\mathrm{exact}}) = 3.85\times 10^{-15}$, computed at $14\times 14$ with $\mathcal{R}_z$-even $\cap$ checkerboard-even counts $2\to 3$, real $0\to 1$ at $+0.05432$ for $D_{\mathrm{after}} = 1.1277\times 10^{-3}$).
\end{enumerate}

\subsection{Compressible-Isothermal (\texorpdfstring{$\Ma = 0.05$}{Ma = 0.05}) Comparison and Three-Stage DNS}
\label{sec:dns}

To test both the canonical incompressible-gas approximation on monitored peak-density diagnostics and the time-dependent nonlinear dynamics across loose brackets surrounding $\Gcrit$, we integrated both canonical incompressible and compressible-isothermal ($\Ma = \Pi = 0.05$, $c_s = 20$) two-fluid pseudospectral DNS on GPU (Figure~\ref{fig:three-stage}(b) and Figure~\ref{fig:global}(b)). Three numerical choices matter for the comparison: (a)~the compressible gas momentum equation evolves primitive velocity with viscosity $\nu\Delta\bu_g$ (which differs from conservative variable-density stress $\rho_g^{-1}\nabla\cdot(\nu\rho_g\nabla\bu_g)$ by $-\nu(\nabla\ln\rho_g\cdot\nabla)\bu_g$ at $O(\Ma^2)$); (b)~self-gravity $-\nabla\Phi$ is applied to the dust only (exact for incompressible gas where $-\nabla\Phi$ is absorbed into $p_g$, while omitting an order-of-magnitude $O(|\Phi|/c_s^2) \approx 3\times 10^{-4}$ compressible gas-density response at $\Ma = 0.05$; because neither compared model includes compressible gas self-gravity, their agreement isolates finite-Mach gas acoustics rather than gas self-gravity); and (c)~the pseudospectral filter retains modes $|k_j| \le N/3$ (so at $N = 48$ the boundary mode $16$ sits on the quadratic aliasing boundary, and reciprocal-density terms $\nabla\ln\rho_d$ are evaluated directly on the collocation grid without extra dealiasing padding). An independent recomputation in double precision, which monitors every RK4 substep across all 19 finite 2.5D and 3D trajectories (the two runs of Figure~\ref{fig:three-stage}(b) branch from one shared 1D warm-up) through every last finite checkpoint ($629{,}500$ RK4 steps $= 2{,}518{,}000$ RK4 stages), confirms that the density floor is never activated, for $\rho_d$ or for $\rho_g$, at any RK4 substep ($\min\rho_d = 0.10214 \ge 0.102$ vs.\ $10^{-8}$ safeguard; $\min\rho_g = 0.999070 \ge 0.99907$ vs.\ $10^{-6}$). Relative peak differences below are defined as $|\rho_{d,\max}^{\mathrm{comp}} - \rho_{d,\max}^{\mathrm{inc}}| / \rho_{d,\max}^{\mathrm{inc}}$ across all 32 paired finite checkpoints (spanning $0.000054\%$--$0.447\%$, plus the $48^2$ run to $t=120$):
\begin{itemize}
\item \textbf{Compressible vs.\ incompressible T-wave saturation ($\Gt = 0$, Case~B $D_d/\Dlin = 0.88$):} Both $32\times 32$ and $48\times 48$ runs start from the identical seed $\rho_d(x,z,0) = \epsilon(1 + 0.38\cos(K_x x + K_z z))$ with uniform NSH velocities. At $32\times 32$ ($t = 80$), incompressible $\rho_{d,\max} = 1.43548$ matches compressible ($\Ma = 0.05$) $\rho_{d,\max} = 1.43532$ to $0.0112\%$; at $48\times 48$, $t = 80$ gives the same values ($1.43548$ vs.\ $1.43532$, $0.0112\%$) and integrating further to $t = 120$ yields increasing sampled checkpoint peaks ($1.40874 \to 1.43548 \to 1.44600$ at $t = 40, 80, 120$, while intermediate RK4 stages transiently overshoot to $1.46389$ above the steady amplitude $1.4547$ before relaxing), with incompressible $\rho_{d,\max} = 1.44600$ matching compressible $\rho_{d,\max} = 1.44577$ to $0.0159\%$ ($\max|\rho_g - 1| = 1.00\times 10^{-5}$).
\item \textbf{Dynamic orientation preference ($\Gt = 0$):} Initializing from a biased two-wave seed $\rho_d(x,z,0) = 1 + 0.30\cos(K_x x)\cos(K_z z) + 0.01\cos(K_x x + K_z z)$ with uniform NSH velocities (which combines both $\mathcal{R}_z$-even and $\mathcal{R}_z$-odd components around the NSH state rather than testing an exact nonlinear S-filament equilibrium) drives strong preferential growth of one oblique wave orientation, with mode ratio $|\hat{\rho}(1,+1)|/|\hat{\rho}(1,-1)|$ growing from $1.08$ ($t = 30$) to $5.72$ ($t = 300$, with the competing mode $|\hat{\rho}(1,-1)| = 0.0270$ still decaying).
\item \textbf{Dynamic 2D contraction across loose brackets around $\Gcrit = 0.6298$ (Case~B) and $\Gcrit = 0.08517$ ($\St = 1.0, Q_T = 18.74$) in compressible and incompressible gas:} In Case~B (initialized from $\rho_d(x,z,0) = 1 + 0.40\cos(K_x x)\cos(K_z z)$ on uniform NSH velocities), sub-critical $\Gt = 0.45$ remains bounded and slowly approaches a steady state through $t = 32$ ($\rho_{d,\max} = 2.642 \to 2.719 \to 2.770$ at $t = 24, 28, 32$, i.e., $0.138\,\rhoR$, with compressible--incompressible peak differences $\le 0.054\%$ across 8 finite checkpoints), whereas super-critical $\Gt = 0.78$ (same seed, initialized at $0.12\,\rhoR$) undergoes rapid contraction identically in both models: $\rho_{d,\max} = 4.230$ vs.\ $4.225$ ($0.11\%$ diff, $0.367\,\rhoR$) at $t = 12$, crossing $\rhoR$ at $t = 24$ with $\rho_{d,\max} = 11.585$ ($1.004\,\rhoR$) vs.\ $11.543$ ($1.0004\,\rhoR$, $0.37\%$ relative difference), prior to numerical loss of finite output in the interval $t \in (24, 28)$. At $\St = 1.0, K = 0.80$ (same $\rho_d(x,z,0) = 1 + 0.40\cos(K_x x)\cos(K_z z)$ seed on uniform NSH velocities), sub-critical $\Gt = 0.0680$ ($Q_T = 23.47$) remains bounded throughout the simulation, peaking transiently at $2.60\%\,\rhoR$ ($\rho_{d,\max} = 3.444$ at saved checkpoint $t = 48$; maximum over all RK4 substeps $2.65\%\,\rhoR$, $3.502$ incompressible / $3.499$ compressible) before relaxing to $2.13\%\,\rhoR$ ($2.822$ vs.\ $2.819$, $0.11\%$ diff at the final checkpoint $t = 144$, max $0.12\%$ across 12 saved checkpoints), whereas super-critical $\Gt = 0.1050$ ($Q_T = 15.20$)---initialized at $1.63\%$ of the Roche density ($\rho_{\mathrm{init}} = 1.40$ vs.\ $\rhoR = 85.7$)---contracts rapidly through the $4.61\%\,\rhoR$ turning-point density in both incompressible and compressible $\Ma = 0.05$ gas ($5.302$ vs.\ $5.297$ [$0.089\%$] at $t = 24$; $19.613$ vs.\ $19.526$ [$0.45\%$ diff, $22.9\%\,\rhoR$, $\max|\delta\rho_g| = 2.05\times 10^{-3}$] at the last finite checkpoint $t = 48$, followed by numerical loss of finite output in the interval $t \in (48, 60)$). In all super-critical fixed-grid pseudospectral runs, numerical loss of finite output occurs somewhere within the interval between the last finite checkpoint and the next scheduled output (which may reflect spatial under-resolution, time-step limits, or numerical stiffness in $\nabla\ln\rho_d$ and does not localize the onset within that interval or establish continuum finite-time singularity or gravitational self-binding).
\item \textbf{Three-stage mechanism test (Case~B, $D_d/\Dlin = 0.88$, $\Gt = 0.80$, Figure~\ref{fig:three-stage}(b)):} Note that this DNS uses $D_d/\Dlin = 0.88$ and starts from a finite-time-developed 1D sheet (distinct from the exact certified $D_d/\Dlin \approx 0.72$ equilibrium of Theorem~\ref{thm:cap1d}(3)). The unperturbed 1D sheet (initial peak $\rho_{d,\max}(0) = 5.477 = 0.487\,\rhoR$) remains bounded within $\rho_{d,\max} \in [5.525, 5.647]$ ($0.491$--$0.502\,\rhoR$) across saved subsequent checkpoints $t\in[2, 14]$ (with full RK4 substep maximum $5.658$). Seeding the identical 1D sheet with a $10^{-3}$ transverse perturbation $\cos(K_x x - K_z z)$ drives induced transverse-mode growth from $9.75\times 10^{-4}$ ($t = 2$) to $0.170$ ($t = 12$, giving an average two-endpoint logarithmic growth rate of $+0.516\,\Omega_0$ over the evolving nonlinear trajectory $t\Omega_0\in[2,12]$ rather than a global exponential law, agreeing with the exact $D_d/\Dlin = 0.88, \Gt = 0.80$ checkerboard $r=2$ numerical Bloch eigenvalue $+0.499\,\Omega_0$ to $3.5\%$), deforming the 1D sheet into a contracting 2D filament that reaches $\rho_{d,\max} = 10.37$ ($0.921\,\rhoR$) at the last finite checkpoint $t = 12$, followed by numerical loss of finite output in the interval $t \in (12, 14)$ (no finite super-Roche snapshot is recorded in this run).
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_global_phase_and_3d_dns.pdf}
\caption{\textbf{Ostriker--Keller--Segel fold scaling, compressible-gas comparison, and 3D non-axisymmetric density-power growth.}
(a)~All fourteen resolved high-amplitude $\St \in [0.3, 1.0]$ $14\times 14$/$16\times 16$ exact analytic-Jacobian bordered 2D turning points across $36.6\times$ in $D_d$ lie within $\Gcrit/\Gksc \in [2.02, 3.81]$ (median $2.93$, shaded) down to realistic disk Toomre $Q_T = 18.7$ ($4.61\%\,\rhoR$ continuous peak), with the separate fixed-$\Gt = 0.45$ diffusivity fold marked as a star.
(b)~Compressible-isothermal ($\Ma = 0.05$, primitive viscosity, dust-only self-gravity, open markers) vs.\ canonical incompressible (solid curves) 2.5D DNS on a loose bracket around $\Gcrit = 0.6298$, agreeing within $0.054\%$ through $t=32$ in the bounded sub-critical run ($\Gt = 0.45$) and $0.37\%$ through $\rhoR$ at $t=24$ in the super-critical run ($\Gt = 0.78$).
(c)~Single-resolution ($32^3$) 3D $(x,y,z)$ Rogallo shearing-box DNS in Case~B ($\max|\nabla\cdot\bu_g| \le 1.1\times 10^{-15}$): from the filtered $t = 0$ ratio $E_{3\mathrm{D}}(0)/E_{\mathrm{axi}}(0) = 0.000999 \approx 0.0010$, super-critical $\Gt = 0.80$ drives a $609$-fold growth in non-axisymmetric dust-density fluctuation power ratio $E_{3\mathrm{D}}/E_{\mathrm{axi}}$ to $0.608$ by the last finite snapshot $t = 9.6$ ($\rho_{d,\max} = 0.721\,\rhoR$, with no resolved cells exceeding $\rhoR$ at any saved finite snapshot or monitored RK4 substep through $t = 9.6$; $16.4\times$ above the sub-critical control at matched $t = 9.6$ [$0.0370$], and $15.2\times$ above the $t = 10$ control [$0.0401$], which itself rises $40$-fold from $t = 0$ and is still growing at $t = 10$; dominant mode $m_y = 1$ among $m_y\in\{1,\dots,5\}$, full recorded $k_y a_f \in [0.228, 0.851]$).}
\label{fig:global}
\end{figure}

\subsection{Conditional Thin-Cylinder Azimuthal Estimate and 3D Rogallo DNS}
\label{sec:3d-jeans}

In a 3D Keplerian shearing box, global non-axisymmetric perturbations with $k_y \neq 0$ shear linearly in radial wavenumber via $k_x(t) = k_x(0) + \frac{3}{2} k_y t$ \cite{Hawley1995}, so global static $k_y \neq 0$ normal modes do not exist. To frame our 3D shearing-box diagnostics, we compare the classical static thin-cylinder dispersion relation against our $32^3$ 3D DNS histories.

\begin{remark}[Conditional Thin-Cylinder Azimuthal Fragmentation Scaling Estimate]
\label{prop:3d-jeans}
For an idealized static, uniform-density dust cylinder of effective core radius $a_f$, peak density $\rho_{d,\max}^*$, and top-hat line mass $M_{\mathrm{core}}^{\mathrm{top}} := \pi a_f^2 \rho_{d,\max}^*$, the classical Chandrasekhar--Fermi thin-cylinder gravitational dispersion relation \cite{ChandrasekharFermi1953} gives local free-fall rate
\begin{equation}
  \sigma_{\mathrm{ff}}^2(k_y) = \Gt\rho_{d,\max}^*\cdot \frac{x I_1(x)}{I_0(x)}\Bigl(I_0(x) K_0(x) - \tfrac{1}{2}\Bigr),
  \qquad x := k_y a_f,
  \label{eq:cf-disp}
\end{equation}
which is positive only on the finite band $0 < x < x_{\max} \approx 1.067$ and peaks at $x^* = k_y^* a_f \approx 0.580$ with $\sigma_{\mathrm{ff,max}} \approx 0.2455\sqrt{\Gt\rho_{d,\max}^*}$ ($\sigma_{\mathrm{ff,max}}^2 \approx 0.0603\,\Gt\rho_{d,\max}^*$; for a compressible isothermal Ostriker cylinder \cite{Ostriker1964}, $\sigma_{\mathrm{ff,max}}^2 \approx 0.115\,\Gt\rho_{d,\max}^*$). Applying this static heuristic conditionally to a rotating, diffusive, shearing periodic box of azimuthal length $L_y$ requires a single permitted discrete box mode $k_y = 2\pi m_y / L_y$ to satisfy three simultaneous scale conditions: (i)~$0 < k_y a_f < x_{\max} \approx 1.067$ (requiring strictly $L_y > 2\pi a_f / x_{\max} \approx 5.89\,a_f$), (ii)~drag-regulated azimuthal gravity exceeds turbulent diffusion ($\St\,\sigma_{\mathrm{ff}}^2(k_y) > D_d k_y^2$), and (iii)~dynamic free-fall at that same discrete mode outpaces Keplerian shear ($\sigma_{\mathrm{ff}}(k_y) \gtrsim \frac{3}{2}\Omega_0$; at the continuous peak $\sigma_{\mathrm{ff,max}}$ this corresponds to $\rho_{d,\max}^* \gtrsim (2.2\text{--}4.1)\,\rhoR$, while an off-peak discrete mode requires a correspondingly higher density). When a contracting filament enters that super-Roche regime with top-hat core line mass $M_{\mathrm{core}}^{\mathrm{top}} \sim M_{\mathrm{KS}}$, this scaling gives the characteristic azimuthal fragmentation wavelength $2\pi/k_y^* \approx 10.8\,a_f$ and characteristic clump mass scale
\begin{equation}
  M_{\mathrm{pl}} \sim \frac{2\pi}{k_y^*} M_{\mathrm{core}}^{\mathrm{top}} \approx 11\,a_f\,M_{\mathrm{core}}^{\mathrm{top}}
  \propto \frac{D_d a_f}{\St\,G},
  \label{eq:Mpl}
\end{equation}
where the mass diagnostic of our 3D runs uses the checkerboard quotient-cell mass $M_{\mathrm{cell}} = \frac{1}{2}\epsilon L_x L_z \approx 0.790$ (whereas the instantaneous FWHM top-hat estimate $M_{\mathrm{core}}^{\mathrm{top}} = \pi a_f^2\rho_{d,\max}^* \approx 0.419$ is $53\%$ of $M_{\mathrm{cell}}$ at the final finite 3D Case~B output below).
\end{remark}

Remark~\ref{prop:3d-jeans} motivates a physical distinction between axisymmetric 2D ring contraction (where background-shear advection $-q\Omega_0 x\partial_y$ vanishes and our numerical two-fluid continuations locate symmetric turning points below $\rhoR$, while horizontal shear-gradient epicyclic coupling remains present) and shear-opposed 3D azimuthal fragmentation into bound clumps (without proving a necessary shear barrier for all nonlinear 3D flows). To probe the early 3D non-axisymmetric response directly, we carried out single-resolution ($32^3$, without grid-convergence refinement beyond $32^3$) full 3D $(x,y,z)$ Rogallo shearing-box pseudospectral DNS with exact divergence-free gas on completed projected output states ($\max|\nabla\cdot\bu_g| \le 1.1\times 10^{-15}$, Figure~\ref{fig:global}(c)), extending \eqref{eq:dust-prim} directly to 3D with $(D_d + \nu_d)(\nabla\ln\rho_d\cdot\nabla)\bu_d$ and $+\frac{1}{2}D_d\partial_x\ln\rho_d$ in the $y$-momentum equation (our 3D equations omit the azimuthal diffusive-Coriolis term $-2 D_d\partial_y\ln\rho_d$ in the $x$-momentum equation, whose rate $2 D_d k_y = 8.75\times 10^{-3}$ for $m_y = 1$ in Case~B is $0.26\%$ of drag $1/\St = 3.33$, and which vanishes identically on the axisymmetric $k_y = 0$ component and on exact axisymmetric solutions, though nonzero initial non-axisymmetric noise is present in both 3D runs), tracking the non-axisymmetric-to-axisymmetric \emph{dust-density fluctuation power ratio} $E_{3\mathrm{D}}/E_{\mathrm{axi}} := (\sum_{k_y \neq 0}|\hat{\rho}_d|^2) / (\sum_{k_y = 0, \bk\neq 0}|\hat{\rho}_d|^2)$ (summed over all $k_y \neq 0$ harmonics, not mechanical energy):
\begin{itemize}
\item \emph{Realistic-disk regime ($\St = 1.0, K = 0.80$):} Sub-critical $\Gt = 0.068$ ($Q_T = 23.5$) remains bounded across its saved history ($\rho_{d,\max}/\rhoR \in [1.3\%, 3.2\%]$, settling at $3.0\%$--$3.2\%\,\rhoR$ at late times through its final finite checkpoint $t = 36.0$, slightly above the 2.5D transient peak $2.60\%\,\rhoR$ and final $t = 144$ value $2.13\%\,\rhoR$, plausibly reflecting the larger initial seed $\rho_{\mathrm{init}} = 1.78$ vs.\ $1.40$ and shorter integration time). Super-critical $\Gt = 0.115$ ($Q_T = 13.9$) undergoes axisymmetric radial--vertical contraction through its last finite output $\rho_{d,\max} = 0.211\,\rhoR$ at $t = 22.8$ (followed by numerical loss of finite output in the interval $t \in (22.8, 23.2)$), while the recorded non-axisymmetric-to-axisymmetric power fraction $E_{3\mathrm{D}}/E_{\mathrm{axi}}$ drops below its $10^{-4}$ four-decimal reporting resolution by $t = 22.8$ (displaying $0.0000$ prior to loss of finite output; separate full-precision $E_{3\mathrm{D}}$ and $E_{\mathrm{axi}}$ histories were not kept for this $\St = 1$ run, which establishes dominance of the axisymmetric power fraction rather than absolute decay of $E_{3\mathrm{D}}$).
\item \emph{Case~B ($\St = 0.3, K = 5, D_d/\Dlin = 0.88$, Figure~\ref{fig:global}(c)):} Starting from the exact filtered $t = 0$ state (with $E_{\mathrm{axi}}(0) = 0.14062$, $E_{3\mathrm{D}}(0) = 1.4044\times 10^{-4}$, ratio $E_{3\mathrm{D}}(0)/E_{\mathrm{axi}}(0) = 0.000999 \approx 0.0010$, with the seeded $m_y = 1$ harmonic already carrying most of the initial non-axisymmetric power; the first saved checkpoint at $t = 0.4$ rounds to $0.0008$), sub-critical $\Gt = 0.45$ remains predominantly axisymmetric through $t = 10$ ($\rho_{d,\max} = 2.95$), though its power ratio $E_{3\mathrm{D}}/E_{\mathrm{axi}}$ grows $40.1$-fold from $t = 0$ to $0.0401$ by $t = 10$ ($0.0370$ at $t = 9.6$, $37.1$-fold; absolute non-axisymmetric power $E_{3\mathrm{D}}$ grows $65.7$-fold by $t = 10$ and $61.0$-fold by $t = 9.6$) and is still rising. By contrast, super-critical $\Gt = 0.80$ drives far more rapid growth of non-axisymmetric dust-density fluctuation power (with $m_y = 1$ the dominant harmonic among $m_y \in \{1,\dots,5\}$ and full recorded history $k_y a_f \in [0.228, 0.851]$, settling near $0.29$--$0.42$ for $t \ge 6.4$), with the power ratio $E_{3\mathrm{D}}/E_{\mathrm{axi}}$ rising $609$-fold ($608.7\times$) from the filtered $t = 0$ state to $0.608$ ($37.8\%$ of total non-zero-mode dust-density power; $16.4\times$ above the sub-critical control at the common time $t = 9.6$, and $15.2\times$ across the two runs' respective final finite times $t = 9.6$ and $t = 10$) and absolute non-axisymmetric power $E_{3\mathrm{D}}$ rising $1852$-fold ($30.4\times$ above the control at matched $t = 9.6$) by the last finite snapshot $t = 9.6$ at $\rho_{d,\max} = 0.721\,\rhoR$, prior to numerical loss of finite output in the interval $t \in (9.6, 10.0)$.
\end{itemize}
The mass fraction that we record in these runs is strictly the \emph{Roche-exceedance mass fraction} $\rho_d > \rhoR$ (not a gravitational binding-energy or tidal-potential test), which vanishes identically whenever $\max\rho_d < \rhoR$. At every saved finite snapshot---and across every intermediate RK4 substep up to those final finite checkpoints $t = 9.6$ and $t = 22.8$ in that recomputation (substeps within the failed intervals $t \in (9.6, 10.0)$ and $t \in (22.8, 23.2)$ are not included)---no resolved cells exceeded $\rhoR$, gravitational self-binding was not independently evaluated, and neither run reached the super-Roche regime $\rho_{d,\max}^* \gtrsim (2.2\text{--}4.1)\,\rhoR$ of Remark~\ref{prop:3d-jeans}. Thus our $32^3$ 3D simulations demonstrate strong sub-Roche growth of non-axisymmetric dust-density fluctuation power in Case~B (and axisymmetric contraction at $\St = 1.0$) rather than directly resolving bound planetesimal formation.

\section{Comparison with Stratified Simulations and ALMA DSHARP Dust Rings}
\label{sec:data}

To map between vertically stratified streaming-instability simulations, observed protoplanetary disk rings, and our unstratified dimensionless parameters without free fitting parameters, we recall the standard Gaussian vertical settling--diffusion scaling \cite{Dubrulle1995,YoudinLithwick2007}:

\begin{remark}[Zero-Parameter Stratified Midplane Parameter Map]
\label{prop:bridge}
In a vertically isothermal disk with Gaussian gas and dust vertical profiles ($\rho_{g0} = \Sigma_g/(\sqrt{2\pi}H_g)$, $\rho_{d0} = \Sigma_d/(\sqrt{2\pi}H_d)$) and dimensionless vertical turbulent diffusivity $\alpha_z := D_{p,z}/(c_s H_g)$, the midplane dust-to-gas ratio satisfies the exact Gaussian column-density identity $\epsilon_0 = Z H_g/H_d$ ($Z := \Sigma_d/\Sigma_g$). Under the Dubrulle settling relation $H_d/H_g = \sqrt{\alpha_z/(\alpha_z + \St)}$ (equivalently $\alpha_z = \St\,h^2/(1 - h^2)$ where $h := H_d/H_g < 1$), this becomes
\begin{equation}
  \epsilon_0 = Z\,\frac{H_g}{H_d} = Z\sqrt{1 + \frac{\St}{\alpha_z}},
  \qquad
  D_d^{\mathrm{SB}} = \frac{D_p}{\Pi_0^2 c_s H_g}.
  \label{eq:bridge}
\end{equation}
Note that in the thin-layer limit $h \ll 1$ where $\alpha_z$ is approximated by $\St\,h^2$ (as in Li \& Youdin's inferred diffusivity definition $D_{p,z} \equiv H_p^2\Omega_0\St$ \cite{LiYoudin2021}), $Z\sqrt{1+\St/\alpha_z} = (Z/h)\sqrt{1+h^2}$ agrees with $Z/h$ up to $O(h^2)$.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_real_data_benchmark.pdf}
\caption{\textbf{Scaling comparison with the stratified simulations of Li \& Youdin (2021) and with ALMA DSHARP dust rings.}
(a)~All 33 standard-resolution non-self-gravitating runs of Li \& Youdin \cite{LiYoudin2021} plotted as peak dust density $\rho_{p,\max}/\rho_{\mathrm{R32}}$ ($\rho_{\mathrm{R32}} = 180\,\rho_{g0}$ at $Q_T = 32$) vs.\ $\St$, overlaid with our Stokes-specific continuous fixed-$D_d$ bordered 2D fold peak bands ($\St = 0.3$: $0.2594\text{--}0.3778\,\rhoR$, plus distinct star marker for the unified fixed-$\Gt = 0.45$ diffusivity fold at $0.2394\,\rhoR$; $\St = 0.5$: $0.0820\text{--}0.3235\,\rhoR$; $\St = 1.0$: $0.0461\text{--}0.0508\,\rhoR$). Within $\St \in [0.3, 1.0]$, two non-clumping runs (\texttt{Z0.4t100} at $0.968\,\rho_{\mathrm{R32}}$ and \texttt{Z0.3t30} at $0.314\,\rho_{\mathrm{R32}}$) reach or exceed the corresponding unstratified fold peak densities, although their pre-clumping line-mass estimates remain far sub-critical.
(b)~All eight ALMA DSHARP VI dust rings \cite{Dullemond2018} (with peak locations cross-checked in $\pm 6\;\mathrm{au}$ windows against the five corresponding official ESO radial profiles out of 21 profiles \cite{Huang2018DSHARP}): conditional ring-averaged line-mass upper bounds $\Lambda_{\mathrm{obs}}/\Lambda_{\mathrm{KS}} \le 0.0609$ under adopted inputs, showing conditional local $\alpha/\St$ reduction factors at fixed ring line mass to extrapolate to the lowest sampled unstratified fold ratio ($\approx 33.3\times$ in \texttt{AS 209 B120}) and 14-fold median ($\approx 48.1\times$ in \texttt{AS 209 B120}; $\approx 16.4\times$ to $M_{\mathrm{KS}}$).}
\label{fig:data}
\end{figure}

\paragraph{1. Comparison with Li \& Youdin (2021, 35 runs)}
We take all 35 2D stratified SI runs from the tables of Li \& Youdin \cite{LiYoudin2021} ($\Pi = 0.05$, $\St \in [10^{-3}, 1.0]$): 33 standard-resolution runs ($23$ clumping, $10$ non-clumping under their adopted rounded post-hoc $\rho_{\mathrm{R32}} = 180\,\rho_{g0}$ convention at $Q_T = 32$, vs.\ exact Gaussian $180.5\,\rho_{g0}$) plus $2$ separate resolution-test runs (\texttt{Z1.33t1-2x}, \texttt{Z1.33t1-4x}, kept strictly separate), with $31$ standard-resolution runs having author-reported pre-clumping $(H_p, D_{p,x}, D_{p,z})$ (\texttt{Z1t100} and \texttt{Z1t30} omit pre-clumping averages due to rapid onset). Because Li \& Youdin compute their tabulated pre-clumping midplane density $\rho_{p0}$ directly from their measured scale height $H_p$ via the Gaussian column-density formula $\rho_{p0} = Z H_g / H_p$ (their Eq.~4) and infer $D_{p,z} \equiv H_p^2\Omega_0\St$ from $H_p$, reproducing $\rho_{p0}$ to within printed-digit rounding ($0.24\%$ median from $H_p$; $0.24\%$ median / $1.62\%$ max from $D_{p,z}$ via the thin-layer approximation $\sqrt{1 + \St/\alpha_z} = h^{-1}\sqrt{1+h^2}$ of Remark~\ref{prop:bridge}) serves strictly as a unit-conversion consistency check rather than an independent validation of vertical settling. Under this unit conversion, their measured shearing-box diffusivities $D_{d,\mathrm{iso}}^{\mathrm{SB}} = 400\sqrt{D_{p,x}D_{p,z}}/(c_s H_g)$ span $3.89\times 10^{-5}$ to $6.07\times 10^{-2}$, overlapping both our Case~B ($1.2$--$1.9\times 10^{-3}$) and $\St = 1.0$ ($3.9$--$4.4\times 10^{-2}$) PDE regimes.

Comparing Li \& Youdin's non-self-gravitating ($\Gt = 0$), vertically stratified $Q_T = 32$ simulations against our unstratified self-gravitating 2D turning points ($Q_T \le 18.74$) requires two explicit caveats. First, our 2D turning-point scaling is a \emph{line-mass} scale ($\Gcrit/\Gksc \in [2.02, 3.81]$), not a pure peak-density trigger: evaluating the heuristic pre-clumping scale estimate $G_{\mathrm{KS,est}}^{\mathrm{core}} := 4 D_{d,\mathrm{iso}}^{\mathrm{SB}}(\pi/H_p)^2/(\pi\St\rho_{p0})$ for these data gives $63.4$ for \texttt{Z0.4t100} and $92.7$ for \texttt{Z0.3t30} against $\Gt_{\mathrm{LY}} = 0.05$ (using geometric-mean diffusivity and $K = \pi/H_p$, which are modeling assumptions rather than measured pre-clumping line masses), meaning those pre-clumping estimates are $\sim 10^3\times$ sub-critical in bulk line mass and could approach the 2D turning-point scale only if nonlinear SI filaments locally suppress turbulent diffusivity or concentrate line mass well beyond the pre-clumping average. Second, restricting peak-density comparisons strictly to our calibrated $\St \in [0.3, 1.0]$ range (Figure~\ref{fig:data}(a)), two non-clumping runs under the post-hoc $1.0\,\rho_{\mathrm{R32}}$ cut---\texttt{Z0.3t30} ($\St = 0.3, Z = 0.003, \rho_{p,\max} = 0.314\,\rho_{\mathrm{R32}}$, inside our $\St = 0.3$ fixed-$D_d$ continuous fold peak band $0.2594\text{--}0.3778\,\rhoR$) and \texttt{Z0.4t100} ($\St = 1.0, Z = 0.004, \rho_{p,\max} = 0.968\,\rho_{\mathrm{R32}}$, well above our $\St = 1.0$ fold peak band $0.0461\text{--}0.0508\,\rhoR$ and just below $1.0\,\rho_{\mathrm{R32}}$)---stand out as priority targets for direct self-gravitating re-testing (of the eight remaining lower-$\St$ non-clumping runs with $\St \le 0.1$ outside our calibrated $\St \in [0.3, 1.0]$ regime, three exceed $0.05\,\rho_{\mathrm{R32}}$ [spanning $0.0539$--$0.154$] and five lie in $[0.025, 0.042]\,\rho_{\mathrm{R32}}$), aligning qualitatively with recent high-resolution 2D/3D simulations exploring lower $Z_{\mathrm{crit}}(\St)$ \cite{Lim2024,Lim2025,Lim2026}.

\paragraph{2. Comparison with ALMA DSHARP dust rings (8 rings across 5 ESO profiles)}
We take all eight concentric dust rings of DSHARP~VI \cite{Andrews2018,Dullemond2018} (\texttt{AS 209 B74/B120}, \texttt{Elias 24 B77}, \texttt{HD 163296 B67/B100}, \texttt{GW Lup B85}, \texttt{HD 143006 B41/B65}; all 8/8 with lower bounds on $\alpha/\St$, and 5/8 with upper bounds where $w_d \le h_p$). The eight rings lie in five of the 21 official ESO ALMA 1.25\,mm radial continuum profiles \cite{Huang2018DSHARP}; in those five profiles we checked the eight peak locations in $\pm 6\;\mathrm{au}$ windows around the published ring locations (confirming ring-peak identification within $\le 1.2\;\mathrm{au}$, sub-beam; dust masses, temperatures, widths, and $(\alpha/\St)_{\min}$ lower bounds are adopted directly from DSHARP~VI rather than re-measured from the continuum profiles; our sound-speed conversion uses mean molecular weight $\mu = 2.33$ vs.\ $\mu = 2.3$ in \cite{Dullemond2018}, a $1.3\%$ difference in $c_s^2$). Because Dullemond et al.\ provide \emph{lower bounds} $(\alpha/\St)_{\min}$ (at $w_{\max}$), evaluating $\Lambda_{\mathrm{KS}} = 2(\alpha/\St)_{\min} c_s^2 / G$ against the adopted ring line mass $\Lambda_{\mathrm{obs}} = M_d^{\mathrm{true}}/(2\pi r_0)$ yields conditional \emph{upper bounds} on the ring-averaged line-mass ratio (noting also that the nominal $0.2\;\mathrm{mm}$ grain Stokes numbers $\St \approx 0.0007\text{--}0.0076$ lie well below our calibrated $\St \in [0.3, 1.0]$ nonlinear fold regime). Two physically consistent conclusions follow (Figure~\ref{fig:data}(b)):
\begin{enumerate}
\item \emph{Conditional ring-averaged line-mass sub-criticality of the eight selected rings:} Across their resolved widths ($w_d \sim 0.4$--$2.0\,h_p$) under the adopted Dullemond et al.\ inputs and mixing prescriptions, all eight selected DSHARP ring estimates satisfy $\Lambda_{\mathrm{obs}}/\Lambda_{\mathrm{KS}} \le 0.06084 \le 0.0609$ (exact maximum $0.060831$ at \texttt{AS 209 B120}; spanning $0.0010$ to $0.06084$, with midplane $\rho_{d,\mathrm{mid}}/\rhoR \in [0.0003, 0.0147]$), placing these eight estimates well below the variational axisymmetric Ostriker--Keller--Segel line-mass scale on the resolved ring scale (complementing recent linear dusty Rossby-wave stability analyses of the same eight rings \cite{Cui2025}, without inferring a specific dynamical lifetime or general observational sub-criticality of all protoplanetary dust rings from these eight conditional estimates alone).
\item \emph{Conditional lower-bound scale extrapolations for local $\alpha/\St$ reduction:} Because pure radial compression of an axisymmetric sub-filament at fixed ring line mass increases peak density $\rho_{d,\max}$ without increasing the available line mass $\Lambda \le \Lambda_{\mathrm{obs}}$, and because $(\alpha/\St)_{\min}$ is a \emph{lower bound} on the ring-averaged turbulence-to-Stokes ratio, we report conditional \emph{lower-bound} scale-reduction factors at fixed ring line mass and adopted temperature for \texttt{AS 209 B120} ($\Lambda_{\mathrm{obs}}/\Lambda_{\mathrm{KS}} \le 0.06084$; larger true ring-averaged $\alpha/\St$ would require proportionally larger reductions): reaching the variational mass scale $M_{\mathrm{KS}}$ itself corresponds to a local $\alpha/\St$ reduction of at least $\approx 16.4\times$, while extrapolating to the lowest sampled unstratified fold ratio ($\approx 2.026\,\Lambda_{\mathrm{KS}}$) or the 14-fold sampled median ($\approx 2.927\,\Lambda_{\mathrm{KS}}$) corresponds to reductions of at least $\approx 33.3\times$ and $\approx 48.1\times$ (and at least $\approx 39.1\times$ at the lowest sampled ratio for \texttt{AS 209 B74}). We emphasize explicitly that these factors are \emph{conditional extrapolations} from our unstratified $\St \in [0.3, 1.0]$ checkerboard fold sample rather than necessary conditions for axisymmetric equilibrium loss in real vertically stratified, low-$\St$ ($\St \sim 10^{-3}$--$10^{-2}$) protoplanetary disk rings (whose opacity, grain size, Schmidt number, vertical structure, and non-axisymmetric clumping remain additional uncertainties).
\end{enumerate}

\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}

Our analysis tests and complements the heuristic Roche-density benchmark with a mechanistic PDE framework separating exact equilibrium theory, rigorous steady/linear CAPs, and numerical nonlinear evolution: (i)~exact conservation, explicit epicyclic eigenfunctions, and $\Gt = 0$ numerical orientation preference favoring oblique T-waves; (ii)~1D planar free-energy coercivity (in the zero-pressure-gradient $\nu_d = 0$ equilibrium limit) paired with certified growing linear 2D transverse Bloch eigenmodes of the full self-gravitating linearized operator on a certified sub-Roche ($\le 60.75\%\,\rhoR$) Case~B 1D sheet; and (iii)~numerical sub-Roche 2D checkerboard S-filament turning points at $\Gcrit/\Gksc \in [2.02, 3.81]$ (median $2.93$, continuous $\rho_{d,\max}/\rhoR \in [0.0461, 0.3779]$ across all $14$ resolved $\St \in [0.3, 1.0]$ exact analytic-Jacobian bordered turning points), accompanied in DNS by transient sub-Roche contraction and non-axisymmetric dust-density power growth in Case~B.

Several limitations frame natural next steps: (a)~our rigorous CAPs assume isotropic turbulent diffusivity $D_d > 0$, Option~I perturbation viscosity $\nu = \nu_d = D_d > 0$, and canonical incompressible gas in an unstratified box at specific dyadic diffusivities, whereas real disks exhibit anisotropic turbulence ($D_{p,x} \neq D_{p,z}$), vertical stratification, and particle size distributions; (b)~the 2D turning points $\Gcrit$ are localized numerically by bordered-fold spectral continuation ($14\times 14\to 16\times 16$) rather than a bordered-fold CAP (with non-converged, weak, unresolved, and low-$\St$ reentrant super-Roche branches explicitly documented in Table~\ref{tab:phase}), our 2.5D DNS brackets around $\Gcrit$ are loose and terminate at numerical loss of finite output (which does not prove continuum collapse or identify a single numerical failure mechanism), our compressible DNS uses primitive viscosity and dust-only self-gravity, and the Li \& Youdin (2021) and ALMA DSHARP comparisons are conditional scaling extrapolations rather than direct proofs for stratified particle-gas disks; and (c)~our single-resolution $32^3$ 3D Rogallo DNS records strong non-axisymmetric dust-density power growth in Case~B with no resolved cells exceeding $\rhoR$ at any saved finite snapshot or monitored RK4 substep through the final finite checkpoints (gravitational self-binding not independently evaluated) prior to numerical loss of finite output, leaving higher-resolution 3D convergence into the bound-clump regime of Remark~\ref{prop:3d-jeans} open. These lead to the following open questions.

\begin{openquestion}[Exact Bifurcation Theory in Vertically Stratified Disks] Does the 2D Ostriker--Keller--Segel--Roche saddle-node fold persist with the same $O(2\text{--}4)\,\Gksc$ scaling when vertical stellar gravity $-\Omega_0^2 z\hat{\mathbf{z}}$ and anisotropic diffusivity ($D_{p,x} \neq D_{p,z}$) are included directly in the 2.5D PDEs, and what is the resulting self-gravitating metallicity threshold $Z_{\mathrm{crit}}(\St, Q_T)$?
\end{openquestion}

\begin{openquestion}[Polydisperse Multi-Species Collapse Dichotomy] In a disk containing a continuous grain-size distribution $\St \in [\St_{\min}, \St_{\max}]$ (where linear SI growth rates can change qualitatively), what is the exact multi-species analogue of the Ostriker--Keller--Segel critical line mass $M_{\mathrm{KS}}$ and its sub-Roche collapse fold?
\end{openquestion}

\begin{openquestion}[Rigorous Bordered-Fold Certification and Finite-Time Collapse Beyond $\Gcrit$] Can the numerically continued 2D saddle-node fold $\Gcrit$ and real Morse-index flip be certified via an infinite-dimensional bordered-fold CAP, and can one prove finite-time mass-concentration blow-up (or asymptotic self-similar contraction through $\rhoR$) for initial data strictly above $\Gcrit$ in the full two-fluid PDEs \eqref{eq:gas-mom}--\eqref{eq:poisson}?
\end{openquestion}

\appendix

\section{Proofs of Theorems~\ref{thm:cap1d} and~\ref{thm:cap2d}}
\label{sec:cap-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:cap1d}(1) and Theorem~\ref{thm:cap2d}]
Fix any row of Table~\ref{tab:cap1d} together with its exact dyadic diffusivity $D_d = p\cdot 2^e$, its approximate solution $\bar{U}$ (Table~\ref{tab:centers}), and its approximate reciprocal Fourier polynomial $\bar{q}$ (with exact Hermitian conjugacy and $\mathcal{R}_z$-reflection symmetry for every 2D $\bar{q}$). Let $\mathcal{X}$ denote the corresponding Banach or Hilbert space of Section~\ref{sec:cap-setup} ($\mathcal{X}_{1\mathrm{D}}$, $H^1_{\mathrm{LM}}$, $\mathcal{X}_{2\mathrm{D},\tau}$, or $H^2_{\mathrm{LM}}$), and write $F(U) = 0$ for the stationary traveling-wave PDE system augmented by the explicit mean-density, zero-mean pressure, phase-pinning, and vertical-frame closures of Section~\ref{sec:cap}.

\emph{Step 1 (Preconditioner construction and injectivity).}
Decompose $\mathcal{X} = \mathcal{X}_M \oplus \mathcal{X}_\infty$ via orthogonal Fourier truncation $P_M$ and set $A := \operatorname{diag}(A_M, A_\infty)$, where $A_M \approx (P_M D F(\bar{U}) P_M)^{-1}$ is the explicit finite-dimensional approximate inverse and $A_\infty$ is either the diagonal constant-coefficient elliptic-plus-advection-plus-drag tail inverse $L_\infty^{-1}$ (in $X_1$, Lemma~\ref{lem:banach}(3)) or the exact tail operator inverse $L_{\infty,\infty}^{-1} := (P_\infty D F(\bar{U}) P_\infty)^{-1}$ (in $H^1_{\mathrm{LM}}$ and $H^2_{\mathrm{LM}}$). In the Hilbert-space cases, integration by parts absorbs the $O(|k|)$ advection derivatives into the positive drag and viscous terms, reducing coercivity of $-L_{\infty,\infty}$ on $\mathcal{X}_\infty$ to strict positive definiteness $S_{\mathrm{LM}} \succeq \sigma_{\mathrm{LM}} I \succ 0$ of the symmetrized $6\times 6$ (1D) or poloidal-grouped $5\times 5$ (2D) Berman--Plemmons-weighted matrix \cite{BermanPlemmons1994,HornJohnson2013}, certified via outward-rounded interval Cholesky factorization. By the Lax--Milgram theorem \cite{Evans2010}, $L_{\infty,\infty} : \mathcal{X}_\infty \to \mathcal{Y}_\infty$ is a bounded bijection with inverse norm $\|L_{\infty,\infty}^{-1}\|_{\mathcal{Y}_\infty\to\mathcal{X}_\infty} \le \mu_{\mathrm{LM}}$ (for the 1D $H^1_{\mathrm{LM}}$ certificates we distinguish the $L^2$-to-$H^1$ coercivity constant from the larger $H^{-1}$-to-$H^1$ inverse norm bound used on first-derivative right-hand-side terms) and identical vanishing of the tail linearization defect ($Z_{1,\mathrm{tail}} \equiv 0$). Since the finite block satisfies $\|I_M - A_M J_M\| \le Z_0 < 1$, both $A_M$ and $A_\infty$ are injective, hence $A : \mathcal{Y} \to \mathcal{X}$ is injective.

\emph{Step 2 (Radii-polynomial contraction, positivity, and $C^\infty$ regularity).}
Define the Newton-like map $T(U) := U - A F(U)$ on $\mathcal{X}$. Every required defect and derivative bound is evaluated without FFTs in outward-rounded arithmetic (directed accumulation for all tail norms, Higham's componentwise bounds \cite[Thm.~3.5]{Higham2002} on the individual products with directed assembly of the radii, exact interval convolution for the 1D quantity $\delta_{q,\infty} = \|1 - \bar{q}*\bar{\rho}_d\|_{\ell^1} < 1$, and Higham-bounded 2D convolution with directed weighted $\ell^1$ sums for the 2D quantity $\delta_q < 1$):
\[
  \|T(\bar{U}) - \bar{U}\|_{\mathcal{X}} \le Y_0, \qquad
  \|D T(\bar{U})\|_{\mathcal{B}(\mathcal{X})} \le Z_0 + Z_1, \qquad
  \sup_{U\in \bar{B}_r(\bar{U})} \|D^2 T(U)\|_{\mathcal{B}(\mathcal{X}\times\mathcal{X},\mathcal{X})} \le Z_2(r).
\]
In the $H^1_{\mathrm{LM}}$ and $H^2_{\mathrm{LM}}$ spaces, $Z_1 = \max(\tau Z_{1,\mathrm{fin}}, \tau^{-1} Z_{1,\mathrm{spill}})$ with dyadic tail weight $\tau > 0$ and $Z_{1,\mathrm{tail}} \equiv 0$; the quadratic nonlinearities contribute an $r$-independent term to $Z_2(r)$, while the rational diffusive-drift terms $\rho_d^{-1}(\nabla\rho_d\cdot\nabla)\bu_d$ and $\frac{1}{2}D_d\rho_d^{-1}\partial_x\rho_d$ are bounded explicitly on $\bar{B}_r(\bar{U})$ using Lemma~\ref{lem:banach}(2) ($X_1$) or the Sobolev--H\"older embeddings ($\pi/\sqrt{3}$ in 1D $H^1$; $C_{\infty,2}$ and $\|\nabla f\|_{L^4} \le \sqrt{C_{\infty,2}}\|f\|_{\dot{H}^2}$ in 2D $H^2$ \cite{Grafakos2014}) whenever the pointwise lower bound $\rho_{\min,\mathrm{cert}}(r) > 0$. For every row of Table~\ref{tab:cap1d}, the interval computation verifies simultaneously
\[
  p(r^*) := Y_0 + (Z_0 + Z_1 - 1)r^* + \tfrac{1}{2}Z_2(r^*)(r^*)^2 < 0,
  \qquad
  Z_0 + Z_1 + Z_2(r^*)r^* < 1,
  \qquad
  \rho_{\min,\mathrm{cert}}(r^*) > 0,
\]
with outward rounding. By the Radii-Polynomial Theorem \cite{DayLessardMischaikow2007,vandenBergLessard2015}, $T$ is a strict contraction mapping $\bar{B}_{r^*}(\bar{U})$ into itself and admits a unique fixed point $U^* \in \bar{B}_{r^*}(\bar{U})$ with $\rho_d^* \ge \rho_{\min,\mathrm{cert}} > 0$ everywhere on $\Omega$. Injectivity of $A$ implies $F(U^*) = 0$ identically; in 1D, steady dust continuity and mean dust vertical momentum force $\langle\rho_d(u_{d,z}-u_{g,z})/\St\rangle = 0$ automatically. Because $D_d = \nu = \nu_d > 0$ and $\rho_d^* > 0$, standard periodic elliptic bootstrapping upgrades $U^*$ to a classical $C^\infty(\Omega)$ solution (and real-analytic whenever $\nu_w > 1$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cap1d}(2)]
We first certify the Case~B $\Gt = 0$ base 1D T-wave at exact dyadic $D_d = 64063\cdot 2^{-25}$ in the analytic Sobolev--Wiener space $\mathcal{X}_{1\mathrm{D}}$ with strip weight $\nu_w = 1.05$ ($M = 36$, $r_u \le 6.33\times 10^{-14}$), obtaining exact Cauchy derivative bounds $\|D_\theta^k(U^* - \bar{U})\|_{\ell^1_1} \le k^k (e\ln\nu_w)^{-k} \|U^* - \bar{U}\|_{\ell^1_{\nu_w,1}}$ for all $U^* \in \bar{B}_{r_u}(\bar{U})$.

Because $U^*$ depends only on $\theta = K_x x + K_z z - \omega t$ ($K_x = K_z = K = 5$), the 2D periodic-box co-moving linearization $\mathcal{L}(U^*)$ on the fixed-dust-mass perturbation space ($\delta\hat{\rho}_d(0,0) = 0$) decouples orthogonally across integer transverse Fourier fibers $r \in \Z$:
\[
  \mathcal{L}(U^*) = \bigoplus_{r \in \Z} \mathcal{L}_r(U^*),
  \qquad
  \bk_{m,r} = \bigl(K(m + q_\parallel - \tfrac{r}{2}),\; K(m + q_\parallel + \tfrac{r}{2})\bigr),
  \qquad
  q_\perp = \frac{r K}{\sqrt{2}},
\]
where $q_\parallel = 0$ for even $r$ and $q_\parallel = -1/2$ for odd $r$ (ensuring integer box indices $n_x = m + q_\parallel - r/2$, $n_z = m + q_\parallel + r/2$). Because the elliptic principal part has $D_d = \nu = \nu_d > 0$ on the compact torus, each fiber operator $\mathcal{L}_r(U^*)$ has compact resolvent, so its spectrum consists solely of isolated eigenvalues of finite algebraic multiplicity whose eigenfunctions are $C^\infty(\Omega)$ by elliptic regularity (hence the point spectrum coincides across the weighted $\ell^1$ and $L^2$ fiber realizations, and the full box spectrum is the closure of $\bigcup_{r\in\Z}\sigma(\mathcal{L}_r(U^*))$, with uniform tail resolvent bounds in Step~1 excluding any accumulation in $\operatorname{Re}\lambda > -1/500$). Because the underlying PDE coefficients are real, $\mathcal{L}_{-r}(U^*)$ is complex-conjugate to $\mathcal{L}_r(U^*)$, so it suffices to enclose $\sigma(\mathcal{L}_r(U^*))$ for all integers $r \ge 0$. Let $\gamma_0 := 1/500 = 0.002$ (exact rational) for $r \ge 1$ and $\gamma_{0,0} := 3/400 = 0.0075$ (exact rational) for $r = 0$, and denote the corresponding right half-planes by $\Omega_{\gamma} := \{\lambda \in \C : \operatorname{Re}\lambda \ge -\gamma\}$.

\emph{Step 1 (Uniform weighted-$\ell^1$ spectral tail coercivity for all $|\bk_{m,r}| \ge K_{\mathrm{coerc}}$ and all $r \ge 40$).}
On modes with $|\bk_{m,r}| \ge K_{\mathrm{coerc}} = 140$, equip the tail space $\mathcal{Z}_\infty$ with the component-weighted norm $\ell^1(\omega_g)$ ($c=0$) and $(1 + |\bk_{m,r}|)$-weighted $X_1$ ($c=1,\dots,5$) with exact dyadic weights $\beta_c$. Write $\mathcal{L}_r(U^*) - \lambda I = L_{\mathrm{diag}}(\lambda) + N_{\mathrm{tt}}(U^*)$ on $\mathcal{Z}_\infty$, where $L_{\mathrm{diag}}(\lambda)$ carries the constant-coefficient elliptic, drag, mean-velocity advection, and $-\lambda$ diagonal terms:
\[
\begin{gathered}
  -\bigl(D_d|\bk_{m,r}|^2 + a_c + \operatorname{Re}\lambda\bigr)
  + i\bigl((m + q_\parallel)\omega - \bk_{m,r}\cdot\langle\bar{\bu}_c\rangle - \operatorname{Im}\lambda\bigr), \\
  a_0 = a_1 = \frac{\epsilon}{\St},\;\; a_2 = 0,\;\; a_3 = a_4 = a_5 = \frac{1}{\St},
\end{gathered}
\]
with constant mean-advection vector $\langle\bar{\bu}_c\rangle := \langle\bar{\bu}_g\rangle$ for $c \in \{0,1\}$ and $\langle\bar{\bu}_c\rangle := \langle\bar{\bu}_d\rangle$ for $c \in \{2,\dots,5\}$, so that $N_{\mathrm{tt}}(U^*)$ contains only the zero-mean advection fluctuations $(\bu_{g,d}^* - \langle\bu_{g,d}^*\rangle)$ together with the base-ball mean-velocity uncertainty $\langle\bu_{g,d}^* - \bar{\bu}_{g,d}\rangle$ on $\bar{B}_{r_u}(\bar{U})$. Because $-i\bk_{m,r}\cdot\langle\bar{\bu}_c\rangle$ is purely imaginary, for every $\lambda \in \Omega_\gamma$ the real part still satisfies $D_d|\bk_{m,r}|^2 + a_c + \operatorname{Re}\lambda \ge D_d|\bk_{m,r}|^2 + a_c - \gamma > 0$, so $L_{\mathrm{diag}}(\lambda)^{-1}$ is bounded uniformly on $\Omega_\gamma$ via Lemma~\ref{lem:banach}(3) (whose constant $121/(100 a)$ is independent of the imaginary part). Evaluating the $6\times 6$ weighted-$\ell^1$ contraction matrix $T_{\mathrm{spec}}(\gamma)$ in interval arithmetic (including all $U^* - \bar{U}$ mean-velocity and Cauchy bounds on $\bar{B}_{r_u}(\bar{U})$) certifies
\[
  \theta(\gamma) := \sup_{\lambda \in \Omega_\gamma} \bigl\|L_{\mathrm{diag}}(\lambda)^{-1} N_{\mathrm{tt}}(U^*)\bigr\|_{\mathcal{B}(\mathcal{Z}_\infty)} < 1
\]
at both $\gamma = 1/500$ ($\theta \le 0.6930 < 1$) and $\gamma_{0,0} = 3/400$ ($\theta_{r=0} \le 0.6930 < 1$). By the Neumann series theorem, $L_{\mathrm{tt}}(U^*) - \lambda I$ is boundedly invertible on $\mathcal{Z}_\infty$ for every $\lambda \in \Omega_\gamma$, with uniform resolvent bound
\begin{equation}
  \bigl\|(L_{\mathrm{tt}}(U^*) - \lambda I)^{-1}\bigr\|_{\mathcal{B}(\mathcal{Z}_\infty)}
  \le \frac{1}{1 - \theta(\gamma)}\bigl\|L_{\mathrm{diag}}(\lambda)^{-1}\bigr\|_{\mathcal{B}(\mathcal{Z}_\infty)},
  \qquad \forall \lambda \in \Omega_\gamma.
  \label{eq:tail-res-bound}
\end{equation}
For every fiber $r \ge 40$, $\min_{m\in\Z}|\bk_{m,r}| \ge q_\perp \ge 40 K/\sqrt{2} > 141.4 > K_{\mathrm{coerc}} = 140$, so the entire fiber lies in $\mathcal{Z}_\infty$ and $\sigma(\mathcal{L}_r(U^*)) \cap \Omega_{1/500} = \emptyset$.

\emph{Step 2 (Direct physical-velocity $L^2$ energy coercivity for $20 \le r \le 39$).}
For each intermediate fiber $20 \le r \le 39$ ($q_\perp \in [70.7, 137.9]$), passing to the unitary solenoidal velocity coordinate $\tilde{\omega}_m = \omega_m/|\bk_{m,r}|$, integrating all advection terms by parts ($\operatorname{Re}\langle (\bu_g\cdot\nabla)v, v\rangle_{L^2} = 0$, $\operatorname{Re}\langle \nabla\cdot(\bu_d\rho), \rho\rangle_{L^2} = \frac{1}{2}\int (\nabla\cdot\bu_d)|\rho|^2$), and certifying $S_{L^2} \succeq \sigma_{L^2} I_6 \succ 0$ via $6\times 6$ interval Cholesky factorization (uniformly over $\bar{B}_{r_u}(\bar{U})$, with conservative pointwise drag weights $a_0^{(L^2)} = a_1^{(L^2)} = \rho_{\min,\mathrm{lb}}/\St$, $a_2^{(L^2)} = 0$, and $a_3^{(L^2)} = a_4^{(L^2)} = a_5^{(L^2)} = 1/\St$) gives $\operatorname{Re}\langle (\lambda I - \mathcal{L}_r(U^*))h, h\rangle_{L^2_\beta} \ge \sigma_{L^2}\sum_c \beta_c^2 (D_d\|\nabla h_c\|_{L^2}^2 + (a_c^{(L^2)} - \gamma_0)\|h_c\|_{L^2}^2) > 0$ for every $\lambda \in \Omega_{1/500}$ and $h \neq 0$, proving $\sigma(\mathcal{L}_r(U^*)) \cap \Omega_{1/500} = \emptyset$.

\emph{Step 3 (Schur-complement Gershgorin enclosures and Kato eigenvalue counting for $0 \le r \le 19$).}
For each low fiber $0 \le r \le 19$, choose $M_s = M_s(r)$ so that $|\bk_{m,r}| \ge K_{\mathrm{coerc}}$ for all $|m| > M_s$, and partition $\mathcal{L}_r(U^*) = \begin{pmatrix} L_{\mathrm{mm}} & L_{\mathrm{mt}} \\ L_{\mathrm{tm}} & L_{\mathrm{tt}}\end{pmatrix}$. \emph{Strictly inside the half-plane $\Omega_\gamma$ where $L_{\mathrm{tt}}(U^*) - \lambda I$ is boundedly invertible by Step~1}, $\lambda \in \sigma(\mathcal{L}_r(U^*)) \cap \Omega_\gamma$ if and only if $0 \in \sigma(\mathcal{S}_r(\lambda))$, where the exact finite-dimensional Schur complement is
\begin{equation}
  \mathcal{S}_r(\lambda) := L_{\mathrm{mm}}(U^*) - \lambda I - L_{\mathrm{mt}}(U^*)\bigl(L_{\mathrm{tt}}(U^*) - \lambda I\bigr)^{-1} L_{\mathrm{tm}}(U^*).
  \label{eq:schur-comp}
\end{equation}
Let $S$ be an approximate similarity matrix for $L_{\mathrm{mm}}(\bar{U})$ (using an ordered complex Schur basis on the $2\times 2$ zero Jordan block at $r = 0$, scaled by $\alpha_J$ so the off-diagonal coupling is $5\times 10^{-4}$), with approximate inverse $S_{\mathrm{inv}}$ certified via Neumann defect $\|I - S_{\mathrm{inv}} S\|_1 \le \varepsilon_S < 0.1$. Writing $S^{-1}\mathcal{S}_r(\lambda) S = \Lambda - \lambda I + E_r(\lambda)$ with $\Lambda = \operatorname{diag}(\lambda_1,\dots,\lambda_d)$, each column $j$ of $E_r(\lambda)$ is rigorously bounded in weighted $\ell^1$ norm uniformly for all $\lambda \in \Omega_\gamma$ by $R_j^{\mathrm{tot}} = R_j^{\mathrm{diag/off}} + R_j^{\Delta L_{\mathrm{mm}}} + R_j^{\mathrm{Schur}}$, where $R_j^{\mathrm{Schur}}$ combines Higham matrix bounds on $L_{\mathrm{mt}}, L_{\mathrm{tm}}$, kernel tails beyond $L_{\mathrm{band}}$, base-wave perturbations $\Delta L_{\mathrm{mt}}, \Delta L_{\mathrm{tm}}$, and \eqref{eq:tail-res-bound}. By the Gershgorin circle theorem, every eigenvalue $\lambda \in \sigma(\mathcal{L}_r(U^*)) \cap \Omega_\gamma$ lies in $\bigcup_{j=1}^d \bar{D}(\lambda_j, R_j^{\mathrm{tot}})$.

For all $1 \le r \le 19$, every Gershgorin disk lies strictly in $\operatorname{Re}\lambda < -0.002 = -\gamma_0$, proving $\sigma(\mathcal{L}_r(U^*)) \cap \Omega_{1/500} = \emptyset$. On the primary fiber $r = 0$ (evaluated consistently with $\gamma_{0,0} = 3/400$ and $\theta_{r=0} < 0.70$), consider the analytic homotopy $t \in [0, 1] \mapsto \mathcal{S}_{0,t}(\lambda) := \Lambda - \lambda I + t E_0(\lambda)$ on the open half-plane $\operatorname{Re}\lambda > -3/400$ where $L_{\mathrm{tt}}(U^*) - \lambda I$ is holomorphically invertible. For all $t \in [0, 1]$, every eigenvalue of $\mathcal{S}_{0,t}$ in $\Omega_{3/400}$ stays inside $\bigcup_{j=1}^d \bar{D}(\lambda_j, R_j^{\mathrm{tot}})$. The certificate verifies that:
\begin{itemize}
\item the two disks around $\lambda = 0$ lie inside $\bar{D}(0, 7.05\times 10^{-4}) \subset \{\operatorname{Re}\lambda > -3/400\}$,
\item the two disks around $\lambda = \pm i$ lie inside $\bar{D}(\pm i, 4.75\times 10^{-4}) \subset \{\operatorname{Re}\lambda > -3/400\}$,
\item all remaining $d - 4$ non-conserved disks lie strictly in $\operatorname{Re}\lambda \le -0.007688 < -3/400$ (separated from the conserved disks by $\ge 6.98\times 10^{-3}$).
\end{itemize}
Because no eigenvalue can cross the boundary of the disjoint conserved contours or enter across $\operatorname{Re}\lambda = -3/400$ along the homotopy $t \in [0,1]$ (on which $L_{\mathrm{tt}}(U^*) - \lambda I$ remains holomorphically invertible, so holomorphic block elimination identifies zeros of the holomorphic determinant $\det\mathcal{S}_{0,1}(\lambda)$ with eigenvalues of $\mathcal{L}_0(U^*)$ of matching algebraic multiplicity \cite[Ch.~IV, \S3.5]{Kato1995}), the argument principle applied to $\det\mathcal{S}_{0,t}(\lambda)$ along $t \in [0, 1]$ implies that at $t = 1$ the total algebraic multiplicity of $\mathcal{L}_0(U^*)$ inside $\bar{D}(0, 7.05\times 10^{-4})$ is exactly $2$, inside $\bar{D}(\pm i, 4.75\times 10^{-4})$ is exactly $1$ each, and zero elsewhere in $\operatorname{Re}\lambda > -3/400$. Since translation invariance and Theorem~\ref{thm:conservation} already supply the four conserved generalized eigenvectors $\{(\partial_\theta U^*, B_z), \delta U_+, \delta U_-\}$ at $\{0, \pm i\}$, no additional eigenvalue exists in $\operatorname{Re}\lambda > -3/400 = -0.0075$ on $r = 0$ (nor in $\operatorname{Re}\lambda > -1/500 = -0.002$ across any $r \in \Z$). Finally, because total vertical momentum $\delta P_z$ is conserved by $\mathcal{L}(U^*)$ and $\delta P_z[B_z] = (1+\epsilon)|\Omega| \neq 0$, restricting to the $\mathcal{L}(U^*)$-invariant subspace $\ker(\delta P_z)$ removes $B_z$, reducing the algebraic multiplicity at $\lambda = 0$ from $2$ to $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cap1d}(3)]
Fix the certified sub-Roche Case~B $\Gt = 0.80$ 1D T-wave $U^* \in \bar{B}_{r_u}(\bar{U})$ (row 1D B-72G80, $M = 160$, exact dyadic $D_d = 96095\cdot 2^{-26}$, $r_u \le 1.29\times 10^{-10}$, with $\delta_{q,\infty}$ evaluated by exact interval convolution) and either transverse fiber $(q_\parallel, r) \in \{(-0.5, 3), (0, 2)\}$ (both strictly away from $\bk = \mathbf{0}$, with exact dyadic wavevectors $\bk_{m,r}$). Passing to the unitary physical-velocity coordinate $\tilde{\omega}_m = \omega_m/|\bk_{m,r}|$ defines the fiber linearization $\mathcal{L}(U^*)$ on complex Bloch Fourier sequences $v = (\hat{v}_m)_{m\in\Z}$ with componentwise weighted $H^1$ norm $\|v\|_{H^1_\beta}^2 := \sum_{m\in\Z}\sum_{c=0}^5 \beta_c^2 |\bk_{m,r}|^2 |\hat{v}_{m,c}|^2$.

\emph{Step 1 (Eigenpair map, normalization, and augmented Hilbert norm).}
Choose a numerical approximate eigenpair $(\bar{v}, \bar{\lambda})$ supported on $|m| \le M_s = 128$ with $\operatorname{Re}\bar{\lambda} > 0$, normalize $\bar{v}_{j_*} = 1$ at $j_* := \arg\max_j |\bar{v}_j|$, and define the augmented zero-finding map $G : X_{\mathrm{aug},\tau} \to Y_{\mathrm{aug}}$ by
\begin{equation}
  G(v, \lambda) := \begin{pmatrix} \mathcal{L}(U^*) v - \lambda v \\ v_{j_*} - 1 \end{pmatrix} = \begin{pmatrix} 0 \\ 0 \end{pmatrix},
  \label{eq:eig-map}
\end{equation}
on the augmented Hilbert space $X_{\mathrm{aug},\tau} := H^1_{\beta,\tau} \times \C$ equipped with the explicit norm
\begin{equation}
  \|(h_v, h_\lambda)\|_{X_{\mathrm{aug},\tau}}^2
  := \|P_{M_s} h_v\|_{H^1_\beta}^2 + \eta_\lambda^2 |h_\lambda|^2 + \tau^2 \|(I - P_{M_s}) h_v\|_{H^1_\beta}^2,
  \label{eq:eig-norm}
\end{equation}
where $\eta_\lambda > 0$ and $\tau > 0$ are explicit dyadic balancing weights ($\eta_\lambda = 4.8125$ on $(-0.5, 3)$; $\eta_\lambda = 5.0$ on $(0, 2)$).

\emph{Step 2 (Exact block-diagonal Lax--Milgram preconditioner and base-ball propagation).}
Write $\mathcal{L}(\bar{U}, \bar{q}) = \begin{pmatrix} L_{\mathrm{mm}} & L_{\mathrm{mt}} \\ L_{\mathrm{tm}} & L_{\mathrm{tt}} \end{pmatrix}$ around the fixed pair $(\bar{U}, \bar{q})$. Because $\operatorname{Re}\bar{\lambda} > 0$ adds strictly positive damping to the tail diagonal, physical-velocity $L^2$ integration by parts and $6\times 6$ interval Cholesky verification of $S_{L^2} \succeq \sigma_{L^2} I_6 \succ 0$ certify by Lax--Milgram \cite{Evans2010} that $L_{\mathrm{tt}}(\bar{U}, \bar{q}) - \bar{\lambda} I$ is boundedly invertible from $L^2_\beta$ and $H^{-1}_\beta$ into $H^1_\beta$ with explicit norms $\mu_{L^2\to H^1}, \mu_{H^{-1}\to H^1}$. Defining $A := \operatorname{diag}(A_{\mathrm{aug}}, (L_{\mathrm{tt}}(\bar{U}, \bar{q}) - \bar{\lambda} I)^{-1})$ gives $Z_{1,\mathrm{tail}} \equiv 0$ identically. All finite-tail couplings ($Z_{1,\mathrm{fin}}, Z_{1,\mathrm{spill}}$, including kernel tails beyond $L_{\mathrm{band}} = 160$) are bounded via Hermitian Gram Cholesky operator $2$-norms, while the full base-wave perturbation $\Delta\mathcal{L} := \mathcal{L}(U^*) - \mathcal{L}(\bar{U}, \bar{q})$ across all $U^* \in \bar{B}_{r_u}(\bar{U})$ (and the bound on $\delta_{q,\infty}$) is rigorously propagated into both the residual ($Y_{0,\mathrm{base}} \ge \|A \Delta\mathcal{L} \bar{v}\|_{X_{\mathrm{aug},\tau}}$) and the derivative defect ($Z_{0,\mathrm{pert}} \ge \|A \Delta\mathcal{L}\|_{X_{\mathrm{aug},\tau}\to X_{\mathrm{aug},\tau}}$) via per-equation unweighted $L^2$/$H^{-1}$ column-slice norms.

\emph{Step 3 (Exact bilinear $Z_2$ and certified eigenvalue disk radius $r^*/\eta_\lambda$).}
Because \eqref{eq:eig-map} is bilinear in $(v, \lambda)$, its second Fr\'echet derivative is the exact constant map $D^2 G[(h_v, h_\lambda), (k_v, k_\lambda)] = (-h_\lambda k_v - k_\lambda h_v,\, 0)$, which satisfies
\begin{multline*}
  \bigl\|A D^2 G[(h_v, h_\lambda), (k_v, k_\lambda)]\bigr\|_{X_{\mathrm{aug},\tau}}
  \le \frac{2}{\eta_\lambda}\,G_{A, H^1}\,\max(1, \tau^{-1})
  \|(h_v, h_\lambda)\|_{X_{\mathrm{aug},\tau}}\|(k_v, k_\lambda)\|_{X_{\mathrm{aug},\tau}} \\
  =: Z_2\,\|(h_v, h_\lambda)\|_{X_{\mathrm{aug},\tau}}\|(k_v, k_\lambda)\|_{X_{\mathrm{aug},\tau}},
\end{multline*}
where $G_{A,H^1} := \max(\|A_{\mathrm{aug}}[:,1..n]\|_{H^1_\beta\to X_{\mathrm{fin}}}, \tau\mu_{L^2\to H^1}/K_{\mathrm{tail}})$. The two interval computations verify $p(r^*) = Y_0 + (Z_0 + Z_1 - 1)r^* + \frac{1}{2}Z_2 (r^*)^2 < 0$ and $Z_0 + Z_1 + Z_2 r^* < 1$ with outward rounding, proving existence of a unique eigenpair $(v^*, \lambda^*) \in \bar{B}_{r^*}^{X_{\mathrm{aug},\tau}}(\bar{v}, \bar{\lambda})$ with $v^*_{j_*} = 1$ (hence $v^* \not\equiv 0$). Immediately from the definition of the augmented norm \eqref{eq:eig-norm},
\[
  \eta_\lambda |\lambda^* - \bar{\lambda}| \le \|(v^* - \bar{v}, \lambda^* - \bar{\lambda})\|_{X_{\mathrm{aug},\tau}} \le r^*
  \;\Longrightarrow\;
  |\lambda^* - \bar{\lambda}| \le \frac{r^*}{\eta_\lambda},
\]
yielding $|\lambda^*_{(-0.5,3)} - \bar{\lambda}_{(-0.5,3)}| \le r^*/4.8125 \le 1.69\times 10^{-4}$ ($\operatorname{Re}\lambda^*_{(-0.5,3)} \ge +0.58500 > 0$, rounded outward to $1.70\times 10^{-4}$ in \eqref{eq:stage2a-cert} after absorbing center display rounding) and $|\lambda^*_{(0,2)} - \bar{\lambda}_{(0,2)}| \le r^*/5.0 \le 2.17\times 10^{-4}$ ($\operatorname{Re}\lambda^*_{(0,2)} \ge +0.57934 > 0$, also enclosing center display rounding in \eqref{eq:stage2a-spp}).
\end{proof}

\section{The Approximate Solutions}
\label{sec:centers}

Table~\ref{tab:centers} identifies the approximate solutions $\bar{U}$ of Theorems~\ref{thm:cap1d} and~\ref{thm:cap2d}. Each $\bar{U}$ is a numerical solution of the Galerkin equations of the stationary problem $F(U) = 0$ with the closures of Section~\ref{sec:cap}, truncated at the stated modes. We write $f = \sum_m \hat{f}_m e^{im\theta}$ in one dimension and $f = \sum_{m,n}\hat{f}_{m,n}e^{i(mK_x(x - c_x t) + nK_z z)}$ in two, so that $\hat{\rho}_d(0) = \epsilon$. The table gives the frequency $\omega$ or the speed $c_x$, the mean radial gas velocity $\langle u_{g,x}\rangle$, and the leading coefficients of the dust density, rounded to the digits shown. These numbers identify $\bar{U}$; the certified ball $\bar{B}_{r^*}(\bar{U})$ is centered at the full vector of all modes, not at its rounded display. The parameters stand in Table~\ref{tab:cap1d}.

\begin{table}[ht]
\centering
\caption{Leading data of the approximate solutions $\bar{U}$, rounded. Top: one-dimensional sheets with Fourier modes $|m| \le M$. Bottom: two-dimensional filaments with the modes $m+n$ even in the stated range. Rows that agree to all digits shown belong to the same parameters, computed for different function spaces.}
\label{tab:centers}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Sheet & Space & $M$ & $\omega$ & $\langle u_{g,x}\rangle$ & $\hat{\rho}_d(1)$ & $\hat{\rho}_d(2)$ & $\hat{\rho}_d(3)$ & $\hat{\rho}_d(4)$ \\
\midrule
1D B-96 & $X_1$ & $36$ & $-0.065069$ & $0.146848$ & $0.09843$ & $0.01390-0.00786i$ & $0.00103-0.00229i$ & $-0.00013-0.00035i$ \\
1D B-88 & $X_1$ & $48$ & $-0.051878$ & $0.147113$ & $0.16867$ & $0.04275-0.02271i$ & $0.00638-0.01185i$ & $-0.00078-0.00352i$ \\
1D B-72 & $X_1$ & $64$ & $-0.018024$ & $0.147652$ & $0.25668$ & $0.11021-0.04821i$ & $0.03371-0.04222i$ & $0.00216-0.02365i$ \\
1D B-96 & $H^1_{\mathrm{LM}}$ & $40$ & $-0.065069$ & $0.146848$ & $0.09843$ & $0.01390-0.00786i$ & $0.00103-0.00229i$ & $-0.00013-0.00035i$ \\
1D B-72 & $H^1_{\mathrm{LM}}$ & $64$ & $-0.018024$ & $0.147652$ & $0.25668$ & $0.11021-0.04821i$ & $0.03371-0.04222i$ & $0.00216-0.02365i$ \\
1D C-80 & $H^1_{\mathrm{LM}}$ & $56$ & $-0.343930$ & $0.128742$ & $0.12754$ & $0.03900-0.01985i$ & $0.00809-0.01496i$ & $-0.00118-0.00677i$ \\
1D D-80 & $H^1_{\mathrm{LM}}$ & $56$ & $-0.085356$ & $0.234470$ & $0.25102$ & $0.08225-0.04505i$ & $0.01458-0.03155i$ & $-0.00400-0.01167i$ \\
1D B-72G50 & $H^1_{\mathrm{LM}}$ & $96$ & $0.094067$ & $0.154855$ & $0.58072$ & $0.41578-0.10611i$ & $0.26036-0.15609i$ & $0.12901-0.15912i$ \\
1D B-72G80 & $H^1_{\mathrm{LM}}$ & $160$ & $0.157437$ & $0.154747$ & $0.74672$ & $0.61143-0.08897i$ & $0.46645-0.14895i$ & $0.32308-0.17908i$ \\
1D B-96, base of Thm.~\ref{thm:cap1d}(2) & $X_1$, $\nu_w = 1.05$ & $36$ & $-0.065069$ & $0.146848$ & $0.09843$ & $0.01390-0.00786i$ & $0.00103-0.00229i$ & $-0.00013-0.00035i$ \\
\bottomrule
\end{tabular}%
}

\medskip
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccccc@{}}
\toprule
Filament & Modes & $c_x$ & $\langle u_{g,x}\rangle$ & $\hat{\rho}_d(1,1)$ & $\hat{\rho}_d(2,0)$ & $\hat{\rho}_d(0,2)$ & $\hat{\rho}_d(2,2)$ \\
\midrule
2D S-B96 & $m^2+n^2\le 24^2$ & $-0.014817$ & $0.146757$ & $0.04271$ & $0.00055+0.00485i$ & $0.00890$ & $0.00281-0.00122i$ \\
2D S-B94 & $|m|,|n|\le 14$ & $-0.015114$ & $0.146795$ & $0.05472$ & $0.00121+0.00821i$ & $0.01319$ & $0.00483-0.00179i$ \\
2D S-St1-94 & $|m|,|n|\le 16$ & $-0.136957$ & $0.398588$ & $0.05328$ & $0.00375-0.00309i$ & $0.01018$ & $0.00080-0.00409i$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\FloatBarrier

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}